\documentclass{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\usepackage{enumerate}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{fact}[theorem]{Fact}
\newtheorem{mainthm}{Theorem}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\A}{\mathcal A}
\newcommand{\Wc}{\mathcal W}
\newcommand{\Uc}{\mathcal U}
\newcommand{\ind}{\operatorname{ind}}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\inter}{\operatorname{int}}
\newcommand{\smin}{\sigma_{\min}}
\newcommand{\Simp}{\operatorname{Simp}}
\newcommand{\dil}{\operatorname{dil}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\clip}{\operatorname{clip}}
\newcommand{\Ran}{\mathbb R_{\rm an}}
\renewcommand{\epsilon}{\varepsilon}
\title[Rigidity and Complexity in STLC]{Beyond Agrachev's Problem: Rigidity and Complexity in Small-Time Local Controllability}
\author{Francesco Boarotto}
\date{\today}
\begin{document}

\begin{abstract}
For analytic control-affine systems with a rest point and a compact convex control set, we show that a reachable ball of polynomial radius $cT^N$ forces an exact right inverse of the end-point map of a rigid form: rest, a bounded number of constant arcs whose durations are real-analytic functions of the target with polynomial bounds on every derivative, and one target-independent tail, given by existence. Consequently the polynomial reachable ball is equivalent, with possibly different finite exponents, to exact continuous sections, to degree certificates of finite order and to robustness of the ball under continuous perturbations of the end-point map. The ball persists with its own exponent $N$ under perturbations which preserve the jet of order $N-1$, and the section persists, with its radius exponent, under perturbations of higher order. For cube-valued controls a ball of polynomial radius is covered by controls with a polynomial number of constant arcs. A polynomial system on $\R^3$ shows that bounded switching fails even in this regime; this gives a negative answer to Agrachev's question on bounded switching in dimension three (a different example, with two affine fields, is due to H. Lu \cite{lu3s}), and for this system the minimal number of constant pieces is of exact order $t^{-1/4}$ for arbitrary constant values and $t^{-3/2}$ for vertex values. On the other side of the regime we give a self-contained analysis of the critical mechanism of Jin's counterexample: we prove that Jin's logarithmic interpolation estimate is sharp in the power of the logarithm, that the reachable radius of his system satisfies $\log(1/\rho(t))\asymp 1/t$, that the minimal number of vertex arcs needed to cover a neighbourhood grows like $e^{\Theta(1/t)}$, and that a four-dimensional threshold family satisfies the polynomial ball with the optimal exponent $9$ for every value of the parameter above the critical value $\frac19$, with a reachable-ball constant $\kappa(c)$ such that $\log(1/\kappa(c))\asymp(c-\frac19)^{-1/2}$ near it. In particular the polynomial regime can be left in every dimension $n\ge5$. Granting recent announced results of H.~Lu, every analytic STLC system in dimension three with cube-valued controls lies in the polynomial regime, and dimension four already suffices to leave it.
\end{abstract}

\maketitle
\tableofcontents
\section{Introduction}
\subsection{Agrachev's questions}
Let $f_0,\dots,f_m$ be vector fields near $0\in\R^n$ with $f_0(0)=0$, and consider the control-affine system
\begin{equation}\label{eq:sys}
\dot z=f_0(z)+\sum_{i=1}^m u_if_i(z),\qquad z(0)=0,\quad u(t)\in U,
\end{equation}
where $U\subset\R^m$ is compact and controls are measurable. Write $\A_T$ for the set of end-points of admissible trajectories at times $t\le T$. The system is small-time locally controllable (STLC) at $0$ if $0\in\inter\A_T$ for every $T>0$. When $0\in U$, waiting at the origin costs nothing, so ``$t\le T$'' may be replaced by ``$t=T$'' (Lemma~\ref{lem:pad}).
For linear systems with $0\in\inter U$, STLC is decided by the Kalman rank condition, that is, by finitely many differentiations. Agrachev \cite{agr} asked whether something similar holds for analytic systems. He phrased the question for a finite family $g_1,\dots,g_k$ of analytic vector fields, with $\A_t(N_3)$ the set of points reached from $0$ in time less than $t$ by concatenating at most $N_3+1$ arcs of integral curves, and $\A_t=\bigcup_{N_3\in\N}\A_t(N_3)$. If the family is STLC, is it true that
\begin{enumerate}[(a)]
\item every analytic family with the same Taylor polynomials of some order $N_1$ at $0$ is STLC;
\item $\A_t$ contains a ball of radius $t^{N_2}$ for some $N_2$ and all small $t$;
\item $0\in\inter\A_t(N_3)$ for some $N_3$ and all $t>0$?
\end{enumerate}
A control-affine system with $U=[-1,1]^m$ corresponds to the family of its vertex fields $g_{\mathbf s}=f_0+\sum_{i=1}^m s_if_i$, $\mathbf s=(s_1,\dots,s_m)\in\{\pm1\}^m$. The finite-order question had been formulated earlier by Bianchini and Stefani \cite{bs84}; question (b) is the H\"older continuity of the minimum-time function at the origin \cite{kaw06}. Agrachev observed that (c) implies (a) and (b), and Jafarpour \cite{jaf} proved, for analytic control-affine systems and under an assumption recalled in Section~\ref{ss:lit}, that a polynomial reachable ball implies stability of STLC under perturbations of high order, so that (b) implies (a).
\subsection{The negative answers}
Agrachev reports in \cite{agr} that (c) holds for $n\le2$, fails for some polynomial couples when $n\ge4$ (a four-dimensional example is due to Kawski \cite{kaw88}), and is open for $n=3$, while (a) and (b) were open for $n\ge3$; for $n=2$ the positive answer to (c) goes back to Petrov \cite{pet76}. All three questions now have a negative answer, already for polynomial systems. For (a) and (b) the first example is due to K.~Jin \cite{jin1,jin2}. On $\R^5$ consider
\begin{equation}\label{eq:Sigma}
\Sigma:\quad \dot x_1=u,\ \ \dot x_2=x_1,\ \ \dot x_3=x_2,\ \ \dot x_4=x_1^2x_3^2-\Big(\frac19+x_5^2\Big)x_2^4,\ \ \dot x_5=v,\qquad |u|,|v|\le1,
\end{equation}
and, for $k\ge1$, the system $\Sigma_k$ obtained by adding $x_5^{2k}$ to the right-hand side of the fourth equation. Jin proved that $\Sigma$ is STLC, that its reachable sets contain no ball of polynomial radius, and that $\Sigma_k$, which has the same Taylor polynomials as $\Sigma$ up to order $2k-1$, is not STLC. The base $(x_1,x_2,x_3)$ is a linear chain of integrators, and the Lie algebra generated by the vector fields of $\Sigma$ has full rank at $0$; the accessibility rank condition does not detect the obstruction, which is one-sided. The competition takes place in an exponentially small region, through a quartic interpolation inequality whose optimal constant is exactly the critical value $\frac19$ and is not attained.
H.~Lu has since lowered the dimension. In \cite{lu4} he announces a polynomial system on $\R^4$ with two inputs in $[-1,1]^2$,
\[
\dot x=u,\quad\dot y=h,\quad\dot h=v,\quad\dot z=\frac{1+u}2\,(2xh+y)^2+\frac{1-u}2\,(2xh+4y)^2-x^2y^2,
\]
which is STLC, whose centred reachable radius satisfies $\log(1/\rho(T))=(\frac{1120}9+o(1))T^{-2}$, and which loses STLC when $x^{2k}$ is added to the last equation, for every $k\ge1$. In \cite{lu4s} he announces failure of finite-jet determination for a scalar-input system on $\R^4$, and computes the orders $T^{-3}$ and $T^{-4}$ of the minimal number of constant pieces needed to cover a neighbourhood, for arbitrary values in the control interval and for its two endpoints respectively. For question (c) in dimension three, \cite{lu3s} gives a counterexample with two affine fields, together with the sharp asymptotics of the minimal number of switchings for that pair. On the positive side, Lu \cite{lu3} announces that every analytic STLC control-affine system on $\R^3$ with control set $[-1,1]^m$ has a reachable ball of polynomial radius and is determined by a finite jet. These works declare substantial use of AI tools and report formal verification of their main statements in Lean; we use them only as stated, and the results below which depend on them are formulated conditionally. Jin's phenomena, on the contrary, are proved here independently (Section~\ref{sec:counter}).
\subsection{The polynomial regime}
After these examples it is natural to ask what remains of Agrachev's programme. Our answer is that the property which restores finite determinacy is quantitative, namely the polynomial reachable ball
\begin{equation}\tag{PB}
B_{ct^N}\subset\A_t\qquad(0<t\le t_0)
\end{equation}
for some $c,t_0>0$ and $N\in\N$, and that this property forces a robust, explicit and finitely determined structure: exact right inverses of the end-point map of bounded complexity with polynomial bounds on two derivatives, degree certificates of finite order, and the survival of a ball of radius $\delta-\epsilon$ under every continuous perturbation of size $\epsilon<\delta$ of the end-point map, $\delta$ being the profile of the certificate. These properties turn out to be equivalent to (PB), in the sense that each of them implies the others, with possibly different finite exponents in place of $N$. On the other side of the regime we determine quantitatively the mechanism of Jin's example, whose failure is a failure of size, the reachable radius $\rho(t)$ satisfying $\log(1/\rho(t))\asymp1/t$.
Throughout, the standing assumption of the positive theory is
\begin{itemize}
\item[(S)] $f_0,\dots,f_m$ are real-analytic near $0\in\R^n$, $f_0(0)=0$, and $U\subset\R^m$ is compact and convex with $0\in U$.
\end{itemize}
\subsection{Main results}
The central notion is that of a regular section: an exact right inverse of the end-point map assembled from finitely many fixed controls by $C^2$ time dilations and linear combinations (Definitions~\ref{def:reg} and~\ref{def:RS}). Its type $(Q,Q')$ records two exponents: the section is defined on the ball of radius $aT^Q$, and its size, which controls the first two derivatives of the parameters, is bounded by $a^{-1}T^{-Q'}$.
\begin{mainthm}[Polynomial balls force regular sections]\label{thmA}
Assume (S) and (PB). There are integers $L,M\ge1$, an even integer $p\ge0$, a word of $L$ values $v_{k_1},\dots,v_{k_L}\in U$ and constants $a\in(0,1]$, $T_*>0$ with the following property. Put
\[
q:=N\max\Big\{p,\ \frac p2+1\Big\},\qquad Q':=1+\frac32Np .
\]
For every $T\in(0,T_*]$ there are controls $\nu_1,\dots,\nu_M:[0,\frac T{2M}]\to U$ and a map $\tau_T:\overline B_{aT^q}\to(0,\infty)^L$, real-analytic on a neighbourhood of $\overline B_{aT^q}$, with $\|\tau_T(y)\|_1\le T/4$, $|D\tau_T(y)|\le a^{-1}T^{-Np/2}$ and $|D^2\tau_T(y)|\le a^{-1}T^{-3Np/2}$ for $y\in\overline B_{aT^q}$, such that the control
\[
\Xi_T(y):=0_{T/2-\|\tau_T(y)\|_1}\ *\ \big(v_{k_1}\text{ during }\tau_{T,1}(y),\ \dots,\ v_{k_L}\text{ during }\tau_{T,L}(y)\big)\ *\ \nu_1*\dots*\nu_M
\]
steers $0$ exactly to $y$ at time $T$, for every $y\in\overline B_{aT^q}$. One can take $M=\lfloor q\rfloor-N+1$; the integer $p$ is the order of vanishing at $0$ of an analytic rank function (Proposition~\ref{prop:rays}). In particular $\{\Xi_T\}_{T\in(0,T_*]}$ is a regular section of type $(q,Q')$ with $1+L+M$ pieces. Moreover, for every integer $j\ge1$ there are $a_j\in(0,1]$ and $T_j\in(0,T_*]$ such that $\sup_{\overline B_{aT^q}}|D^j\tau_T|\le a_j^{-1}T^{-(2j-1)Np/2}$ for $T\in(0,T_j]$ (Proposition~\ref{prop:analytic}).
\end{mainthm}
In words: under (PB), every target in a ball of polynomial radius is reached by first resting, then running a fixed word of constant controls whose switching times depend smoothly on the target, and finally applying a tail which does not depend on the target.
\begin{mainthm}[Characterisation of the polynomial regime]\label{thmB}
For a system satisfying (S) the following are equivalent:
\begin{enumerate}[(i)]
\item a polynomial reachable ball (PB);
\item a regular section of some finite type;
\item exact $L^1$-continuous right inverses of the end-point map on balls of polynomial radius;
\item tame frames of finite order (Definition~\ref{def:tame});
\item a spherical degree certificate of finite order (Definition~\ref{def:sph});
\item an essential certificate of finite order (Definition~\ref{def:ess}); equivalently, there are $c>0$ and $Q\ge0$ such that, for all small $T$, $0\in E'(\Wc_T)$ for every $L^1$-continuous $E':\Wc_T\to\R^n$ with $\sup_{\Wc_T}|E'-E_T|\le cT^Q$.
\end{enumerate}
\end{mainthm}
\begin{mainthm}[Finite determinacy in the polynomial regime]\label{thmC}
Assume (S) and (PB), and let $(Q,Q')$ be the type and $a$ the constant of the regular section of Theorem~\ref{thmA}. Put $\mathsf j_0:=\lfloor Q\rfloor-1$ and $\mathsf j_1:=\lfloor\max\{Q,Q'\}\rfloor-1$, so that $0\le\mathsf j_0\le\mathsf j_1$. Let $\Sigma'$ be an analytic control-affine system with the same control set $U$ whose fields have the same Taylor polynomials at $0$ as $f_0,\dots,f_m$ up to order $\mathsf j_0$ in (i), up to order $\mathsf j_1$ in (ii) and up to order $N-1$ in (iii).
\begin{enumerate}[(i)]
\item $\Sigma'$ is STLC, and for all small $T$ the set reached by $\Sigma'$ at time $T$ contains $B_{(a/4)T^Q}$. If $U=[-1,1]^m$, the vertex family of $\Sigma'$ is STLC as well, and for all small $T$ the set reached at time $T$ by concatenations of arcs of the vertex fields contains $B_{(a/8)T^Q}$.
\item For all small $T$ there is a regular family $\Xi'_T$ on $\overline B_{(a/8)T^Q}$ with at most $1+L+M$ pieces, with $E'_T\circ\Xi'_T=\mathrm{id}$ and with size $\mathfrak S(\Xi'_T)\le CT^{-(3Q'-1)}$, for some $C>0$. In particular $\Sigma'$ has a regular section of type $(Q,3Q'-1)$, with the same radius exponent $Q$ as the section of the original system.
\item For all small $T$ the set reached by $\Sigma'$ at time $T$ contains $B_{c2^{-N}T^N}$, where $c$ and $N$ are the constants of (PB).
\end{enumerate}
\end{mainthm}
Part (iii) preserves the ball at the exponent of (PB) itself, with the natural jet order $N-1$, but the controls it produces are countable concatenations with no continuity in the target. Parts (i) and (ii) preserve, at the larger jet orders determined by the section, a degree certificate, with the robustness and the transfer to vertex families which it entails, and the regular section itself.
Theorem~\ref{thmA} also clarifies question (c). Bounded switching is the wrong measure of complexity: it fails even in the presence of a polynomial ball, already in dimension three (Theorem~\ref{ex:indep}). What survives is a bounded number of regular parameters: the target-dependent part of the control consists of at most $L$ constant arcs with values in a fixed finite set, and the complexity which has to grow as $T\to0$ can be confined to a single target-independent tail (Corollary~\ref{cor:c}); for cube-valued controls the whole control, tail included, can be taken with a polynomial number of constant arcs (Corollary~\ref{cor:poly}).
On the other side of the boundary we prove the following.
\begin{mainthm}[The critical mechanism]\label{thmD}
\begin{enumerate}[(i)]
\item For $T>0$ and $f\in C^2([0,T])$ with Lipschitz $f''$ and $f=f'=f''=0$ at $0$ and $T$,
\[
\int_0^T(ff'')^2\,ds\ge\frac19\int_0^Tf'^4\,ds,
\]
with equality only for $f\equiv0$, and the constant $\frac19$ is optimal. If moreover $\|f'''\|_{L^\infty(0,T)}\le1$ and $f\not\equiv0$, the defect $\mathcal E(f):=\int_0^T(ff'')^2\,ds-\frac19\mathcal Q(f)$, with $\mathcal Q(f):=\int_0^Tf'^4\,ds$ (so that $\mathcal E(f)=\int_0^T(ff''+\frac13f'^2)^2\,ds$ by Lemma~\ref{lem:crit}), satisfies Jin's bound $\mathcal E(f)\ge\mathcal Q(f)/(36\log^2(T^9/(4\mathcal Q(f))))$, and the power $2$ of the logarithm cannot be lowered.
\item Let $\rho(t)$ be the supremum of the radii $\varrho$ such that $B_\varrho\subset\A_t$, where $\A_t$ is the set reached by $\Sigma$ at times at most $t$. Then $c_1t^{10}e^{-1359/t}\le\rho(t)\le\frac1{16}t^{11}e^{-1/(3t)}$ for $0<t\le1$ and some $c_1>0$; in particular $\log(1/\rho(t))\asymp1/t$. Moreover, for every $0<t\le1$ the points of the ball of radius $c_1t^{10}e^{-1359/t}$ are reached at time $t$ by controls forming a regular family of finite size in the sense of Definition~\ref{def:reg}, hence depending continuously on the target (Theorem~\ref{thm:STLC}); no continuous selection on the whole ball of radius $\rho(t)$ is asserted.
\item The system $\Sigma^{(c)}$ on $\R^4$ given by $\dot x_1=u$, $\dot x_2=x_1$, $\dot x_3=x_2$, $\dot x_4=x_1^2x_3^2-cx_2^4$, $|u|\le1$, is not STLC for $c\le\frac19$; for every $c>\frac19$ it satisfies (PB) with exponent $9$, which is optimal, and for $\frac19<c\le1$ the best constant $\kappa(c)$ in $B_{\kappa t^9}\subset\A_t$ satisfies $\log(1/\kappa(c))\asymp(c-\frac19)^{-1/2}$.
\item The least number $\mathsf N_{\rm v}(t)$ of constant pieces with values in $\{\pm1\}^2$ needed by $\Sigma$ to reach, at time $t$, every point of some neighbourhood of $0$ satisfies $\log\mathsf N_{\rm v}(t)\asymp1/t$.
\end{enumerate}
\end{mainthm}
Part (iii) explains the exponential scale in (ii). Here and below, for positive quantities $f,g$ we write $f=\Theta(g)$ if $g/C\le f\le Cg$ for some constant $C\ge1$ on the range considered, and $f=e^{-\Theta(h)}$ means $\log(1/f)=\Theta(h)$; thus (iii) says that $\kappa(c)=\exp(-\Theta(\gamma^{-1/2}))$ with $\gamma=c-\frac19$. In $\Sigma$ the coefficient of $x_2^4$ is $\frac19+x_5^2$, so the excess over the critical value is $\gamma=x_5^2$. Since $x_5(0)=0$ and $|\dot x_5|\le1$, we have $|x_5|\le t$ on $[0,t]$, and $|x_5|\le t/2$ along every loop of duration $t$, which returns $x_5$ to $0$; hence $\gamma\le t^2/4$ along loops, while excursions of $x_5$ to a height proportional to $t$ realise $\gamma\asymp t^2$. Replacing $\gamma$ by $t^2$ turns $\exp(-\Theta(\gamma^{-1/2}))$ into $\exp(-\Theta(1/t))$. This substitution is a guide and not a proof of (ii): the two bounds in (ii) are obtained by running the proof of (iii) with $\gamma=\max_{[0,t]}x_5^2\le t^2/4$ for the upper bound and with $\gamma=\eta^2$, $\eta=t/16$, for the lower bound (Remark~\ref{rem:reading}). The perturbation $x_5^{2k}$ is invisible to the jet of order $2k-1$, but an excursion of $x_5$ to height $a$ costs an amount of order $a^{2k+1}$, while the gain is at most of order $e^{-1/(6a)}$. Part (iv) shows that, outside the polynomial regime, the number of vertex arcs can grow exponentially, in contrast with Corollary~\ref{cor:poly}.
\subsection{The picture by dimension}
Combining Theorem~\ref{thmA} with Lu's three-dimensional theorem gives a positive answer to (a) and (b) in dimension three by \cite{lu3}.
\begin{corollary}[Dimension three]\label{cor:dim3}
Let $n=3$, let $f_0,\dots,f_m$ be real-analytic near $0$ with $f_0(0)=0$, and $U=[-1,1]^m$. Assume the reachable-ball theorem \cite[Theorem~1.2(1)]{lu3}. If the system is STLC at $0$, then it has a regular section of finite type, all the structures of Theorem~\ref{thmB}, and the finite determinacy of Theorem~\ref{thmC}. Moreover there is an integer $\mathsf j$ such that every family of analytic fields $g'_{\mathbf s}$, $\mathbf s\in\{\pm1\}^m$, with the same Taylor polynomials of order $\mathsf j$ at $0$ as the vertex fields $g_{\mathbf s}$ is STLC in Agrachev's sense.
\end{corollary}
\begin{proof}
By \cite[Theorem~1.2(1)]{lu3} there are $c_0,p_0,T_0>0$ with $B_{c_0T^{p_0}}\subset\A_T$ for $0<T<T_0$. For $T\le1$ one has $T^{\lceil p_0\rceil}\le T^{p_0}$, hence (PB) holds with $N=\lceil p_0\rceil$ and $t_0=\min\{1,T_0/2\}$. Theorems~\ref{thmA}, \ref{thmB} and~\ref{thmC} apply. By Theorem~\ref{thmA}, Lemma~\ref{lem:regops}(i) and Proposition~\ref{prop:ball2sph}, the system has a spherical degree certificate with profile $\frac a2T^q$, that is, of order $q-1$, and Proposition~\ref{prop:pertvertex} gives the last statement with $\mathsf j=\lfloor q\rfloor-1$.
\end{proof}
Lu's second conclusion \cite[Theorem~1.2(2)]{lu3}, persistence of STLC under perturbations preserving a jet of finite order, is complemented by Theorem~\ref{thmC}: part (iii) preserves the ball at the exponent $N$ under perturbations preserving the jet of order $N-1$, and parts (i) and (ii) give in addition a degree certificate and a regular section, at the larger jet orders computed from the type $(Q,Q')$ (Remark~\ref{rem:jet}).
Question (c) behaves differently. Theorem~\ref{ex:indep} gives a polynomial system on $\R^3$ with a regular section whose vertex family is STLC, has a polynomial reachable ball, and needs an unbounded number of switchings; this gives a negative answer to the three-dimensional case of (c), reported open in \cite{agr}. The family has four fields; a pair of affine fields in dimension three is due to H. Lu \cite{lu3s}, which also determines the exact order of the minimal number of switchings for that pair. The example of Theorem~\ref{ex:indep} is different in nature: it is explicit and polynomial, it has a polynomial reachable ball and an exact continuous selection, and it falls within the scope of Theorems~\ref{thmA}--\ref{thmC} without appealing to \cite{lu3}. For this system the minimal number of constant pieces needed to cover a neighbourhood at time $t$ is of exact order $t^{-1/4}$ for arbitrary constant values in the control square and $t^{-3/2}$ for vertex values (Theorem~\ref{thm:counts}).
For control set $[-1,1]^m$ the resulting picture is the following. In dimension at most two (a), (b) and (c) hold \cite{agr}. In dimension three (c) fails (Theorem~\ref{ex:indep}), while (a) and (b) hold for every analytic STLC control-affine system and for its vertex family if the reachable-ball theorem of \cite{lu3} is granted (Corollary~\ref{cor:dim3}). In every dimension $n\ge5$ the polynomial regime is left by Jin's system, and this is proved here (Section~\ref{sec:counter}); in dimension four the same is given in \cite{lu4,lu4s}. Conversely, Theorem~\ref{thmC} shows that any STLC system whose STLC is not determined by a finite jet, within the class of analytic control-affine systems with the same control set, lies outside the polynomial regime; this applies to the system of \cite{jin2} (Theorem~\ref{thm:perturb}) and, to those of \cite{lu4,lu4s}. The threshold family of Theorem~\ref{thmD}(iii) is four-dimensional with one input and does satisfy (PB), with a constant which degenerates exponentially at the critical value; by \cite{lu4,lu4s}, four dimensions are nevertheless enough to leave the regime.
\subsection{Idea of the proof}
The difficulty is that (PB) is a statement about the image of the end-point map, while a section requires information about its differential. For a general analytic map the gap cannot be bridged: a polynomial map of the square can cover polynomial balls without any continuous local inverse and with a ball destroyed by small perturbations (the fold, Proposition~\ref{prop:fold}), and a map of the four-ball can have a stable ball carrying no spherical certificate (the Hopf map, Proposition~\ref{prop:hopf}). The proof must therefore use the dynamics, through two operations specific to control systems: controls can be shrunk in time, and they can be concatenated.
The proof separates regularity from reachability. Regularity, a full-rank differential with a polynomial lower bound on its smallest singular value, is supplied by accessibility. By the Sussmann--Jurdjevic theorem and Sard's theorem some word of constant controls has a switching-time map $\Psi_{\mathbf k}$ of full rank somewhere; the analytic function $\det(D\Psi_{\mathbf k}D\Psi_{\mathbf k}^\top)$ then has a non-zero lowest-order homogeneous part at the origin, and along a ray $\tau=\vartheta\varpi_*$ in the open orthant $\smin(D\Psi_{\mathbf k})\gtrsim\vartheta^{p/2}$ (Proposition~\ref{prop:rays}). Reachability is used only to cancel the small displacement $y_0=\Psi_{\mathbf k}(\vartheta\varpi_*)$ produced by the regular word. Exact return is not needed: if $w$ is a short control with end-point $-z$, then running $w$ from $z$ ends at distance $O(\tau)|z|$ from the origin (Lemma~\ref{lem:incr}), so $M$ such homing steps reduce $y_0$ by a factor $O(T)^M$ (Lemma~\ref{lem:home}), below the radius of the inverse function theorem at the regular point. The homing tail is a fixed diffeomorphism $C^2$-close to the identity and does not spoil the singular values. In particular no differentials of different orders are ever added, which is the classical difficulty with high-order variations \cite{bs93}.
The other implications of Theorem~\ref{thmB} rest on an averaging principle: composing many short flows near an equilibrium adds their end-points up to a relative error $O(T)$ (Lemma~\ref{lem:avg}). This turns continuous families of controls whose end-points stay at the scale of the target into spherical degree certificates, with no loss in the exponent (Theorem~\ref{thm:average}); degree certificates give stability under all continuous perturbations of the end-point map (Theorem~\ref{thm:robust}, Proposition~\ref{prop:ess}).
\subsection{Relation with the literature}\label{ss:lit}
Agrachev \cite{agr} reported that (c) implies (a) and (b), that (c) holds for $n\le2$, and that all three hold when the cone generated by the family is a linear space. Jafarpour \cite{jaf} proved that a polynomial bound on reachable neighbourhoods transfers to systems with matching jets of the corresponding order, under a completeness assumption for piecewise constant controls. The negative answers to (a) and (b) are due to Jin \cite{jin1,jin2}, whose fourth equation is modelled on the quartic competition studied by Beauchard and Marbach \cite{bm26}; the dimension was lowered to four by Lu \cite{lu4,lu4s}, who also announces the positive answer to (a) and (b) in dimension three \cite{lu3} and a counterexample to (c) in dimension three \cite{lu3s}. The analysis of Jin's example given here is independent and self-contained.
Homotopy-theoretic properties of the end-point map of control-affine systems were studied in \cite{bl17}, where it is shown to be a Hurewicz fibration for the $W^{1,p}$ topology on trajectories (for every $p\in[1,\infty)$ in the sub-Riemannian case, and for $1\le p<p_c$, with $p_c>1$ depending on the step, for affine systems with drift). The setting is different from the present one: there the controls range in $L^p$ without pointwise constraint and the object of study is the global topology of path spaces, whereas here the pointwise constraint $u\in U$ and the small-time scale are the whole point. What the two works share is the use of the end-point map as a map on a convex set of controls, whose homotopy-theoretic features (here: degree and essentiality, Section~\ref{sec:cert}) survive continuous perturbations; see Remark~\ref{rem:bl}.
The positive results are, to our knowledge, new: the existence of regular sections under (PB) (Theorem~\ref{thmA}), the equivalences of Theorem~\ref{thmB}, the persistence of the section together with its radius exponent (Theorem~\ref{thmC}(ii), which complements the persistence results of \cite{jaf,lu3}), the analyticity of the switching times with polynomial bounds on all their derivatives (Proposition~\ref{prop:analytic}), the replacement of bounded switching by bounded regular complexity, the polynomial bound on the number of vertex arcs for cube-valued controls (Corollary~\ref{cor:poly}), the persistence of STLC for vertex families whose fields are perturbed independently (Proposition~\ref{prop:pertvertex}), and a negative answer to (c) in dimension three with an explicit polynomial ball and the sharp orders of the number of pieces (Theorems~\ref{ex:indep} and~\ref{thm:counts}; see also \cite{lu3s}). Theorem~\ref{thmC}(iii) is in the spirit of \cite{jaf}; its proof is an elementary backward correction. In the analysis of the critical mechanism the following are new: the continuous exact selection for $\Sigma$, the lower bound $\rho(t)\gtrsim t^{10}e^{-1359/t}$ matching Jin's upper bound up to the constant in the exponent, the exponential growth of the number of vertex arcs, the sharpness of the logarithmic inequality through modulated profiles, and the threshold results of Theorem~\ref{thmD}(iii).
The Lie algebra rank condition characterises accessibility of analytic systems \cite{sj72}, and orbits are integral manifolds of the Lie algebra \cite{nag66}. Sussmann \cite{sus76} introduced normal reachability, whose relation with STLC was studied by Grasse \cite{gra92}. Theorem~\ref{thmA} can be read as a quantitative normal self-reachability statement at polynomial scales (Remark~\ref{rem:nsr}); the quantitative control is what makes the result useful, since a qualitative statement valid at each time could degenerate faster than any power of $T$. Bracket conditions for STLC, proved by high-order open mapping arguments and graded approximations, go back to Sussmann \cite{sus87}, Bianchini and Stefani \cite{bs93} and Kawski \cite{kaw90}; Kawski \cite{kaw88} showed that STLC may require variations with an increasing number of switchings, and Corollary~\ref{cor:c} shows how this complexity can be confined to a target-independent tail. Interpolation inequalities as a source of obstructions are used systematically in \cite{bm22}. Our proof of Theorem~\ref{thmA} uses none of the variational machinery: regularity comes from accessibility, and the only open-mapping step is an explicit contraction (Lemma~\ref{lem:ift}).
For scalar-input analytic systems with a rest point, Lu \cite{lu5s} classifies Lie brackets governing smooth small-time local controllability. Proposition 12.1 treats the quartic threshold system of Theorem~\ref{thmD}(iii) and identifies the same critical value $1/9$ for the smooth notion, including realizations of the corresponding bracket data. Proposition 12.3 gives a five-dimensional scalar-input polynomial example with matching finite jets but different controllability behaviour; by Theorem~\ref{thmC}, its STLC member lies outside the polynomial reachable-ball regime. Theorems D and E provide further finite-bracket criteria. These results are not used in our proofs.

A different obstruction to the recognition of local controllability has recently been obtained by D'Ambrosio \cite{dambrosio26}. For polynomial systems of degree at most $38$ in dimension twelve, with one fixed constant input direction, the STLC locus in coefficient space is not semialgebraic; the construction relies on rational resonances supplied by a pair of rotating planes. This obstruction concerns algebraic recognisability in a finite-dimensional parameter space and is distinct from the failure of finite-jet determination and of polynomial reachable neighbourhoods considered here. We also recall that global controllability of polynomial systems with rational coefficients is undecidable \cite{ls26}; this concerns global rather than small-time local controllability.
\subsection{Notation and conventions}\label{ss:notation}
For $v\in\R^k$, $|v|$ is the Euclidean norm; for a linear or multilinear map $A$, $|A|$ is the operator norm with respect to Euclidean norms. For $\tau\in\R^L$, $\|\tau\|_1:=\sum_{l=1}^L|\tau_l|$. For a measurable function $g$ on a set $I$ with values in a Euclidean space, $\|g\|_{L^p(I)}:=\big(\int_I|g(s)|^p\,ds\big)^{1/p}$ and $\|g\|_{L^\infty(I)}$ is the essential supremum of $|g|$ on $I$; for a map $\Gamma$ defined on a set $K$, $\sup_K|\Gamma|$ denotes the supremum of $|\Gamma(x)|$ over $x\in K$, and $\sup_K|D^k\Gamma|$ the supremum over $K$ of the operator norm of the $k$-th derivative of a $C^k$ map $\Gamma$. Every sum, product, union and integral is written with its index and range, respectively with its domain of integration; an empty sum is $0$, an empty product is $1$, an empty composition of maps is the identity and an empty concatenation of controls is the empty control. $B_r$ and $\overline B_r$ are the open and closed balls of radius $r$ centred at $0$, $\overline B(x,r)$ the closed ball centred at $x$, $S^{n-1}\subset\R^n$ is the unit sphere, with $S^0=\{\pm1\}$, and $\Simp_J:=\{\varphi\in[0,1]^J:\sum_{j=1}^J\varphi_j=1\}$ is the standard simplex. $\smin(A)$ is the smallest singular value of a linear map $A$ onto $\R^n$, that is, the largest number with $AA^\top\ge\smin(A)^2I$.
Trajectories are absolutely continuous and solve the equations almost everywhere. For a control $w$ on $[0,T]$, $E_T(w)$ is the end-point at time $T$ of the trajectory from $0$, and $E_T(z_0;w)$ the end-point of the trajectory from $z_0$. $w*v$ is concatenation (first $w$, then $v$), and $0_s$ is the zero control on an interval of length $s$. Control spaces carry the $L^1$ topology. Three notions of time occur and are never mixed: $\A_T$ is the set reached at times $t\le T$; ``reached at time $T$'' always means exactly $T$ (for systems with a rest point and $0\in U$ the two sets coincide by Lemma~\ref{lem:pad}, but this padding is not available for the vertex families, whose fields need not vanish at $0$); and, for finite families as in Agrachev's questions, $\A_t(N_3)$ is the set reached in time less than $t$ by at most $N_3+1$ arcs. Constants denoted $C$ may change from line to line and depend only on the quantities indicated; $f\lesssim g$ means $f\le Cg$, and $f\asymp g$ means $f\lesssim g\lesssim f$. The letter $D$ always denotes a derivative; domains of regular families are written $\mathcal D$. The letter $\mathcal E$ always denotes the quartic defect of Section~\ref{sec:quartic}, while $E$ (with a subscript or an argument) is an end-point map. Sans-serif letters ($\mathsf h,\mathsf n,\mathsf m,\mathsf q,\dots$) are auxiliary quantities local to one proof or section. For a compact convex set $\mathcal D$ with non-empty interior, $C^2(\mathcal D)$ denotes the functions which are $C^2$ on $\operatorname{int}\mathcal D$ and whose derivatives of order $\le2$ extend continuously to $\mathcal D$. The letter $\Sigma$ always denotes one of the systems of Section~\ref{sec:counter} (or a perturbed system, written $\Sigma'$, in Theorem~\ref{thmC} and in Section~\ref{sec:cert}), regular families are denoted by $\Xi$ and their size by $\mathfrak S(\Xi)$ (Definition~\ref{def:reg}), and $\Lambda$ is a Lipschitz constant. The symbol $\Theta$ is used only in the asymptotic sense explained after Theorem~\ref{thmD}, never for the size of a regular family.
\section{Preliminaries}\label{sec:prelim}
\subsection{Systems affine in the control parameter}
To treat control-affine systems and families of vector fields together we use
\begin{equation}\label{eq:aff}
\dot z=F(z,w):=\sum_{j=1}^{\bar m}w_jF_j(z),\qquad z(0)=0,\quad w(t)\in W,
\end{equation}
where $F_1,\dots,F_{\bar m}$ are $C^1$ on a neighbourhood of $\overline B_{r_0}\subset\R^n$ and $W\subset\R^{\bar m}$ is compact. System \eqref{eq:sys} is \eqref{eq:aff} with $\bar m=m+1$, $F_1=f_0$, $F_{i+1}=f_i$ for $i=1,\dots,m$, and $W=\{1\}\times U$. A family $\{g_1,\dots,g_{\bar m}\}$ is \eqref{eq:aff} with $F_j=g_j$, $W=\{e_1,\dots,e_{\bar m}\}$ and piecewise constant controls. Put $b:=\max\{|F(z,w)|:|z|\le r_0,\ w\in W\}$ and $C_W:=\max_{w\in W}\sum_{j=1}^{\bar m}|w_j|$, and let $\Lambda$ be a Lipschitz constant of $F(\cdot,w)$ on $\overline B_{r_0}$, uniform in $w\in W$. We write $\Wc_T$ for the set of measurable controls $[0,T]\to W$.
\begin{lemma}[Padding]\label{lem:pad}
If $f_0(0)=0$ and $0\in U$, the set of points reached at time exactly $T$ contains every point reached at a time $t\le T$. The same holds for a family containing a field vanishing at $0$.
\end{lemma}
\begin{proof}
Use $u=0$ (respectively a field vanishing at $0$) on $[0,T-t]$, during which the state stays at $0$, and then the given control.
\end{proof}
\begin{lemma}[Gronwall estimates]\label{lem:gron}
Let $0<T\le\min\{1,r_0/(2b)\}$.
\begin{enumerate}[(i)]
\item Every trajectory of \eqref{eq:aff} on $[0,T]$ satisfies $|z(t)|\le bt$ for $t\in[0,T]$.
\item For $w,v\in\Wc_T$, $|E_T(w)-E_T(v)|\le C_Fe^{\Lambda T}\|w-v\|_{L^1(0,T)}$, where $C_F:=\bar m\max_{1\le j\le\bar m}\sup_{B_{r_0}}|F_j|$.
\item Let $F_k'$, $k=1,\dots,\bar m$, be $C^1$ on a neighbourhood of $\overline B_{r_0}$ with $|F'_k(z)-F_k(z)|\le C'|z|^{\mathsf j+1}$, and let $\Sigma'$ be \eqref{eq:aff} with the fields $F_k'$. Put $C'':=C'C_W(2b)^{\mathsf j+1}e^{\Lambda}$. If $C''T^{\mathsf j+1}\le b/2$, then every trajectory $z'$ of $\Sigma'$ exists on $[0,T]$, stays in $B_{2bT}$, and $|E'_T(w)-E_T(w)|\le C''T^{\mathsf j+2}$ for every $w\in\Wc_T$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) Suppose the trajectory reaches $\partial B_{r_0}$, and let $t^*$ be the first time at which this happens. On $[0,t^*]$ the trajectory lies in $\overline B_{r_0}$, where $|\dot z|\le b$, so $r_0=|z(t^*)|\le bt^*\le bT\le r_0/2$, which is absurd. Hence the trajectory stays in $B_{r_0}$, where $|\dot z|\le b$, and $|z(t)|\le bt$.
(ii) Let $z_w$ and $z_v$ be the trajectories and $e=z_w-z_v$. Then $\dot e=F(z_w,w)-F(z_v,w)+\sum_{j=1}^{\bar m}(w_j-v_j)F_j(z_v)$, so $|\dot e|\le\Lambda|e|+C_F|w-v|$ almost everywhere, since $|\sum_{j=1}^{\bar m}(w_j-v_j)F_j|\le\sqrt{\bar m}\,\max_{1\le j\le\bar m}\sup_{B_{r_0}}|F_j|\,|w-v|\le C_F|w-v|$. Gronwall's lemma with $e(0)=0$ gives the claim.
(iii) Let $z'$ be the maximal solution of $\Sigma'$ with control $w$, let $z$ be the solution of \eqref{eq:aff} with the same control, and put $e=z'-z$. By (i), $|z(t)|\le bt$, but nothing is known a priori about $z'$, and the hypothesis on $F'-F$ is a bound in terms of $|z'|$. We therefore argue by continuation in a larger ball. Let $t_1$ be the supremum of the times $t\le T$ such that $z'$ exists on $[0,t]$ and stays in $B_{2bT}$ there; $t_1>0$ because $z'(0)=0$. For $t<t_1$ both $z$ and $z'$ lie in $B_{2bT}\subset B_{r_0}$, since $2bT\le r_0$. Because $F'(z',w)-F(z',w)=\sum_{k=1}^{\bar m}w_k(F'_k-F_k)(z')$, we have $|F'(z',w)-F(z',w)|\le C_WC'|z'|^{\mathsf j+1}\le C_WC'(2bT)^{\mathsf j+1}$, so
\[
\dot e=\big[F'(z',w)-F(z',w)\big]+\big[F(z',w)-F(z,w)\big]\quad\text{gives}\quad|\dot e|\le\Lambda|e|+C'C_W(2bT)^{\mathsf j+1},
\]
and Gronwall's lemma with $e(0)=0$, together with $(e^{x}-1)/x\le e^{x}$ and $t\le T\le1$, gives for $t<t_1$
\[
|e(t)|\le C'C_W(2bT)^{\mathsf j+1}\,\frac{e^{\Lambda t}-1}{\Lambda}\le C'C_W(2bT)^{\mathsf j+1}\,t\,e^{\Lambda t}\le e^{\Lambda}C'C_W(2b)^{\mathsf j+1}\,T^{\mathsf j+2}=C''T^{\mathsf j+2}
\]
(if $\Lambda=0$ read $(e^{\Lambda t}-1)/\Lambda$ as $t$). The factor $(2b)^{\mathsf j+1}$ is the price of estimating the perturbation on the ball $B_{2bT}$ in which $z'$ is confined by the definition of $t_1$, instead of on the ball $\overline B_{bT}$ which contains $z$. The radius $2bT$ is only a convenient choice: any radius larger than $bT$ would do, with a different constant in place of $2b$ and a different smallness condition. The assumption $C''T^{\mathsf j+1}\le b/2$ means $C''T^{\mathsf j+2}\le bT/2$, so $|e(t)|\le bT/2$ and $|z'(t)|\le|z(t)|+|e(t)|\le\frac32bT<2bT$ for $t<t_1$. This improves the a priori bound $2bT$, and it closes the continuation argument: if $t_1<T$, then $z'$ would remain in the compact set $\overline B_{3bT/2}\subset B_{r_0}$ on $[0,t_1)$, hence would exist on $[0,t_1]$ and could be continued beyond $t_1$ inside $B_{2bT}$, contradicting the definition of $t_1$. So $t_1=T$, the same estimates hold on $[0,T]$ by continuity, and in particular $|E'_T(w)-E_T(w)|=|e(T)|\le C''T^{\mathsf j+2}$.
\end{proof}
\subsection{Two auxiliary facts}
\begin{lemma}[Affine barycentric weights]\label{lem:bary}
If $\overline B_\rho\subset\conv\{y_1,\dots,y_J\}\subset\R^k$ with $\rho>0$, there is an affine map $\varphi:\R^k\to\R^J$ with $\varphi(\overline B_{\rho/k})\subset\Simp_J$ and $\sum_{j=1}^J\varphi_j(v)y_j=v$ for every $v\in\R^k$.
\end{lemma}
\begin{proof}
We first fix the simplex. Let $e_0,\dots,e_k\in\R^k$ satisfy
\[
|e_i|=\rho,\qquad e_i\cdot e_l=-\frac{\rho^2}k\quad(i\ne l);
\]
these are the vertices of a regular simplex centred at $0$ with circumradius $\rho$, and such points exist (project the standard basis of $\R^{k+1}$ orthogonally onto the hyperplane orthogonal to $(1,\dots,1)$ and rescale). Then $|\sum_{i=0}^ke_i|^2=(k+1)\rho^2-k(k+1)\rho^2/k=0$, that is $\sum_{i=0}^ke_i=0$. The Gram matrix $(e_i\cdot e_l)=\rho^2(1+\frac1k)I_{k+1}-\frac{\rho^2}k\mathbf 1\mathbf 1^\top$ has rank $k$, so the $e_i$ span $\R^k$. For every $l$, using $\sum_{0\le i\le k,\,i\ne l}e_i=-e_l$,
\[
\Big(\sum_{i=0}^ke_ie_i^\top\Big)e_l=\sum_{i=0}^ke_i\,(e_i\cdot e_l)=\rho^2e_l-\frac{\rho^2}k\sum_{0\le i\le k,\,i\ne l}e_i=\frac{(k+1)\rho^2}ke_l .
\]
Since the $e_l$ span $\R^k$, this gives
\[
\sum_{i=0}^ke_ie_i^\top=\frac{(k+1)\rho^2}kI .
\]
We now define the coordinates by the explicit formula
\[
\lambda_i(v):=\frac1{k+1}\Big(1+\frac k{\rho^2}\,v\cdot e_i\Big),\qquad v\in\R^k,\ i=0,\dots,k .
\]
They are affine in $v$. By $\sum_{i=0}^ke_i=0$ we get $\sum_{i=0}^k\lambda_i(v)=1$, and by the previous identity
\[
\sum_{i=0}^k\lambda_i(v)e_i=\frac1{k+1}\sum_{i=0}^ke_i+\frac k{(k+1)\rho^2}\Big(\sum_{i=0}^ke_ie_i^\top\Big)v=v ,
\]
so the $\lambda_i(v)$ are the barycentric coordinates of $v$ with respect to the simplex. If $|v|\le\rho/k$, then $v\cdot e_i\ge-|v|\rho\ge-\rho^2/k$, hence $\lambda_i(v)\ge0$ for every $i$: the simplex contains $\overline B_{\rho/k}$. (Equivalently, the face opposite to $e_i$ lies in the hyperplane $\{x\cdot e_i=-\rho^2/k\}$, at distance $\rho/k$ from $0$, so the inradius is $\rho/k$.)
Each $e_i$ lies in $\overline B_\rho\subset\conv\{y_1,\dots,y_J\}$, so $e_i=\sum_{j=1}^J\beta_{ij}y_j$ with $\beta_i=(\beta_{ij})_j\in\Simp_J$. Put $\varphi_j(v):=\sum_{i=0}^k\lambda_i(v)\beta_{ij}$. Then $\varphi$ is affine, being a linear combination of the affine functions $\lambda_i$ with constant coefficients. For $|v|\le\rho/k$ we have $\varphi_j(v)\ge0$ and $\sum_{j=1}^J\varphi_j(v)=\sum_{i=0}^k\lambda_i(v)\sum_{j=1}^J\beta_{ij}=\sum_{i=0}^k\lambda_i(v)=1$, so $\varphi(v)\in\Simp_J$. Finally, for every $v\in\R^k$,
\[
\sum_{j=1}^J\varphi_j(v)y_j=\sum_{i=0}^k\lambda_i(v)\sum_{j=1}^J\beta_{ij}y_j=\sum_{i=0}^k\lambda_i(v)e_i=v .
\]
The regular simplex is used because its barycentric coordinates are explicit and its inradius is the fixed fraction $1/k$ of its circumradius, which is the only loss in the lemma. The weights $\beta_{ij}$ are constants; pointwise existence of convex weights representing $v$ does not by itself give a continuous choice, whereas here the dependence on $v$ is affine, hence continuous, as needed in Theorem~\ref{thm:average}.
\end{proof}
We denote by $\Ran$ the expansion of the ordered field of real numbers $(\R,<,0,1,+,\cdot)$ by all restricted analytic functions, that is, by the functions $\phi:\R^k\to\R$, $k\ge1$, which coincide on $[-1,1]^k$ with a function real-analytic on a neighbourhood of $[-1,1]^k$ and vanish outside $[-1,1]^k$. A set $X\subset\R^k$ is definable in $\Ran$ if it is defined by a first-order formula in this language with real parameters, and a function is definable if its graph is. If $\phi$ is real-analytic on a neighbourhood of a compact set $K\subset\R^k$, then $\phi|_K$ is definable in $\Ran$: cover $K$ by finitely many closed cubes on neighbourhoods of which $\phi$ is analytic, and rescale each of them affinely onto $[-1,1]^k$.
\begin{fact}[Polynomial boundedness of $\Ran$ \cite{dvdd88,vdd}]\label{fact:pb}
The definable sets of $\Ran$ are closed under boolean operations, cartesian products and projections, so that sets obtained from restricted analytic functions by these operations and by quantifiers over bounded variables are definable. If $g:(0,\delta)\to\R$ is definable in $\Ran$ and $g>0$, there are $c>0$, $Q\in\mathbb Q_{\ge0}$ and $\delta'>0$ with $g(s)\ge cs^Q$ for $s\in(0,\delta')$.
\end{fact}
\subsection{Concatenation and dilation of controls}
For a compact convex $U\ni0$ we write $\Uc_t$ for the set of measurable controls $[0,t]\to U$. For $w\in\Uc_t$ and $\lambda\ge0$ let $w^{(\lambda)}(s):=w(s/\lambda)$, $s\in[0,\lambda t]$ (the empty control if $\lambda=0$).
\begin{lemma}[Continuity of concatenations]\label{lem:concat}
Let $P$ be a topological space and, for $j=1,\dots,J$, let $\lambda_j:P\to[0,1]$ and $v_j:P\to\Uc_1$ be continuous. Let $c(p)\in\Uc_J$ be $v_1(p)^{(\lambda_1(p))}*\dots*v_J(p)^{(\lambda_J(p))}$ followed by the zero control on $[\sum_{j=1}^J\lambda_j(p),J]$. Then $p\mapsto c(p)$ is continuous into $L^1(0,J)$.
\end{lemma}
\begin{proof}
Extend functions by $0$ to $\R$, and let $\dil_\lambda v(s):=v(s/\lambda)\mathbf 1_{[0,\lambda]}(s)$ for $\lambda>0$, $\dil_0v:=0$, and $\tr_sg:=g(\cdot-s)$. Then $c=\sum_{j=1}^J\tr_{s_j}\dil_{\lambda_j}v_j$ with $s_j=\sum_{i=1}^{j-1}\lambda_i$, so it suffices to show that $(s,\lambda,v)\mapsto\tr_s\dil_\lambda v$ is continuous from $\R\times[0,1]\times L^1(\R)$ into $L^1(\R)$. We write
\[
\tr_s\dil_\lambda v-\tr_{s'}\dil_{\lambda'}v'=(\tr_s-\tr_{s'})\dil_\lambda v+\tr_{s'}(\dil_\lambda v-\dil_{\lambda'}v)+\tr_{s'}\dil_{\lambda'}(v-v').
\]
The first term tends to $0$ as $s'\to s$ by continuity of translations in $L^1(\R)$. The last term has norm $\lambda'\|v-v'\|_{L^1(\R)}\le\|v-v'\|_{L^1(\R)}$. If $\lambda=0$, the middle term has norm $\lambda'\|v\|_{L^1(\R)}$, which tends to $0$ as $\lambda'\to0$. If $\lambda>0$, fix $\epsilon>0$ and a continuous compactly supported $g$ with $\|v-g\|_{L^1(\R)}<\epsilon$. Since $\|\dil_\mu h\|_{L^1(\R)}=\mu\|h\|_{L^1(\R)}$, we get
\[
\|\dil_\lambda v-\dil_{\lambda'}v\|_{L^1(\R)}\le(\lambda+\lambda')\epsilon+\|\dil_\lambda g-\dil_{\lambda'}g\|_{L^1(\R)}.
\]
For $\lambda'\to\lambda>0$ the last norm is at most $\int_{\R}|g(s/\lambda)-g(s/\lambda')|\,ds+\|g\|_\infty|\lambda-\lambda'|$ (the second term accounts for the indicator functions), and it tends to $0$ by uniform continuity of $g$. Since $\epsilon$ is arbitrary, the middle term tends to $0$.
\end{proof}
\section{Degree certificates and stability}\label{sec:cert}
In this section we isolate a topological property of the end-point map which is strong enough to give robustness and finite determinacy.
\subsection{Index of a map from a sphere}
Let $n\ge1$. For a continuous $\Gamma:S^{n-1}\to\R^n$ and $p\notin\Gamma(S^{n-1})$ let $\Gamma_p:=(\Gamma-p)/|\Gamma-p|:S^{n-1}\to S^{n-1}$ and
\[
\ind(\Gamma,p):=\deg\Gamma_p\in\Z\quad(n\ge2),\qquad \ind(\Gamma,p):=\tfrac12\big(\Gamma_p(1)-\Gamma_p(-1)\big)\quad(n=1).
\]
We use the following standard facts.
\begin{enumerate}[(D1)]
\item Homotopy invariance: if $\Gamma_\lambda$, $\lambda\in[0,1]$, is a continuous family with $p\notin\Gamma_\lambda(S^{n-1})$ for all $\lambda$, then $\ind(\Gamma_0,p)=\ind(\Gamma_1,p)$; and $\ind(\Gamma,p)$ is locally constant in $p\in\R^n\setminus\Gamma(S^{n-1})$ (apply the first assertion to $\Gamma-p_\lambda$ with $p_\lambda=(1-\lambda)p+\lambda p'$, where $p'$ is so close to $p$ that the segment $[p,p']$ misses the compact set $\Gamma(S^{n-1})$).
\item Extension: if $\Gamma$ extends to a continuous $\hat\Gamma:\overline B^n_1\to\R^n$ and $\ind(\Gamma,p)\ne0$, then $p\in\hat\Gamma(\overline B^n_1)$. (Otherwise $\hat\Gamma_p$ extends $\Gamma_p$ over the ball into $S^{n-1}$, so $\deg\Gamma_p=0$; for $n=1$ this is the intermediate value theorem.)
\item Normalisation: if $\Gamma(\xi)=q+r\xi$ and $|q-p|<r$, then $\ind(\Gamma,p)=1$ (the maps $(\lambda(q-p)+r\xi)/|\lambda(q-p)+r\xi|$, $\lambda\in[0,1]$, are well defined because $|\lambda(q-p)+r\xi|\ge r-|q-p|>0$, and join $\Gamma_p$ to the identity of $S^{n-1}$; for $n=1$, $\Gamma_p(\pm1)=\pm1$).
\end{enumerate}
\subsection{Ball certificates and spherical certificates}
From now on \eqref{eq:aff} has $W$ convex, so that $\Wc_T$ is convex; $E_T$ is $L^1$-Lipschitz on $\Wc_T$ by Lemma~\ref{lem:gron}(ii).
\begin{definition}[Ball certificate]\label{def:ball}
System \eqref{eq:aff} has a ball certificate at $0$ if there is $\bar T>0$ such that for each $T\in(0,\bar T]$ there are $r(T)>0$ and an $L^1$-continuous map $\zeta\mapsto w_\zeta$ from $B_{r(T)}\subset\R^n$ to $\Wc_T$ with $|E_T(w_\zeta)-\zeta|\le\frac12r(T)$ for $\zeta\in B_{r(T)}$. It is exact if $E_T(w_\zeta)=\zeta$.
\end{definition}
\begin{definition}[Spherical degree certificate]\label{def:sph}
System \eqref{eq:aff} has a spherical degree certificate at $0$ if there is $\bar T>0$ such that for each $T\in(0,\bar T]$ there are $\delta(T)>0$ and an $L^1$-continuous map $\sigma_T:S^{n-1}\to\Wc_T$ such that, writing $\Gamma_T:=E_T\circ\sigma_T$,
\[
|\Gamma_T(\xi)|\ge\delta(T)\ \text{ for all }\xi\in S^{n-1},\qquad\ind(\Gamma_T,0)\ne0 .
\]
The function $\delta$ is the profile. The certificate has order $Q\ge0$ if $\delta(T)\ge cT^{Q+1}$ for some $c>0$.
\end{definition}
\begin{proposition}[Ball certificates are spherical]\label{prop:ball2sph}
A ball certificate with profile $r$ gives a spherical certificate with profile $r/4$ and index $1$. If the ball certificate is exact, it gives a spherical certificate with profile $r'$ and index $1$ for every $r'<r$.
\end{proposition}
\begin{proof}
Put $r'=\frac34r$ and $\sigma_T(\xi)=w_{r'\xi}$. Then $|\Gamma_T(\xi)-r'\xi|\le r/2<r'$, so $|\Gamma_T(\xi)|\ge r'-r/2=r/4$, and the homotopy $\lambda\Gamma_T+(1-\lambda)r'\xi$ avoids $0$, because $|\lambda\Gamma_T(\xi)+(1-\lambda)r'\xi|\ge r'-\lambda r/2>0$. By (D1) and (D3), $\ind(\Gamma_T,0)=\ind(r'\,\cdot,0)=1$. In the exact case, for $r'<r$ put $\sigma_T(\xi)=w_{r'\xi}$, so that $\Gamma_T(\xi)=r'\xi$.
\end{proof}
Definition~\ref{def:sph} requires continuity only on a sphere and measures the error topologically rather than metrically. Thanks to a cone construction this costs nothing in the consequences.
\begin{theorem}[Robustness]\label{thm:robust}
Assume that \eqref{eq:aff} has a spherical degree certificate $(\sigma_T,\delta(T))$.
\begin{enumerate}[(i)]
\item Every point of $B_{\delta(T)}$ is reached at time $T$. Hence \eqref{eq:aff} is STLC, and for a certificate of order $Q$ the attainable set at time $T$ contains $B_{cT^{Q+1}}$.
\item Let $E':\Wc_T\to\R^n$ be $L^1$-continuous with $\epsilon:=\max_{\xi\in S^{n-1}}|E'(\sigma_T(\xi))-E_T(\sigma_T(\xi))|<\delta(T)$. Then $B_{\delta(T)-\epsilon}\subset E'(\Wc_T)$.
\item Let $\mathsf j$ be an integer and let $\Sigma'$ be \eqref{eq:aff} with $C^1$ fields $F_k'$ satisfying $|F'_k(z)-F_k(z)|\le C'|z|^{\mathsf j+1}$. If $C''T^{\mathsf j+2}\le\delta(T)/2$ for all small $T$, with $C''$ from Lemma~\ref{lem:gron}(iii), in particular if the certificate has order $Q<\mathsf j+1$, then $\Sigma'$ reaches $B_{\delta(T)/2}$ at time $T$ for all small $T$; so $\Sigma'$ is STLC.
\item If \eqref{eq:aff} has analytic fields and a certificate of order $Q$, then every system \eqref{eq:aff} with the same $W$ and analytic fields with the same Taylor polynomials of order $\lfloor Q\rfloor$ at $0$ is STLC, and, if $\delta(T)\ge cT^{Q+1}$, its sets reached at time $T$ contain $B_{(c/2)T^{Q+1}}$ for small $T$. For vertex families see Propositions~\ref{prop:vertex} and~\ref{prop:pertvertex}.
\end{enumerate}
\end{theorem}
\begin{proof}
We prove (ii) first. Fix $w_0\in\Wc_T$ and define the cone extension $\hat w:\overline B^n_1\to\Wc_T$ by $\hat w(\lambda\xi)=(1-\lambda)w_0+\lambda\sigma_T(\xi)$ for $\lambda\in[0,1]$ and $\xi\in S^{n-1}$. It takes values in $\Wc_T$ by convexity, and it is $L^1$-continuous, also at the vertex $\lambda=0$, because $\|\hat w(\lambda\xi)-w_0\|_{L^1(0,T)}\le\lambda T\operatorname{diam}W$. Hence $\hat\Gamma':=E'\circ\hat w$ is continuous on $\overline B^n_1$ and restricts on $S^{n-1}$ to $\Gamma':=E'\circ\sigma_T$. Let $|p|<\delta-\epsilon$. For $\xi\in S^{n-1}$ and $q$ on the segment $[\Gamma_T(\xi),\Gamma'(\xi)]$ we have $|q-p|\ge|\Gamma_T(\xi)-p|-\epsilon\ge\delta-|p|-\epsilon>0$. So $\lambda\mapsto(1-\lambda)\Gamma_T+\lambda\Gamma'$ is a homotopy in $\R^n\setminus\{p\}$, and by (D1) $\ind(\Gamma',p)=\ind(\Gamma_T,p)=\ind(\Gamma_T,0)\ne0$, the last equality by local constancy in $p$ on the ball $B_\delta$, which does not meet $\Gamma_T(S^{n-1})$. By (D2), $p\in\hat\Gamma'(\overline B^n_1)\subset E'(\Wc_T)$.
Statement (i) is (ii) with $E'=E_T$ and $\epsilon=0$. For (iii), Lemma~\ref{lem:gron}(iii) gives $\sup_{\Wc_T}|E'_T-E_T|\le C''T^{\mathsf j+2}\le\delta/2$, and $E'_T$ is $L^1$-continuous by Lemma~\ref{lem:gron}(ii) applied to $\Sigma'$, so (ii) applies and gives $B_{\delta/2}\subset E_T'(\Wc_T)$; if $Q<\mathsf j+1$ then $T^{\mathsf j+2}=o(T^{Q+1})$, so the hypothesis holds for small $T$. For (iv), $\mathsf j=\lfloor Q\rfloor$ is the least integer with $\mathsf j+1>Q$; fields with the same Taylor polynomials of order $\mathsf j$ differ by $O(|z|^{\mathsf j+1})$; since $\mathsf j+2>Q+1$ we have $T^{\mathsf j+2}=o(T^{Q+1})$, so the hypothesis of (iii) holds for small $T$, and (iii) gives $B_{\delta(T)/2}\supset B_{(c/2)T^{Q+1}}$.
\end{proof}
\begin{remark}\label{rem:stable}
Statement (ii) says that the ball $B_{\delta-\epsilon}$ survives every $L^1$-continuous perturbation of size $\epsilon$ of the end-point map, which is much more than stability under perturbations of the vector fields. Finite determinacy is a competition between the profile $\delta(T)$ and the size $T^{\mathsf j+2}$ of the perturbation. For $C^\infty$ data this competition can be lost through flatness. Consider $\dot\xi=u\in\overline B_1\subset\R^2$, $\dot y=\xi_1^2-e^{-1/\xi_2^2}$ (with $e^{-1/0}:=0$). In time $t$, a loop of $\xi$ with $\xi_2\equiv0$ changes $y$ by any amount in $[0,t^3/12]$, and a loop with $\xi_1\equiv0$ changes $y$ by any amount in $[-d_t,0]$, where $d_t:=2\int_0^{t/2}e^{-1/s^2}\,ds$ is the displacement of the loop with $\xi_2(s)=\min\{s,t-s\}$, the largest possible since $|\xi_2(s)|\le\min\{s,t-s\}$ along every loop. One has $d_t\sim\frac{t^3}8e^{-4/t^2}$, so $\log(1/d_t)\sim4/t^2$. Concatenating two such loops with a steering of $\xi$, exactly as in the proof of Theorem~\ref{thm:STLC} below, one checks that the system is STLC. Removing the flat term gives $\dot y=\xi_1^2$, which has the same jet of every order at $0$ and is not STLC, since $y$ is non-decreasing. Section~\ref{sec:counter} shows that for polynomial systems the competition is lost through criticality.
\end{remark}
\subsection{Essential certificates}\label{ss:essential}
The proof of Theorem~\ref{thm:robust}(ii) uses the sphere only through the fact that $E_T\circ\sigma_T$ cannot be extended over a contractible set without hitting the target point. This suggests a weaker notion, which turns out to be optimal.
\begin{definition}[Essential certificate]\label{def:ess}
Let $W$ be convex. System \eqref{eq:aff} has an essential certificate at $0$ if there is $\bar T>0$ such that for each $T\in(0,\bar T]$ there are $\delta(T)>0$ and a closed set $Y_T\subset\Wc_T$ with $|E_T|\ge\delta(T)$ on $Y_T$, such that $E_T|_{Y_T}:Y_T\to\R^n\setminus\{0\}$ is essential, that is, not homotopic to a constant map. Order and profile are defined as in Definition~\ref{def:sph}.
\end{definition}
A spherical certificate is essential: take $Y_T=\sigma_T(S^{n-1})$, which is compact and hence closed; if $E_T|_{Y_T}$ were null-homotopic, so would be $E_T\circ\sigma_T$, whose degree would then vanish, in contradiction with $\ind(\Gamma_T,0)\ne0$.
\begin{proposition}[Stability is essentiality]\label{prop:ess}
Let $\mathcal V$ be a convex subset of a normed space, $G:\mathcal V\to\R^n$ continuous, $\delta>0$, and $Y_\delta:=\{w\in\mathcal V:|G(w)|\ge\delta\}$.
\begin{enumerate}[(i)]
\item If $G|_{Y}:Y\to\R^n\setminus\{0\}$ is essential for some closed $Y\subset Y_\delta$, then every continuous $G':\mathcal V\to\R^n$ with $\epsilon:=\sup_Y|G'-G|<\delta$ satisfies $B_{\delta-\epsilon}\subset G'(\mathcal V)$.
\item If $G|_{Y_\delta}$ is inessential, there is a continuous $G'$ with $\sup_{\mathcal V}|G'-G|\le2\delta$ and $0\notin G'(\mathcal V)$.
\end{enumerate}
Consequently, for \eqref{eq:aff} with $W$ convex, an essential certificate with profile $\delta$ yields $B_{\delta(T)-\epsilon}\subset E'(\Wc_T)$ for every $L^1$-continuous $E'$ with $\sup_{Y_T}|E'-E_T|\le\epsilon<\delta(T)$, and conversely, if $0\in E'(\Wc_T)$ for every $L^1$-continuous $E'$ with $\sup_{\Wc_T}|E'-E_T|\le2\delta(T)$, then $E_T$ has an essential certificate with profile $\delta(T)$. The conclusions of Theorem~\ref{thm:robust} and of Proposition~\ref{prop:vertex} hold with an essential certificate in place of a spherical certificate.
\end{proposition}
\begin{proof}
(i) Let $|p|<\delta-\epsilon$ and suppose $p\notin G'(\mathcal V)$. Then $G'-p:\mathcal V\to\R^n\setminus\{0\}$, and since $\mathcal V$ is contractible, $(G'-p)|_Y$ is null-homotopic. On $Y$ we have $|(G'-p)-G|\le\epsilon+|p|<\delta\le|G|$, so the segment homotopy $(1-\lambda)G+\lambda(G'-p)$ avoids $0$, and $G|_Y$ is null-homotopic, a contradiction.
(ii) The set $Y_\delta$ is closed in the metric space $\mathcal V$ and $\R^n\setminus\{0\}$ is an absolute neighbourhood retract. A null-homotopic map is homotopic to a constant, which extends to $\mathcal V$; by Borsuk's homotopy extension theorem \cite{hu65} the map $G|_{Y_\delta}$ itself extends to a continuous $h:\mathcal V\to\R^n\setminus\{0\}$. Define $G'=G$ on $Y_\delta$ and $G'=\delta h/|h|$ on the closure of $\mathcal V\setminus Y_\delta$. On the intersection of the two closed sets we have $|G|=\delta$, so $G=\delta G/|G|=\delta h/|h|$, and $G'$ is continuous. It does not vanish, and off $Y_\delta$ we have $|G'-G|\le\delta+|G|<2\delta$.
For the consequences, the first is (i) with $G=E_T$ and $Y=Y_T$. For the converse, if $E_T|_{Y_\delta}$ were inessential with $\delta=\delta(T)$, then (ii) would give an $L^1$-continuous perturbation of sup-norm at most $2\delta(T)$ with $0$ not in its image. The proofs of Theorem~\ref{thm:robust}(ii)--(iv) and of Proposition~\ref{prop:vertex} use the certificate only through statement (i), applied with $Y=Y_T$ in place of $\sigma_T(S^{n-1})$.
\end{proof}
\begin{remark}\label{rem:bl}
Proposition~\ref{prop:ess} uses the end-point map $E_T:\Wc_T\to\R^n$ only through its homotopy class on subsets of the convex, hence contractible, space $\Wc_T$. This is in the spirit of \cite{bl17}, where the homotopy theory of end-point maps of affine control systems is developed for the $W^{1,p}$ topology on trajectories, that is, the $L^p$ topology on controls. Since $\Wc_T$ consists of controls with values in the compact set $W$, the $L^1$ topology used here coincides on $\Wc_T$ with the $L^p$ topology for every $p<\infty$, because $\|w-w'\|_{L^p}^p\le(\operatorname{diam}W)^{p-1}\|w-w'\|_{L^1}$; all continuity statements of this paper are therefore insensitive to $p$. The difference with \cite{bl17} lies in the pointwise constraint $w\in W$, which makes $E_T$ non-open in general, and in the quantitative size of the sets on which $E_T$ is essential.
\end{remark}
Thus stability of the reachable balls is exactly the existence of essential certificates, and the question is whether spheres suffice. For general maps they do not.
\begin{proposition}[Hopf model]\label{prop:hopf}
Let $K=\overline B_1\subset\R^4=\mathbb C^2$ and $H(z_1,z_2)=(|z_1|^2-|z_2|^2,\,2z_1\bar z_2)\in\R\times\mathbb C=\R^3$. Then:
\begin{enumerate}[(i)]
\item $|H(z)|=|z|^2$ and $H(\overline B_s)=\overline B_{s^2}$ for $0<s\le1$;
\item for $0<s<1$, $H|_{\{s\le|z|\le1\}}$ is essential; hence every continuous $G$ on $K$ with $\sup_K|G-H|\le\epsilon<s^2$ satisfies $B_{s^2-\epsilon}\subset G(K)$;
\item there is no continuous $\sigma:S^2\to K$ with $0\notin H(\sigma(S^2))$ and $\ind(H\circ\sigma,0)\ne0$.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) $(|z_1|^2-|z_2|^2)^2+4|z_1|^2|z_2|^2=|z|^4$, and $H$ maps each sphere $\{|z|=s\}$ onto $\{|y|=s^2\}$. (ii) The shell retracts onto $\{|z|=s\}$, on which $H$ is $s^2$ times the Hopf map $S^3\to S^2$, which is essential \cite{hopf31}; hence $H$ is essential on the shell, and Proposition~\ref{prop:ess}(i) applies with $\delta=s^2$. (iii) $H^{-1}(0)=\{0\}$, so $\sigma$ takes values in $K\setminus\{0\}$, which is homotopy equivalent to $S^3$; as $\pi_2(S^3)=0$, $\sigma$ is null-homotopic there, and so is $H\circ\sigma$ in $\R^3\setminus\{0\}$, which gives index $0$.
\end{proof}
\subsection{From measurable controls to polysystems}
For \eqref{eq:sys} with $U=[-1,1]^m$, let $\mathsf n\in\N$, $\mathsf h=T/\mathsf n$ and $I_l=[l\mathsf h,(l+1)\mathsf h)$ for $l=0,\dots,\mathsf n-1$. Let $\bar u_l=\mathsf h^{-1}\int_{l\mathsf h}^{(l+1)\mathsf h}u(s)\,ds$ and define $v=\mathcal C_{\mathsf h}(u)$ by $v_i=1$ on $[l\mathsf h,l\mathsf h+\frac{\mathsf h}2(1+\bar u_{l,i}))$ and $v_i=-1$ on the rest of $I_l$, for $i=1,\dots,m$. Then $v$ takes values in $\{\pm1\}^m$, is piecewise constant, hence a concatenation of arcs of vertex fields, and $\int_{l\mathsf h}^{(l+1)\mathsf h}(v-u)(s)\,ds=0$ for every $l$. In each $I_l$ every coordinate $v_i$ switches at most once, so $v$ consists of at most $(m+1)\mathsf n$ constant arcs.
\begin{lemma}[Quantitative chattering]\label{lem:chat}
Let $f_0,\dots,f_m$ be $C^1$ near $0$, and $T\le1$ as in Lemma~\ref{lem:gron} with $W=\{1\}\times[-1,1]^m$. There is $C_{\rm ch}$, depending on $m$ and on $C^1$ bounds of the $f_i$, with $|E_T(\mathcal C_{\mathsf h}(u))-E_T(u)|\le C_{\rm ch}T\mathsf h$ for all $u$. Moreover $\|\mathcal C_{\mathsf h}(u)-\mathcal C_{\mathsf h}(u')\|_{L^1(0,T)}\le\sqrt m\,\|u-u'\|_{L^1(0,T)}$.
\end{lemma}
\begin{proof}
Let $\Pi(t)=\int_0^t(v-u)(s)\,ds$ with $v=\mathcal C_{\mathsf h}(u)$. Since $\Pi$ vanishes at the nodes $l\mathsf h$ and $|v_i-u_i|\le2$, we have $|\Pi_i(t)|\le2\mathsf h$. Let $z_u,z_v$ be the trajectories, $e=z_v-z_u$, and $\mathsf G=\sum_{i=1}^m\Pi_if_i(z_u)$. Let $C_0,C_1$ bound $|f_i|$ and $|Df_i|$ on $\overline B_{r_0}$. Then
\[
\dot e=[F(z_v,v)-F(z_u,v)]+\sum_{i=1}^m(v_i-u_i)f_i(z_u),\qquad \dot{\mathsf G}=\sum_{i=1}^m(v_i-u_i)f_i(z_u)+\sum_{i=1}^m\Pi_iDf_i(z_u)\dot z_u,
\]
so that $\frac d{dt}(e-\mathsf G)=[F(z_v,v)-F(z_u,v)]-\sum_{i=1}^m\Pi_iDf_i(z_u)\dot z_u$. The first term is at most $\Lambda|e|\le\Lambda|e-\mathsf G|+\Lambda|\mathsf G|$, with $|\mathsf G|\le2\mathsf hmC_0$, and the second is at most $2\mathsf hmC_1b$. Hence $|\frac d{dt}(e-\mathsf G)|\le\Lambda|e-\mathsf G|+2\mathsf hm(\Lambda C_0+C_1b)$, and Gronwall's lemma, with $(e-\mathsf G)(0)=0$ and a forcing term which is constant in time, together with $T\le1$, gives $|(e-\mathsf G)(T)|\le2\mathsf hm(\Lambda C_0+C_1b)\,Te^{\Lambda T}\le2\mathsf hm(\Lambda C_0+C_1b)\,Te^\Lambda$. Since $\Pi(T)=0$ we have $\mathsf G(T)=0$, so $|e(T)|\le C_{\rm ch}T\mathsf h$ with $C_{\rm ch}:=2m(\Lambda C_0+C_1b)e^\Lambda$.
For the second statement, fix $l$ and $i$. On $I_l$ the set where $v_i\ne v_i'$ is an interval of length $\frac{\mathsf h}2|\bar u_{l,i}-\bar u'_{l,i}|$, and $v_i-v_i'=\pm2$ there, so $\|v_i-v'_i\|_{L^1(I_l)}=\mathsf h|\bar u_{l,i}-\bar u_{l,i}'|=\Big|\int_{l\mathsf h}^{(l+1)\mathsf h}(u_i-u'_i)(s)\,ds\Big|\le\|u_i-u_i'\|_{L^1(I_l)}$. Summing over $l$ and $i$ gives $\|v-v'\|_{L^1(0,T)}\le\sum_{i=1}^m\|u_i-u'_i\|_{L^1(0,T)}\le\sqrt m\|u-u'\|_{L^1(0,T)}$.
\end{proof}
\begin{proposition}[Vertex families]\label{prop:vertex}
Let \eqref{eq:sys} have $C^1$ fields, $U=[-1,1]^m$, and a spherical degree certificate with profile $\delta$, and put $\mathsf n_T:=\max\{1,\lceil4C_{\rm ch}T^2/\delta(T)\rceil\}$. Then its vertex family is STLC in Agrachev's sense, and for every small $T$ the set of points reached at time $T$ by concatenations of at most $(m+1)\mathsf n_T$ arcs of the vertex fields contains $B_{3\delta(T)/4}$. The vertex family of every system $\Sigma'$ as in Theorem~\ref{thm:robust}(iii) with $U=[-1,1]^m$ is STLC as well: if $C'_{\rm ch}$ is the constant of Lemma~\ref{lem:chat} for $\Sigma'$ and $\mathsf n'_T:=\max\{1,\lceil4C'_{\rm ch}T^2/\delta(T)\rceil\}$, then $B_{\delta(T)/4}$ is contained in the set reached at time $T$ by at most $(m+1)\mathsf n'_T$ arcs.
\end{proposition}
\begin{proof}
Take $\mathsf n=\mathsf n_T$, so that $C_{\rm ch}T\mathsf h=C_{\rm ch}T^2/\mathsf n\le\delta(T)/4$. By Lemma~\ref{lem:chat}, $\tilde E:=E_T\circ\mathcal C_{\mathsf h}$ is $L^1$-continuous on $\Wc_T$ and $\sup_{\Wc_T}|\tilde E-E_T|\le\delta/4$. Theorem~\ref{thm:robust}(ii) gives $B_{3\delta/4}\subset\tilde E(\Wc_T)$, and $\tilde E(\Wc_T)$ consists of end-points of piecewise constant vertex controls on $[0,T]$ with at most $(m+1)\mathsf n$ arcs. For $\Sigma'$ take $\mathsf n=\mathsf n'_T$: Lemma~\ref{lem:gron}(iii) and Lemma~\ref{lem:chat} applied to $\Sigma'$ give $\sup_{\Wc_T}|E'_T\circ\mathcal C_{\mathsf h}-E_T|\le\delta/2+C'_{\rm ch}T\mathsf h\le3\delta/4$, and Theorem~\ref{thm:robust}(ii) gives $B_{\delta/4}\subset E'_T(\mathcal C_{\mathsf h}(\Wc_T))$.
\end{proof}
Proposition~\ref{prop:vertex} concerns perturbations which keep the control-affine structure. Agrachev's question (a) allows the vertex fields to be perturbed independently, and this is handled by a relaxation to the simplex.
\begin{proposition}[Independently perturbed vertex families]\label{prop:pertvertex}
Let \eqref{eq:sys} have $C^1$ fields, $U=[-1,1]^m$, and a spherical degree certificate with profile $\delta$. Let $\mathsf j\ge0$ be an integer, and let $g'_{\mathbf s}$, $\mathbf s\in\{\pm1\}^m$, be $C^1$ fields near $0$ with $|g'_{\mathbf s}(z)-g_{\mathbf s}(z)|\le C'|z|^{\mathsf j+1}$. If $T^{\mathsf j+2}=o(\delta(T))$ as $T\to0$, then for every small $T$ every point of $B_{\delta(T)/2}$ is reached at time $T$ by a finite concatenation of arcs of the fields $g'_{\mathbf s}$, and the family $\{g'_{\mathbf s}\}$ is STLC in Agrachev's sense. If the fields are analytic and the certificate has order $Q$, the hypothesis holds when $g'_{\mathbf s}$ and $g_{\mathbf s}$ have the same Taylor polynomials of order $\lfloor Q\rfloor$ at $0$ for every $\mathbf s$.
\end{proposition}
\begin{proof}
Index the standard basis of $\R^{2^m}$ by $\mathbf s\in\{\pm1\}^m$, let $\Delta:=\Simp_{2^m}$, and consider the systems \eqref{eq:aff} with $W=\Delta$ and fields $g_{\mathbf s}$, respectively $g'_{\mathbf s}$; we write $E_T$ and $E'_T$ for their end-point maps on $\Wc_T$. For $u\in[-1,1]^m$ let $\ell(u)\in\Delta$ have the components $\ell(u)_{\mathbf s}:=\prod_{i=1}^m\frac{1+s_iu_i}2$. These are the probabilities of a product of independent signs with means $u_1,\dots,u_m$, so $\sum_{\mathbf s}\ell(u)_{\mathbf s}s_i=u_i$ and $\sum_{\mathbf s}\ell(u)_{\mathbf s}g_{\mathbf s}=f_0+\sum_{i=1}^mu_if_i$. Hence the trajectory of \eqref{eq:sys} with a control $u$ coincides with the trajectory of the relaxed system with fields $g_{\mathbf s}$ and control $\ell\circ u$. The map $\ell$ is Lipschitz on $[-1,1]^m$, so $u\mapsto\ell\circ u$ is $L^1$-continuous, and $\ell\circ\sigma_T$ is a spherical degree certificate with profile $\delta$ for the relaxed system with fields $g_{\mathbf s}$. Here $C_W=1$, so Lemma~\ref{lem:gron}(iii) and the hypothesis give $\sup_{\Wc_T}|E'_T-E_T|\le C''T^{\mathsf j+2}\le\delta(T)/4$ for small $T$.
Order $\{\pm1\}^m$ as $\mathbf s_1,\dots,\mathbf s_{2^m}$. For $\mathsf n\in\N$, $\mathsf h=T/\mathsf n$, $I_l$ as above and $w\in\Wc_T$, let $\bar w_l:=\mathsf h^{-1}\int_{I_l}w\,ds\in\Delta$, and let $\mathcal S_{\mathsf h}(w)$ be the control equal to $e_{\mathbf s_k}$ on the interval of $I_l$ which starts at $l\mathsf h+\mathsf h\sum_{k'<k}\bar w_{l,\mathbf s_{k'}}$ and has length $\mathsf h\bar w_{l,\mathbf s_k}$. Then $\mathcal S_{\mathsf h}(w)$ is a concatenation of at most $2^m\mathsf n$ arcs of the fields $g'_{\mathbf s}$, and $\int_{I_l}(\mathcal S_{\mathsf h}(w)-w)\,ds=0$ for every $l$. The end-points of the intervals depend linearly on the averages $\bar w_l$, so $\|\mathcal S_{\mathsf h}(w)-\mathcal S_{\mathsf h}(w')\|_{L^1(0,T)}\le C_m\|w-w'\|_{L^1(0,T)}$ with $C_m$ depending only on $m$. The proof of Lemma~\ref{lem:chat}, with $\Pi(t):=\int_0^t(\mathcal S_{\mathsf h}(w)-w)\,ds$ and the fields $g'_{\mathbf s}$ in place of $f_i$, gives $|E'_T(\mathcal S_{\mathsf h}(w))-E'_T(w)|\le C'_{\rm ch}T\mathsf h$ with $C'_{\rm ch}$ depending only on $m$ and on $C^1$ bounds of the $g'_{\mathbf s}$. Choose $\mathsf n$ with $C'_{\rm ch}T\mathsf h\le\delta(T)/4$. Then $E'_T\circ\mathcal S_{\mathsf h}$ is $L^1$-continuous on $\Wc_T$ and $\sup_{\Wc_T}|E'_T\circ\mathcal S_{\mathsf h}-E_T|\le\delta(T)/2$, and Theorem~\ref{thm:robust}(ii), applied to the relaxed system with fields $g_{\mathbf s}$ and its certificate $\ell\circ\sigma_T$, gives $B_{\delta(T)/2}\subset E'_T(\mathcal S_{\mathsf h}(\Wc_T))$. Since $\A_t$ increases with $t$ and every point of $B_{\delta(T)/2}$ is reached at time $T<t$, $0\in\inter\A_t$ for every $t>0$. The last statement follows as in Theorem~\ref{thm:robust}(iv).
\end{proof}
\subsection{Bounded switching forces polynomial growth}
The following is the implication (c)$\Rightarrow$(b) reported in \cite{agr}; we include a proof because we use it.
\begin{proposition}\label{prop:bdd}
Let $g_1,\dots,g_{\bar m}$ be analytic near $0$. If for some $N_3$ one has $0\in\inter\A_t(N_3)$ for all $t>0$, then there are $c>0$ and $Q$ with $B_{ct^Q}\subset\A_t(N_3)$ for all small $t$.
\end{proposition}
\begin{proof}
For $t_0$ small the flows $(\tau,z)\mapsto e^{\tau g_j}(z)$ are analytic on a neighbourhood of $[0,t_0]\times\overline B_{r_0}$. For each word $(j_1,\dots,j_{N_3+1})$ the map $\tau\mapsto e^{\tau_{N_3+1}g_{j_{N_3+1}}}\circ\dots\circ e^{\tau_1g_{j_1}}(0)$ is analytic on a neighbourhood of the compact simplex $\{\tau_i\ge0,\ \sum_{i=1}^{N_3+1}\tau_i\le t_0\}$, so its restriction to the simplex is definable in $\Ran$. Let $\mathcal S_t$ be the set reached in time at most $t$ with at most $N_3+1$ arcs, a finite union of images of such simplices. Then $\{(t,z):t\in(0,t_0],\ z\in\mathcal S_t\}$ is definable in $\Ran$, and so is $g(t):=\sup\{\rho\in[0,1]:B_\rho\subset\mathcal S_t\}$ on $(0,t_0]$. As $\A_t(N_3)\subset\mathcal S_t$, the hypothesis gives $g(t)>0$, and Fact~\ref{fact:pb} gives $g(t)\ge ct^Q$ for small $t$. Since $\mathcal S_{t/2}\subset\A_t(N_3)$, we get $B_{c(t/2)^Q}\subset\A_t(N_3)$.
\end{proof}
\subsection{The fold}
\begin{proposition}[Fold model]\label{prop:fold}
Let $K=[-1,1]^2$ and, in complex notation, $\mathsf P(x,y)=x^2+iy$ and $\mathcal F=\mathsf P^2$, that is $\mathcal F(x,y)=(x^4-y^2,\,2x^2y)$. Then:
\begin{enumerate}[(i)]
\item $\mathcal F([-\delta,\delta]^2)\supset\overline B_{\delta^4}$ for $0<\delta\le1$;
\item there is no continuous $\sigma:S^1\to K$ with $0\notin\mathcal F(\sigma(S^1))$ and $\ind(\mathcal F\circ\sigma,0)\ne0$;
\item for $0<\epsilon\le1$, $\mathcal F_\epsilon:=(\mathsf P+\epsilon)^2$ satisfies $\sup_K|\mathcal F_\epsilon-\mathcal F|\le4\epsilon$ and $0\notin\mathcal F_\epsilon(K)$.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) $\mathsf P$ maps $[-\delta,\delta]^2$ onto $\{0\le\operatorname{Re}\le\delta^2,\ |\operatorname{Im}|\le\delta\}$, which contains the closed right half-disc of radius $\delta^2$, since $\delta^2\le\delta$; squaring maps this half-disc onto $\overline B_{\delta^4}$. (ii) $\mathcal F^{-1}(0)=\{0\}$, so $\sigma(S^1)\subset K\setminus\{0\}$ and $\mathsf P\circ\sigma$ takes values in $\{\operatorname{Re}\ge0\}\setminus\{0\}$, which is star-shaped with respect to $1$. So $\mathsf P\circ\sigma$ is null-homotopic there, and $\mathcal F\circ\sigma=(\mathsf P\circ\sigma)^2$ is null-homotopic in $\mathbb C\setminus\{0\}$. (iii) $\operatorname{Re}(\mathsf P+\epsilon)\ge\epsilon>0$, and $|\mathcal F_\epsilon-\mathcal F|=\epsilon|2\mathsf P+\epsilon|=\epsilon\big((2x^2+\epsilon)^2+4y^2\big)^{1/2}\le\sqrt{13}\,\epsilon<4\epsilon$ on $K$.
\end{proof}
Thus a polynomial map of a compact convex set can cover polynomial balls while having no spherical certificate and an unstable ball, and the Hopf model shows that a stable ball need not carry a spherical certificate. For analytic control systems neither phenomenon occurs (Theorem~\ref{thmB}). The dynamics enters through concatenation (Lemmas~\ref{lem:incr}, \ref{lem:avg}, \ref{lem:home}) and through accessibility at small scales (Proposition~\ref{prop:rays}): controls can be shrunk in time and composed, which a general analytic map does not allow.
\section{Averaging by concatenation and tame frames}\label{sec:average}
Concatenation, used many times, turns continuous one-parameter families of controls with small end-points into spherical certificates, with no loss in the exponent. The mechanism is an averaging principle: composing many short flows near an equilibrium adds their end-points, up to a relative error $O(T)$. The same estimate drives the homing step of Section~\ref{sec:homing}. Throughout this section \eqref{eq:aff} has $W$ convex and $C^1$ fields on a neighbourhood of $\overline B_{r_0}$, with $b,\Lambda,C_F$ as in Section~\ref{sec:prelim}; $E_\tau$ denotes the end-point map from $0$ at time $\tau$.
\subsection{Composition of short flows}
For $w\in\Wc_\tau$ and $z$ near $0$ let $\Phi_w(z):=E_\tau(z;w)$; thus $\Phi_w(0)=E_\tau(w)$ and $E_{\tau+\tau'}(w*w')=\Phi_{w'}(\Phi_w(0))$.
\begin{lemma}[Flow increments]\label{lem:incr}
If $\Lambda\tau\le1$ and the trajectories of $w$ from $0$ and from $z$ stay in $\overline B_{r_0}$ on $[0,\tau]$, then
$|\Phi_w(z)-z-E_\tau(w)|\le(e^{\Lambda\tau}-1)|z|\le2\Lambda\tau|z|$.
\end{lemma}
\begin{proof}
Let $e(t)$ be the difference of the two trajectories, with $e(0)=z$. Then $|\dot e|\le\Lambda|e|$, so $|e(t)|\le e^{\Lambda t}|z|$ by Gronwall's lemma, and $|e(\tau)-e(0)|\le\int_0^\tau\Lambda|e(s)|\,ds\le(e^{\Lambda\tau}-1)|z|$. Moreover $e(\tau)-e(0)=\Phi_w(z)-E_\tau(w)-z$. Finally $e^x-1\le(e-1)x\le2x$ for $0\le x\le1$, by convexity.
\end{proof}
\begin{lemma}[Averaging]\label{lem:avg}
Let $q_1,\dots,q_{\mathcal M}\in\Wc_\tau$ with $|E_\tau(q_k)|\le a$ for $k=1,\dots,\mathcal M$, let $T=\mathcal M\tau$, and assume $4\Lambda T\le1$ and $2\mathcal Ma+b\tau\le r_0$. Then $q=q_1*\dots*q_{\mathcal M}\in\Wc_T$ satisfies
\[
\Big|E_T(q)-\sum_{k=1}^{\mathcal M}E_\tau(q_k)\Big|\le4\Lambda T\,\mathcal Ma .
\]
\end{lemma}
\begin{proof}
Let $z_0=0$ and $z_k=\Phi_{q_k}(z_{k-1})$ for $k=1,\dots,\mathcal M$, so that $z_{\mathcal M}=E_T(q)$. Assume that $|z_{k-1}|\le2\mathcal Ma$. The trajectory of $q_k$ from $0$ stays in $\overline B_{b\tau}$ by Lemma~\ref{lem:gron}(i). The trajectory from $z_{k-1}$ moves with speed at most $b$ as long as it stays in $\overline B_{r_0}$, hence it stays within distance $b\tau$ of $z_{k-1}$, and therefore in $\overline B_{r_0}$, because $2\mathcal Ma+b\tau\le r_0$. Since $\Lambda\tau\le1$, Lemma~\ref{lem:incr} gives $z_k=z_{k-1}+E_\tau(q_k)+R_k$ with $|R_k|\le2\Lambda\tau|z_{k-1}|$. Hence $|z_k|\le(1+2\Lambda\tau)|z_{k-1}|+a$, and by induction $|z_k|\le ka(1+2\Lambda\tau)^k\le ka\,e^{2\Lambda T}\le2\mathcal Ma$ for $k\le\mathcal M$, because $4\Lambda T\le1$ gives $e^{2\Lambda T}\le e^{1/2}<2$. This closes the induction. Finally
\[
\Big|z_{\mathcal M}-\sum_{k=1}^{\mathcal M}E_\tau(q_k)\Big|\le\sum_{k=1}^{\mathcal M}|R_k|\le2\Lambda\tau\cdot\mathcal M\cdot2\mathcal Ma=4\Lambda T\mathcal Ma.\qedhere
\]
\end{proof}
The error is relative: it is $O(T)$ times the trivial bound $\mathcal Ma$ for the sum, and nothing about the internal structure of the $q_k$ is used. This is exactly what fails for the fold, which has no composition law.
\subsection{Tame frames}
\begin{definition}[Tame frame]\label{def:tame}
Let $\tau,\rho>0$, $K\ge1$ and $J\ge n+1$. A tame frame at scale $(\tau,\rho,K)$ is a family of $L^1$-continuous paths $\omega_j:[0,1]\to\Wc_\tau$, $j=1,\dots,J$, such that
\begin{enumerate}
\item[(F1)] $|E_\tau(\omega_j(0))|\le\rho/(16nJ)$;
\item[(F2)] $|E_\tau(\omega_j(s))|\le K\rho$ for all $s\in[0,1]$;
\item[(F3)] $\overline B_\rho\subset\conv\{E_\tau(\omega_j(1)):1\le j\le J\}$.
\end{enumerate}
The system has tame frames of order $N$ if there are $J,K,c,\tau_0$ such that for every $\tau\in(0,\tau_0]$ there is a tame frame at scale $(\tau,c\tau^N,K)$.
\end{definition}
Only (F2) is a real condition. By (F3) the targets $E_\tau(\omega_j(1))$ are reachable, and any path in the convex set $\Wc_\tau$ from a control with end-point $0$ to a control reaching the target satisfies (F1) and (F3). Condition (F2) requires that the path can be chosen so that the end-point stays at the scale $\rho$ of the target, although the trajectories themselves have size of order $\tau\gg\rho$.
\begin{theorem}[Tame frames give spherical certificates]\label{thm:average}
Let $\omega_1,\dots,\omega_J$ be a tame frame at scale $(\tau,\rho,K)$. Put $\mu:=\lceil32nJK\rceil$, $\mathcal M:=J\mu$, $T:=\mathcal M\tau$, and assume
\[T\le\min\Big\{\frac1{32nJK\Lambda},\ \frac{r_0}{4Kb}\Big\}.\]
Then there is an $L^1$-continuous $\sigma:S^{n-1}\to\Wc_T$ such that $\Gamma=E_T\circ\sigma$ satisfies, for $\xi\in S^{n-1}$,
\[
\Big|\Gamma(\xi)-\frac{\mu\rho}{2n}\xi\Big|\le\frac{\mu\rho}{4n};\quad\text{hence }|\Gamma(\xi)|\ge\frac{\mu\rho}{4n}\ge\rho\ \text{ and }\ \ind(\Gamma,0)=1 .
\]
Consequently, if the system has tame frames of order $N$, it has a spherical degree certificate of order $N-1$, with profile $\delta(T)\ge c\,(T/(J\mu))^N$.
\end{theorem}
\begin{proof}
Let $y_j:=E_\tau(\omega_j(1))$; by (F2), $|y_j|\le K\rho$. By (F3) and Lemma~\ref{lem:bary} there is an affine $\varphi:\R^n\to\R^J$ with $\varphi(\overline B_{\rho/n})\subset\Simp_J$ and $\sum_{j=1}^J\varphi_j(v)y_j=v$. For $\xi\in S^{n-1}$ let $\mathfrak w(\xi):=\varphi(\rho\xi/(2n))\in\Simp_J$ and, for $i=1,\dots,\mu$,
\[
s_{j,i}(\xi):=\min\{1,\max\{0,\,\mu\mathfrak w_j(\xi)-(i-1)\}\}\in[0,1],
\]
so that $\sum_{i=1}^\mu s_{j,i}=\mu\mathfrak w_j$ (as $0\le\mu\mathfrak w_j\le\mu$), at most one $s_{j,i}$ lies in $(0,1)$ for each $j$, and $\xi\mapsto s_{j,i}(\xi)$ is continuous. Let $\sigma(\xi)$ be the concatenation, in a fixed order of the $\mathcal M$ slots, of the controls $\omega_j(s_{j,i}(\xi))$, $1\le j\le J$, $1\le i\le\mu$, each of duration $\tau$. It is $L^1$-continuous, since each slot is and concatenation with fixed durations is continuous.
For each $j$ we write
\[
\sum_{i=1}^\mu E_\tau(\omega_j(s_{j,i}))=\mu\mathfrak w_jy_j+\sum_{i=1}^\mu\big(E_\tau(\omega_j(s_{j,i}))-s_{j,i}y_j\big).
\]
In the last sum, slots with $s_{j,i}=1$ contribute $0$, slots with $s_{j,i}=0$ contribute at most $\rho/(16nJ)$ each by (F1), and the fractional slot contributes at most $2K\rho$ by (F2) and $|y_j|\le K\rho$. Summing over $j$, and using $\sum_{j=1}^J\mathfrak w_jy_j=\rho\xi/(2n)$,
\[
\Big|\sum_{j=1}^J\sum_{i=1}^\mu E_\tau(\omega_j(s_{j,i}))-\frac{\mu\rho}{2n}\xi\Big|\le2JK\rho+\mathcal M\frac{\rho}{16nJ}\le\frac{\mu\rho}{16n}+\frac{\mu\rho}{16n}=\frac{\mu\rho}{8n},
\]
because $\mu\ge32nJK$. To estimate the composition error we apply Lemma~\ref{lem:avg} with $a=K\rho$. By (F3), $\rho\le|y_j|$ for some $j$, and $|E_\tau|\le b\tau$ by Lemma~\ref{lem:gron}(i), so $\rho\le b\tau$; hence $2\mathcal MK\rho+b\tau\le3K b\,\mathcal M\tau=3KbT\le r_0$, and $4\Lambda T\le1$. The error is at most $4\Lambda T\mathcal MK\rho=4\Lambda TJK\cdot\mu\rho\le\mu\rho/(8n)$, by the assumption on $T$. Altogether $|\Gamma(\xi)-\frac{\mu\rho}{2n}\xi|\le\frac{\mu\rho}{4n}$. The homotopy $(1-\lambda)\Gamma+\lambda\frac{\mu\rho}{2n}\xi$ avoids $0$, so $\ind(\Gamma,0)=1$ by (D1) and (D3), and $|\Gamma(\xi)|\ge\frac{\mu\rho}{4n}\ge8JK\rho\ge\rho$. For the last statement take $\tau=T/(J\mu)$ with $\mu$ fixed, which is possible for $T$ small, since then the tame frame at scale $(\tau,c\tau^N,K)$ exists and $\delta(T)\ge\rho=c\tau^N$.
\end{proof}
\begin{remark}\label{rem:average}
The exponent is preserved: tame frames at scale $\tau^N$ give a certificate with profile $\gtrsim T^N$. The theorem fails for general analytic maps although its hypotheses make sense for them: the sublevel sets $\{|\mathcal F|<r\}=\{x^4+y^2<r\}$ of the fold are convex, so segments from $0$ are tame, and the Hopf map is linear along the rays $s\mapsto\sqrt sz$; neither has a spherical certificate. The difference is Lemma~\ref{lem:avg}: end-points of control systems can be added. Averaging has its own limitation, anisotropy: Lemma~\ref{lem:avg} controls errors by $O(T)$ times the Euclidean size of the partial sums, so differentials of size $T^N$ in directions of high order cannot be summed in this way. This is why the proof of Theorem~\ref{thmA} avoids summing differentials altogether.
\end{remark}
\begin{proposition}[Exact selections give tame frames]\label{prop:sel2tame}
If for some $\tau$ there is an $L^1$-continuous $\sigma:\overline B_r\to\Wc_\tau$ with $E_\tau\circ\sigma=\mathrm{id}$, then there is a tame frame at scale $(\tau,r/(2n),n)$ with $J=n+1$.
\end{proposition}
\begin{proof}
Let $y_0,\dots,y_n$ be the vertices of a regular simplex with circumradius $r/2$, hence inradius $r/(2n)$, and $\omega_j(s):=\sigma(sy_j)$. Then $E_\tau(\omega_j(s))=sy_j$, so (F1) holds since $E_\tau(\omega_j(0))=0$, (F2) holds with $\rho=r/(2n)$ and $K=n$ because $|sy_j|\le r/2=n\rho$, and (F3) holds because the simplex $\conv\{y_j\}$ contains $\overline B_{r/(2n)}$.
\end{proof}
\section{Regular families of controls and persistence}\label{sec:regular}
In this section and in Sections~\ref{sec:acc}--\ref{sec:cons} we consider systems
\begin{equation}\label{eq:gen}
\dot z=F(z,u),\qquad z(0)=0,\quad u(t)\in U,
\end{equation}
under the following standing assumptions.
\begin{itemize}
\item[(R)] $U\subset\R^m$ is compact and convex, $0\in U$; $F$ is of class $C^2$ on a neighbourhood of $\overline B_{r_0}\times U$ and $F(0,0)=0$. We fix $V\ge\max\{1,\max_{u\in U}|u|\}$ and constants $b_0,L_1,L_2$ with $|F|\le b_0$, $|DF|\le L_1$, $|D^2F|\le L_2$ on $\overline B_{r_0}\times U$, where $D$ is the derivative in $(z,u)$; and $T_0:=\min\{1,r_0/(4b_0)\}$.
\end{itemize}
For $T\le T_0$, trajectories starting in $\overline B_{r_0/2}$ stay in $\overline B_{3r_0/4}$ on $[0,T]$. For control-affine systems \eqref{eq:sys}, (R) holds as soon as the fields are $C^2$.
Cut-off. Let $\mathcal K\subset\R^n$ be compact and let $F$ be $C^2$ on a neighbourhood $\mathcal W$ of $\mathcal K\times U$. Choose $\chi\in C^\infty_c(\mathcal W)$ with $\chi=1$ on a neighbourhood of $\mathcal K\times U$, and put $F^\sharp:=\chi F$, extended by $0$. Then $F^\sharp\in C^2(\R^n\times\R^m;\R^n)$ has bounded derivatives up to order two and coincides with $F$ near $\mathcal K\times U$; so a trajectory of $F$ which stays in $\mathcal K$ under a control with values in $U$ is also a trajectory of $F^\sharp$. This lets us apply the theory of \cite{son98}, which is formulated for open state and control sets, without any restriction on the controls.
\subsection{Definition and operations}
\begin{definition}[Regular families]\label{def:reg}
Let $T\in(0,1]$ and let $\mathcal D\subset\R^s$ be a compact convex set with non-empty interior. A regular family on $\mathcal D$ of duration $T$ with at most $P$ pieces is a map $\Xi:\mathcal D\to\Uc_T$ given by the following data: reference durations $h_1,\dots,h_P\in[0,T]$; for each $i=1,\dots,P$, controls $v_{i1},\dots,v_{iP}\in L^\infty([0,h_i];\R^m)$ with $\|v_{il}\|_{L^\infty(0,h_i)}\le V$; and functions $\theta_i\in C^2(\mathcal D;\R^P)$, $\lambda_i\in C^2(\mathcal D;[0,1])$, such that for every $\beta\in\mathcal D$
\begin{enumerate}[(i)]
\item $u_i(\beta):=\sum_{l=1}^P\theta_{il}(\beta)v_{il}$ takes values in $U$ a.e.\ on $[0,h_i]$, and
\item $\sum_{i=1}^P\lambda_i(\beta)h_i=T$.
\end{enumerate}
Then $\Xi(\beta):=\pi_1(\beta)*\cdots*\pi_P(\beta)$, where $\pi_i(\beta)(s):=u_i(\beta)\big(s/\lambda_i(\beta)\big)$ for $s\in[0,\lambda_i(\beta)h_i]$ (the empty control if $\lambda_i(\beta)h_i=0$). The size of $\Xi$ is
\[
\mathfrak S(\Xi):=\max\Big\{1,\ \sup_{\mathcal D}|D\theta_i|,\ \sup_{\mathcal D}|D^2\theta_i|,\ \sup_{\mathcal D}|D\lambda_i|,\ \sup_{\mathcal D}|D^2\lambda_i|:\ 1\le i\le P\Big\}.
\]
\end{definition}
Each piece is thus a $C^2$-parametrised linear combination of fixed controls, run with a $C^2$-parametrised time dilation. A regular family is $C^2$ in its finitely many parameters, but the map $\beta\mapsto\Xi(\beta)$ is in general only continuous into $L^1$: moving a switching time is not a differentiable operation on $L^1$.
\begin{lemma}[Operations]\label{lem:regops}
Let $\Xi$ be a regular family on $\mathcal D$ of duration $T$ with at most $P$ pieces.
\begin{enumerate}[(i)]
\item $\beta\mapsto\Xi(\beta)$ is $L^1$-continuous.
\item If $\mathcal D'\subset\R^{s'}$ is compact convex with non-empty interior and $\psi\in C^2(\mathcal D';\mathcal D)$, then $\Xi\circ\psi$ is regular on $\mathcal D'$ with the same pieces and $\mathfrak S(\Xi\circ\psi)\le\mathfrak S(\Xi)\max\{1,x,x^2+y\}$, where $x:=\sup_{\mathcal D'}|D\psi|$ and $y:=\sup_{\mathcal D'}|D^2\psi|$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) Pieces with $h_i=0$ are empty for every $\beta$ and are omitted. For the others, the map $\beta\mapsto u_i(\beta)$ is $L^1$-continuous, since the $\theta_{il}$ are continuous and the $v_{il}$ bounded. With $\tilde v_i(\beta)(r):=u_i(\beta)(h_ir)$, $r\in[0,1]$, which is again $L^1$-continuous in $\beta$ and $U$-valued, we have $\pi_i(\beta)=\tilde v_i(\beta)^{(\lambda_i(\beta)h_i)}$ with dilation factors $\lambda_i(\beta)h_i\in[0,1]$, and Lemma~\ref{lem:concat} applies; the zero control which completes the concatenation in Lemma~\ref{lem:concat} has length zero here, by (ii) of Definition~\ref{def:reg}.
(ii) The data of $\Xi\circ\psi$ are those of $\Xi$ with $\theta_i\circ\psi$ and $\lambda_i\circ\psi$, which satisfy (i) and (ii) of Definition~\ref{def:reg} at every point of $\mathcal D'$. They are of class $C^2(\mathcal D')$, with derivatives given by the chain rule, $D(\theta_i\circ\psi)=D\theta_i\,D\psi$ and $D^2(\theta_i\circ\psi)=D^2\theta_i[D\psi\cdot,D\psi\cdot]+D\theta_i\,D^2\psi$, where $D\theta_i$ and $D^2\theta_i$ are the continuous extensions to $\mathcal D$. This is clear where $\psi$ takes values in $\inter\mathcal D$; in general fix $\beta_*\in\inter\mathcal D$ and put $\psi_\epsilon:=(1-\epsilon)\psi+\epsilon\beta_*$, which maps $\mathcal D'$ into $\inter\mathcal D$ for $\epsilon\in(0,1]$ by convexity. As $\epsilon\to0$, $\theta_i\circ\psi_\epsilon\to\theta_i\circ\psi$ and the chain-rule expressions for $\psi_\epsilon$ converge to those for $\psi$, uniformly on $\mathcal D'$, by uniform continuity of $\theta_i,D\theta_i,D^2\theta_i$ on $\mathcal D$; hence the claim. The same holds for the $\lambda_i$. With $x=\sup_{\mathcal D'}|D\psi|$ and $y=\sup_{\mathcal D'}|D^2\psi|$ the suprema of $|D(\theta_i\circ\psi)|$ and of $|D^2(\theta_i\circ\psi)|$ are bounded by $\mathfrak S(\Xi)\,x$ and by $\mathfrak S(\Xi)(x^2+y)$ respectively, likewise for the $\lambda_i$, and the entry $1$ in the definition of the size is bounded by $\mathfrak S(\Xi)$. Hence $\mathfrak S(\Xi\circ\psi)\le\mathfrak S(\Xi)\max\{1,x,x^2+y\}$.
\end{proof}
\subsection{Regularity and comparison}
\begin{lemma}[$C^2$ dependence on the initial state]\label{lem:carath}
Let $\mathcal X\subset\R^d$ be open, $f:\R^p\times\mathcal X\to\R^d$ of class $C^2$, $H>0$ and $\nu\in L^\infty([0,H];\R^p)$. Let $\mathcal G\subset\mathcal X$ be the set of $x_0$ for which $\dot\xi=f(\nu(t),\xi)$, $\xi(0)=x_0$, has an absolutely continuous solution $\xi(\cdot;x_0)$ on $[0,H]$ with values in $\mathcal X$. Then this solution is unique, $\mathcal G$ is open, and $x_0\mapsto\xi(t;x_0)$ is of class $C^2$ on $\mathcal G$ for every $t\in[0,H]$. For $a_1,a_2\in\R^d$ the functions $y_j:=D_{x_0}\xi[a_j]$ and $y_{12}:=D^2_{x_0}\xi[a_1,a_2]$ are the solutions of
\begin{gather*}
\dot y_j=D_xf\,y_j,\quad y_j(0)=a_j;\qquad
\dot y_{12}=D_xf\,y_{12}+D_x^2f[y_1,y_2],\quad y_{12}(0)=0,
\end{gather*}
with the derivatives of $f$ evaluated at $(\nu(t),\xi(t;x_0))$.
\end{lemma}
\begin{proof}
We use \cite{son98}. The equation is the time-invariant system $\dot x=f(x,\nu)$ with open state set $\mathcal X$ and open control set $\R^p$, whose right-hand side is $C^2$; it is a continuous-time system of class $C^2$ in the sense of \cite[Defs.~2.6.1 and~2.6.6]{son98}, and $\nu$ is a measurable essentially bounded control. Uniqueness is \cite[Lemma~2.6.2]{son98}. By \cite[Theorem~1, parts~1 and~3, p.~57]{son98}, the set of pairs (initial state, control) for which the solution exists on the whole interval is open, and the end-point map is of class $C^1$ on it, its differential being the solution of the variational equation \cite[(2.35)]{son98}. Taking the control equal to $\nu$ (restricted to $[0,t]$) gives that $\mathcal G$ is open, that $x_0\mapsto\xi(t;x_0)$ is $C^1$, and the equation for $y_j$.
For the second order we argue as in the proof of \cite[Lemma~4.2.2, p.~149]{son98}. Consider the system on $\mathcal X\times\R^d$
\[
\dot x=f(x,\nu),\qquad\dot y=D_xf(x,\nu)\,y .
\]
Its right-hand side is $C^1$ because $f$ is $C^2$. For the initial state $(x_0,a_1)$ the component $y$ is $y_1(t)=D_{x_0}\xi(t;x_0)[a_1]$, by the first part. Theorem~1 applied to this system shows that $(x_0,a_1)\mapsto(\xi(t;x_0),y_1(t))$ is $C^1$ on $\mathcal G\times\R^d$. Taking $a_1$ in the canonical basis, all first partial derivatives of $\xi(t;\cdot)$ are $C^1$, that is, $\xi(t;\cdot)\in C^2$. By the variational equation of the extended system, namely $\dot{\delta x}=D_xf\,\delta x$, $\dot{\delta y}=D_xf\,\delta y+D_x^2f[\delta x,y]$, the derivative of $y_1$ in the direction $a_2$ is $\delta y$ with $\delta x=y_2$, $y=y_1$, $\delta x(0)=a_2$, $\delta y(0)=0$; that is, it is $y_{12}$ and solves the stated equation.
\end{proof}
\begin{lemma}[Regularity]\label{lem:reg}
Let $\mathcal K\subset\R^n$ be compact and convex, and $F$ of class $C^2$ on a neighbourhood of $\mathcal K\times U$ with $|F|\le b_0$, $|DF|\le L_1$, $|D^2F|\le L_2$ on $\mathcal K\times U$. For every $P$ there is $C_{\rm reg}$, depending only on $P,V,b_0,L_1,L_2$, with the following property. Let $\Xi$ be a regular family on $\mathcal D$ of duration $T\le1$ with at most $P$ pieces, $\mathfrak S:=\mathfrak S(\Xi)$, and let $Z_0\subset\R^n$ be open and such that every trajectory from $z_0\in Z_0$ with a control $\Xi(\beta)$ stays in $\mathcal K$. Then $E(\beta,z_0):=E_T(z_0;\Xi(\beta))$ is of class $C^2$ on $\mathcal D\times Z_0$, $|E(\beta,z_0)-z_0|\le b_0T$, and on $\mathcal D\times Z_0$
\begin{gather*}
|D_\beta E|\le C_{\rm reg}T\mathfrak S,\qquad |D_\beta^2E|\le C_{\rm reg}T\mathfrak S^2,\\
|D_{z_0}E-I|\le e^{L_1T}-1,\qquad |D_{z_0}D_\beta E|\le C_{\rm reg}T\mathfrak S,\qquad |D^2_{z_0}E|\le C_{\rm reg}T .
\end{gather*}
\end{lemma}
\begin{proof}
We pass to a reference time. Let $\bar H:=\sum_{i=1}^Ph_i\le PT$, $H_i:=\sum_{l=1}^ih_l$, $H_0:=0$, and on $[H_{i-1},H_i)$ put $\lambda(r;\beta):=\lambda_i(\beta)$ and $u(r;\beta):=u_i(\beta)(r-H_{i-1})$. Let $\zeta$ solve
\[
\frac{d\zeta}{dr}=g(r,\zeta,\beta):=\lambda(r;\beta)\,F\big(\zeta,u(r;\beta)\big),\qquad\zeta(0)=z_0,\quad r\in[0,\bar H].
\]
On the $i$-th interval the substitution $s=\lambda_i(\beta)(r-H_{i-1})$ turns this equation into $\dot z=F(z,\pi_i(\beta)(s))$ on $[0,\lambda_ih_i]$; if $\lambda_i=0$, $\zeta$ is constant there and the piece is empty. Hence $\zeta(\bar H)=E_T(z_0;\Xi(\beta))$. The break points $H_i$ do not depend on $\beta$, and $g$ is measurable in $r$ and $C^2$ in $(\zeta,\beta)$. Since $|\partial_\beta u|\le PV\mathfrak S$, $|\partial^2_\beta u|\le PV\mathfrak S$, $|\partial_\beta\lambda|\le\mathfrak S$, $|\partial_\beta^2\lambda|\le\mathfrak S$, $\lambda\le1$ and $\mathfrak S\ge1$, the product rule gives
\begin{gather*}
|g|\le\lambda b_0,\qquad|\partial_\zeta g|\le\lambda L_1,\qquad|\partial_\beta g|\le\mathfrak S(b_0+L_1PV),\\
|\partial_\zeta^2g|\le\lambda L_2,\qquad|\partial_\zeta\partial_\beta g|\le C\mathfrak S,\qquad|\partial^2_\beta g|\le C\mathfrak S^2,
\end{gather*}
where $C$ depends only on $P,V,b_0,L_1,L_2$. Explicitly, $\partial_\beta g=\partial_\beta\lambda\,F+\lambda D_uF\,\partial_\beta u$, $\partial_\zeta\partial_\beta g=\partial_\beta\lambda\,D_zF+\lambda D_zD_uF\,\partial_\beta u$ and $\partial_\beta^2g=\partial_\beta^2\lambda\,F+2\partial_\beta\lambda\,D_uF\,\partial_\beta u+\lambda\big(D_u^2F[\partial_\beta u,\partial_\beta u]+D_uF\,\partial_\beta^2u\big)$, where $F$ and its derivatives are evaluated at $(\zeta,u(r;\beta))$. To differentiate we put the problem in the form of Lemma~\ref{lem:carath}. Let $F^\sharp$ be the cut-off of $F$ for $\mathcal K$ (Section~\ref{sec:regular}), let $\varepsilon_i:=\mathbf 1_{[H_{i-1},H_i)}$ and let $W_{il}(r):=v_{il}(r-H_{i-1})$ on $[H_{i-1},H_i)$, $W_{il}:=0$ elsewhere. Put $p:=P+P^2m$ and $\nu:=(\varepsilon_i,W_{il})_{i,l}\in L^\infty([0,\bar H];\R^p)$. On $\R^p\times\mathcal X$, with $\mathcal X:=\R^n\times\operatorname{int}\mathcal D$ and $x=(\zeta,\beta)$, define
\[
f\big(\nu',(\zeta,\beta)\big):=\Big(\sum_{i=1}^P\varepsilon'_i\,\lambda_i(\beta)\,F^\sharp\big(\zeta,\textstyle\sum_{l=1}^P\theta_{il}(\beta)W'_{il}\big),\ 0\Big)\in\R^n\times\R^s,\qquad\nu'=(\varepsilon',W').
\]
It is of class $C^2$, since $\theta_{il},\lambda_i\in C^2(\operatorname{int}\mathcal D)$ and $F^\sharp\in C^2$. For $r\in[H_{i-1},H_i)$ its first component at $\nu'=\nu(r)$ is $\lambda_i(\beta)F^\sharp(\zeta,u_i(\beta)(r-H_{i-1}))$. A trajectory from $z_0\in Z_0$ with control $\Xi(\beta)$ stays in $\mathcal K$ and has $u(r;\beta)\in U$ for a.e.\ $r$, where $F^\sharp=F$; hence $x(r)=(\zeta(r),\beta)$ is a solution of $\dot x=f(\nu(r),x)$, $x(0)=(z_0,\beta)$, and it is the only one by Lemma~\ref{lem:carath}. By that lemma, $E(\beta,z_0)=\zeta(\bar H)$ is $C^2$ on $\operatorname{int}\mathcal D\times Z_0$, and its derivatives solve the variational equations of Lemma~\ref{lem:carath}. Since $\dot\beta=0$, the $\beta$-components of the tangent vectors are constant, and these equations read as follows, with $\partial_\zeta g$ etc.\ evaluated along $\zeta$, where $\zeta\in\mathcal K$ and $u\in U$, so that $g=\lambda F^\sharp(\zeta,u)$ has the derivatives estimated above. Put $Y:=\partial_{z_0}\zeta$, $X:=\partial_\beta\zeta$, $X_2:=\partial_\beta^2\zeta$, $X_{\rm m}:=\partial_{z_0}\partial_\beta\zeta$ and $Y_2:=\partial^2_{z_0}\zeta$ (the derivatives with respect to a fixed direction of $\beta$ or $z_0$). Then
\begin{gather*}
Y'=\partial_\zeta g\,Y,\quad Y(0)=I;\qquad X'=\partial_\zeta g\,X+\partial_\beta g,\quad X(0)=0;\\
X_2'=\partial_\zeta g\,X_2+\partial_\zeta^2g[X,X]+2\partial_\zeta\partial_\beta g[X,\cdot]+\partial_\beta^2g,\quad X_2(0)=0;\\
X_{\rm m}'=\partial_\zeta g\,X_{\rm m}+\partial^2_\zeta g[Y,X]+\partial_\zeta\partial_\beta g[Y,\cdot],\quad X_{\rm m}(0)=0;\\
Y_2'=\partial_\zeta g\,Y_2+\partial_\zeta^2g[Y,Y],\quad Y_2(0)=0.
\end{gather*}
The coefficients of these equations are built from $\theta_i,\lambda_i$ and their derivatives, which are uniformly continuous on $\mathcal D$, and from $F^\sharp$; so they depend continuously on $\beta\in\mathcal D$ uniformly in $r$, the derivatives of $E$ extend continuously to $\mathcal D\times Z_0$, and the bounds below hold on $\mathcal D\times Z_0$. Each equation has the form $\xi'=A(r)\xi+h(r)$ with $|A|\le\lambda L_1$ and $\xi(0)=\xi_0$, so $|\xi(\bar H)|\le e^{L_1\int_0^{\bar H}\lambda(r;\beta)\,dr}\big(|\xi_0|+\int_0^{\bar H}|h(r)|\,dr\big)$. Since $\int_0^{\bar H}\lambda(r;\beta)\,dr=\sum_{i=1}^P\lambda_ih_i=T$, we get $|Y|\le e^{L_1T}$ and $|Y-I|\le\int_0^{\bar H}\lambda(r;\beta)L_1|Y(r)|\,dr\le e^{L_1T}-1$, and $|\zeta(\bar H)-z_0|\le\int_0^{\bar H}\lambda b_0\,dr=b_0T$. For $X$ the forcing is at most $C\mathfrak S$, so $|X(\bar H)|\le e^{L_1}C\mathfrak S\bar H\le CT\mathfrak S$. For $X_2$ the forcing is at most $L_2(CT\mathfrak S)^2+2C\mathfrak S\cdot CT\mathfrak S+C\mathfrak S^2\le C\mathfrak S^2$, hence $|X_2(\bar H)|\le CT\mathfrak S^2$. For $X_{\rm m}$ the forcing is at most $L_2e^{L_1}CT\mathfrak S+C\mathfrak S e^{L_1}\le C\mathfrak S$, whence $|X_{\rm m}(\bar H)|\le CT\mathfrak S$. For $Y_2$ the forcing is at most $\lambda L_2e^{2L_1}$, whose integral over $[0,\bar H]$ is at most $L_2e^{2L_1}T$.
\end{proof}
\begin{lemma}[Comparison]\label{lem:comp}
Let $\mathcal K$, $F$ be as in Lemma~\ref{lem:reg} and let $\tilde F$ satisfy the same hypotheses with the same constants. Let $\Xi$ be a regular family on $\mathcal D$ of duration $T\le1$ with at most $P$ pieces, such that the trajectories from $0$ of both systems with the controls $\Xi(\beta)$ stay in $\mathcal K$. Put $\epsilon_0:=\sup_{\mathcal K\times U}|\tilde F-F|$, $\epsilon_z:=\sup_{\mathcal K\times U}|D_z(\tilde F-F)|$ and $\epsilon_u:=\sup_{\mathcal K\times U}|D_u(\tilde F-F)|$. Then
\[
\sup_{\mathcal D}|\tilde E_T\circ\Xi-E_T\circ\Xi|\le C_{\rm reg}T\epsilon_0,\qquad \sup_{\mathcal D}|D(\tilde E_T\circ\Xi-E_T\circ\Xi)|\le C_{\rm reg}T\mathfrak S(\Xi)\,(\epsilon_0+\epsilon_u+T\epsilon_z),
\]
with $C_{\rm reg}$ depending only on $P,V,b_0,L_1,L_2$ (possibly larger than in Lemma~\ref{lem:reg}).
\end{lemma}
\begin{proof}
We use the reference time of the proof of Lemma~\ref{lem:reg}, with $\zeta,\tilde\zeta$ the trajectories of $F,\tilde F$ from $0$, and $X,\tilde X$ the corresponding $\beta$-derivatives. The difference $e:=\tilde\zeta-\zeta$ satisfies $e'=\lambda[\tilde F(\tilde\zeta,u)-F(\tilde\zeta,u)]+\lambda[F(\tilde\zeta,u)-F(\zeta,u)]$, so $|e'|\le\lambda\epsilon_0+\lambda L_1|e|$, and Gronwall's lemma together with $\int_0^{\bar H}\lambda(r;\beta)\,dr=T$ gives $|e(\bar H)|\le e^{L_1T}\epsilon_0T$; in particular $|e|\le C\epsilon_0T$ throughout. Differentiating the equations in $\beta$, the difference $\hat X:=\tilde X-X$ satisfies $\hat X(0)=0$ and
\begin{multline*}
\hat X'=\lambda D_zF(\zeta,u)\hat X+\lambda\big[D_z\tilde F(\tilde\zeta,u)-D_zF(\zeta,u)\big]\tilde X\\
+\lambda\big[D_u\tilde F(\tilde\zeta,u)-D_uF(\zeta,u)\big]\partial_\beta u+\partial_\beta\lambda\big[\tilde F(\tilde\zeta,u)-F(\zeta,u)\big].
\end{multline*}
Splitting $D_z\tilde F(\tilde\zeta,u)-D_zF(\zeta,u)=[D_z\tilde F-D_zF](\tilde\zeta,u)+[D_zF(\tilde\zeta,u)-D_zF(\zeta,u)]$ and similarly for the other brackets, the three brackets are bounded by $\epsilon_z+L_2|e|$, $\epsilon_u+L_2|e|$ and $\epsilon_0+L_1|e|$ respectively. We use $|e|\le C\epsilon_0T$, $|\tilde X|\le CT\mathfrak S$ (Lemma~\ref{lem:reg} for $\tilde F$), $|\partial_\beta u|\le PV\mathfrak S$ and $|\partial_\beta\lambda|\le\mathfrak S$. The first two forcing terms carry the factor $\lambda$, whose integral over $[0,\bar H]$ is $T$, and are bounded by $CT\mathfrak S(\epsilon_z+T\epsilon_0)\cdot T$ and $C\mathfrak S(\epsilon_u+T\epsilon_0)\cdot T$ respectively; the last is integrated over $[0,\bar H]$ with $\bar H\le PT$ and is bounded by $C\mathfrak S\epsilon_0T$. Since $|D_zF|\le L_1$, Gronwall's lemma gives $|\hat X(\bar H)|\le CT\mathfrak S(\epsilon_0+\epsilon_u+T\epsilon_z)$, because $T\le1$.
\end{proof}
\begin{lemma}[Quantitative inverse functions]\label{lem:ift}
\begin{enumerate}[(i)]
\item Let $\rho>0$ and $\Gamma:\overline B_\rho\subset\R^n\to\R^n$ of class $C^2$ with $\sup_{\overline B_\rho}|D\Gamma-I|\le\frac12$ and $|\Gamma(0)|\le\rho/8$. Then there is a $C^2$ map $\psi:\overline B_{\rho/8}\to\overline B_{\rho/2}$ with $\Gamma\circ\psi=\mathrm{id}$, $\sup_{\overline B_{\rho/8}}|D\psi|\le2$ and $\sup_{\overline B_{\rho/8}}|D^2\psi|\le8\sup_{\overline B_\rho}|D^2\Gamma|$.
\item Let $\mathcal D\subset\R^s$ be compact convex, $G\in C^2(\mathcal D;\R^n)$, $K_2\ge\sup_{\mathcal D}|D^2G|$, $K_2>0$, and $\beta^\circ\in\mathcal D$ with $\overline B(\beta^\circ,d_0)\subset\mathcal D$ and $\smin(DG(\beta^\circ))\ge\kappa>0$. Put $\rho:=\min\{\kappa^2/(2K_2),\kappa d_0\}$. If $|G(\beta^\circ)|\le\rho/8$, there is a $C^2$ map $\chi:\overline B_{\rho/8}\to\overline B(\beta^\circ,d_0)$ with $G\circ\chi=\mathrm{id}$, $\sup_{\overline B_{\rho/8}}|D\chi|\le2/\kappa$ and $\sup_{\overline B_{\rho/8}}|D^2\chi|\le8K_2/\kappa^3$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) For $|p|\le\rho/8$ let $\mathcal T_p(y):=y-\Gamma(y)+p$. Since $|D\mathcal T_p|\le\frac12$ on the convex set $\overline B_\rho$, $|\mathcal T_p(y)|\le|\mathcal T_p(y)-\mathcal T_p(0)|+|\mathcal T_p(0)|\le\frac12|y|+|\Gamma(0)|+|p|\le\frac12|y|+\frac\rho4$; so $\mathcal T_p$ is a $\frac12$-contraction of $\overline B_\rho$ into $\overline B_{3\rho/4}$, with a unique fixed point $\psi(p)$, which satisfies $|\psi(p)|\le\rho/2$ and $\Gamma(\psi(p))=p$. Moreover $|\psi(p)-\psi(p')|\le|\Gamma(\psi(p))-\Gamma(\psi(p'))|+\frac12|\psi(p)-\psi(p')|$ gives $|\psi(p)-\psi(p')|\le2|p-p'|$. At $y=\psi(p)$, an interior point of $\overline B_\rho$, $D\Gamma(y)$ is invertible with inverse of norm at most $2$ (Neumann series); the local $C^2$ inverse of $\Gamma$ near $y$ given by the inverse function theorem takes the value $y$ at $p$, is close to $\psi$ by continuity, and coincides with $\psi$ near $p$ by uniqueness of fixed points. Hence $\psi\in C^2$, $D\psi=D\Gamma(\psi)^{-1}$, and differentiating $D\Gamma(\psi)D\psi=I$ gives $D^2\psi[a,b]=-D\Gamma(\psi)^{-1}D^2\Gamma(\psi)[D\psi\,a,D\psi\,b]$, which yields the bounds.
(ii) Let $A:=DG(\beta^\circ)$ and $A^+:=A^\top(AA^\top)^{-1}$, so $AA^+=I$ and $|A^+|\le1/\kappa$. For $|y|\le\rho$, $\beta^\circ+A^+y\in\overline B(\beta^\circ,\rho/\kappa)\subset\overline B(\beta^\circ,d_0)$; put $\Gamma(y):=G(\beta^\circ+A^+y)$. Then $D\Gamma(0)=I$, $|D\Gamma(y)-I|=|(DG(\beta^\circ+A^+y)-DG(\beta^\circ))A^+|\le K_2|A^+y|\,|A^+|\le K_2\rho/\kappa^2\le\frac12$ and $|D^2\Gamma(y)|\le K_2/\kappa^2$. Apply (i) and put $\chi:=\beta^\circ+A^+\psi$; then $|A^+\psi|\le\rho/(2\kappa)\le d_0/2$, $|D\chi|\le2/\kappa$, and $|D^2\chi|\le\kappa^{-1}\cdot8K_2\kappa^{-2}$.
\end{proof}
\subsection{Regular sections}
\begin{definition}[Regular section]\label{def:RS}
Let $Q,Q'\ge1$. A system satisfying (R) has a regular section of type $(Q,Q')$ with $P$ pieces if there are $a,T_*\in(0,1]$ such that for every $T\in(0,T_*]$ there is a regular family $\Xi_T:\overline B_{aT^Q}\to\Uc_T$ with at most $P$ pieces, $\mathfrak S(\Xi_T)\le a^{-1}T^{-Q'}$ and $E_T\circ\Xi_T=\mathrm{id}$. We call $Q$ the radius exponent and $Q'$ the size exponent.
\end{definition}
Exactness forces $\mathfrak S(\Xi_T)\ge1/(C_{\rm reg}T)$ by Lemma~\ref{lem:reg}, because $D_\beta E=I$ for $E=E_T\circ\Xi_T$; so the size is necessarily large, and $Q'\ge1$ is no restriction. Only its polynomial growth matters.
\begin{proposition}[Consequences]\label{prop:RScons}
If a control-affine system \eqref{eq:sys} with $C^2$ fields has a regular section of type $(Q,Q')$, then: $B_{aT^Q}\subset\A_T$; there is an exact $L^1$-continuous section on $\overline B_{aT^Q}$; there are tame frames of order $Q$; there is a spherical degree certificate of order $Q-1$, whose profile $\delta$ satisfies $B_{\delta(T)-\epsilon}\subset E'(\Uc_T)$ for every $L^1$-continuous $E'$ with $\sup|E'-E_T|\le\epsilon<\delta(T)$; and the conclusions of Theorem~\ref{thm:robust}(iii) and of Propositions~\ref{prop:vertex} and~\ref{prop:pertvertex} hold; those of Theorem~\ref{thm:robust}(iv) hold if the fields are analytic.
\end{proposition}
\begin{proof}
The section is $L^1$-continuous by Lemma~\ref{lem:regops}(i). Proposition~\ref{prop:sel2tame} gives tame frames at scale $(T,aT^Q/(2n),n)$, hence of order $Q$, Theorem~\ref{thm:average} gives a spherical certificate of order $Q-1$, and the remaining statements follow from Theorem~\ref{thm:robust}, Proposition~\ref{prop:ess} and Propositions~\ref{prop:vertex} and~\ref{prop:pertvertex}.
\end{proof}
\subsection{Persistence}
\begin{theorem}[Persistence of regular sections]\label{thm:persist}
Let $F$ satisfy (R) and have a regular section of type $(Q,Q')$ with $P$ pieces. Let $\tilde F$ satisfy (R) with the same constants, and assume that for some integer $\mathsf j\ge0$ with $\mathsf j+2>\max\{Q,Q'\}$ and some $C'$,
\[
|\tilde F-F|\le C'|z|^{\mathsf j+1},\qquad|D_u(\tilde F-F)|\le C'|z|^{\mathsf j+1},\qquad|D_z(\tilde F-F)|\le C'|z|^{\mathsf j}\qquad\text{on }\overline B_{r_0}\times U.
\]
Then, for all small $T$, there is an exact regular right inverse $\tilde\Xi_T$ of $\tilde E_T$ on $\overline B_{(a/8)T^Q}$ with at most $P$ pieces and size $\mathfrak S(\tilde\Xi_T)\le C_{\rm p}T^{-(3Q'-1)}$, for some $C_{\rm p}$; in particular $B_{(a/8)T^Q}\subset\tilde\A_T$ for small $T$, with the same exponent $Q$, and $\tilde F$ has a regular section of type $(Q,3Q'-1)$ with $P$ pieces (with a possibly smaller constant $a$). For analytic control-affine systems the hypothesis holds when the Taylor polynomials of order $\mathsf j$ at $0$ of the fields coincide.
\end{theorem}
\begin{proof}
Let $T$ be small and $\Xi_T$ the section of $F$. Trajectories from $0$ of both systems stay in $\overline B_{b_0T}$, so in Lemmas~\ref{lem:reg} and~\ref{lem:comp}, with $\mathcal K=\overline B_{2b_0T}$ and $Z_0=B_{b_0T}$, we may take $\epsilon_0,\epsilon_u\le C'(2b_0T)^{\mathsf j+1}$ and $\epsilon_z\le C'(2b_0T)^{\mathsf j}$. Let $\Gamma:=\tilde E_T\circ\Xi_T$ on $\overline B_{aT^Q}$. Since $E_T\circ\Xi_T=\mathrm{id}$, Lemma~\ref{lem:comp} gives, on $\overline B_{aT^Q}$,
\[
|\Gamma(y)-y|\le CT^{\mathsf j+2},\qquad|D\Gamma(y)-I|\le CT\cdot a^{-1}T^{-Q'}\cdot T^{\mathsf j+1}=Ca^{-1}T^{\mathsf j+2-Q'},
\]
and Lemma~\ref{lem:reg} for $\tilde F$ gives $|D^2\Gamma(y)|\le C_{\rm reg}T\mathfrak S(\Xi_T)^2\le CT^{1-2Q'}$. As $\mathsf j+2>\max\{Q,Q'\}$, for small $T$ we have $\sup_{\overline B_{aT^Q}}|D\Gamma-I|\le\frac12$ and $|\Gamma(0)|\le CT^{\mathsf j+2}\le aT^Q/8$. Lemma~\ref{lem:ift}(i) gives $\psi:\overline B_{aT^Q/8}\to\overline B_{aT^Q}$ with $\Gamma\circ\psi=\mathrm{id}$, $\sup_{\overline B_{aT^Q/8}}|D\psi|\le2$ and $\sup_{\overline B_{aT^Q/8}}|D^2\psi|\le CT^{1-2Q'}$. Then $\tilde\Xi_T:=\Xi_T\circ\psi$ is regular by Lemma~\ref{lem:regops}(ii), $\tilde E_T\circ\tilde\Xi_T=\mathrm{id}$, and, since $T^{1-2Q'}\ge1$,
\[
\mathfrak S(\tilde\Xi_T)\le a^{-1}T^{-Q'}\max\big\{1,\,2,\,4+CT^{1-2Q'}\big\}\le a^{-1}(4+C)\,T^{-Q'}T^{1-2Q'}=:C_{\rm p}\,T^{-(3Q'-1)}.
\]
Restricting $\tilde\Xi_T$ to $\overline B_{a'T^Q}$ with $a':=\min\{a/8,C_{\rm p}^{-1}\}$ gives a regular section of type $(Q,3Q'-1)$ in the sense of Definition~\ref{def:RS}. For analytic control-affine systems, $\tilde F-F=\sum_{j=0}^mu_j(\tilde f_j-f_j)$ with $u_0=1$, where $\tilde f_j-f_j=O(|z|^{\mathsf j+1})$ and $D(\tilde f_j-f_j)=O(|z|^{\mathsf j})$ when the Taylor polynomials of order $\mathsf j$ coincide; here $D_u(\tilde F-F)=(\tilde f_j-f_j)_{j\ge1}$.
\end{proof}
For systems with regular sections, therefore, the existence of a polynomial ball with the radius exponent of the section, and of an exact regular selection on it, is determined by a finite jet. The selection itself is not: $\tilde\Xi_T=\Xi_T\circ\psi$, and $\psi$ depends on the perturbed end-point map. Likewise the theorem preserves a valid radius exponent, not the radius or the optimal exponent of the perturbed system. Compare Theorem~\ref{thm:robust}(iii), which gives the ball of the perturbed system but no section, and \cite{jaf,lu3}, which give STLC (and, in \cite{jaf}, the power bound) of the perturbed system. The type of a regular section does not depend on the constants in (R), which only affect $a$ and $T_*$.
\section{Accessibility along a ray}\label{sec:acc}
\subsection{Setting}
In this section and the next two we assume (S): $f_0,\dots,f_m$ are real-analytic on a neighbourhood of $\overline B_{r_0}\subset\R^n$, $f_0(0)=0$, and $U\subset\R^m$ is compact and convex with $0\in U$; $F(z,u):=f_0(z)+\sum_{i=1}^mu_if_i(z)$. Then $F$ satisfies (R), and we use the constants $V,b_0,L_1,L_2,T_0$ of (R). For $\tau\le T_0$ and $w\in\Uc_\tau$ let $\Phi_w(z):=E_\tau(z;w)$ for $|z|\le r_0/2$, so $E_\tau(w)=\Phi_w(0)$, and let $\A_\tau:=E_\tau(\Uc_\tau)$; since $F(0,0)=0$, $\A_s\subset\A_t$ for $s\le t$ (Lemma~\ref{lem:pad}). In (PB) we may assume $N\ge1$ and $t_0\le T_0$.
Fix $v_0:=0$ and $v_1,\dots,v_d\in U$ with $\operatorname{span}\{v_1,\dots,v_d\}=\operatorname{span}U$, and put $X_j:=F(\cdot,v_j)$, $j=0,\dots,d$; so $X_0=f_0$ and $|X_j|\le b_0$ on $\overline B_{r_0}$. For a word $\mathbf k=(k_1,\dots,k_L)\in\{0,\dots,d\}^L$ and $\tau\in[0,\infty)^L$ let $\mathsf w_{\mathbf k}(\tau)$ be the control equal to $v_{k_1}$ on a first interval of length $\tau_1$, to $v_{k_2}$ on the next interval of length $\tau_2$, and so on, and let
\[
\Psi_{\mathbf k}(\tau):=e^{\tau_LX_{k_L}}\circ\dots\circ e^{\tau_1X_{k_1}}(0)=E_{\|\tau\|_1}(\mathsf w_{\mathbf k}(\tau)).
\]
The middle expression makes sense also for $\tau\in\R^L$ with $\|\tau\|_1<T_0$ (flows in negative time), and then stays in $\overline B_{r_0/4}$, since each flow moves the state by at most $b_0|\tau_l|$.
\subsection{STLC implies the rank condition}
\begin{proposition}\label{prop:lie}
Assume (S) and $0\in\inter\A_t$ for all small $t>0$. Then the Lie algebra generated by $X_0,\dots,X_d$ has rank $n$ at $0$.
\end{proposition}
\begin{proof}
Every $u\in U$ can be written $u=\sum_{j=1}^d\mathfrak c_jv_j$ with coefficients bounded uniformly on $U$, so $F(z,u)=(1-\sum_{j=1}^d\mathfrak c_j)X_0(z)+\sum_{j=1}^d\mathfrak c_jX_j(z)$. This uses neither an interior point of $U$ nor the symmetry of $U$. Let $n_0:=\dim\operatorname{Lie}\{X_0,\dots,X_d\}(0)$ and suppose $n_0<n$. By Nagano's theorem \cite{nag66} there is an analytic submanifold of dimension $n_0$ through $0$, a neighbourhood of $0$ in the orbit of $\{X_0,\dots,X_d\}$, to which all $X_j$ are tangent; in analytic coordinates $(z',z'')\in\R^{n_0}\times\R^{n-n_0}$ near $0$ in which it is $\{z''=0\}$, the $z''$-components of all $X_j$ vanish on $\{z''=0\}$ and are therefore bounded by $K|z''|$ near $0$. Along a trajectory of \eqref{eq:sys} from $0$, $|\dot z''|\le K'|z''|$ a.e., with $K'$ independent of $u\in U$ because the coefficients $\mathfrak c_j$ are bounded, so $z''\equiv0$ by Gronwall's lemma, as long as the trajectory stays in the chart, which holds for small $t$. For small $t$ the set $\A_t$ thus lies in a submanifold of dimension less than $n$, and cannot contain a neighbourhood of $0$.
\end{proof}
\subsection{Regular rays}
\begin{proposition}[Regular rays]\label{prop:rays}
Under the assumptions of Proposition~\ref{prop:lie} there are $L\in\N$, an even integer $p\ge0$, a word $\mathbf k\in\{0,\dots,d\}^L$, a point $\varpi_*\in(0,\infty)^L$ and constants $\vartheta_1,c_1,C_D,C_{D2}>0$ such that for $0<\vartheta\le\vartheta_1$:
\begin{enumerate}[(i)]
\item $\smin\big(D\Psi_{\mathbf k}(\vartheta\varpi_*)\big)\ge c_1\vartheta^{p/2}$;
\item $\Psi_{\mathbf k}$ is analytic on $\{\tau\in\R^L:\|\tau\|_1<T_0\}$, with $|D\Psi_{\mathbf k}(\tau)|\le C_D$ and $|D^2\Psi_{\mathbf k}(\tau)|\le C_{D2}$ for $\|\tau\|_1\le T_0/2$, and $\sup_{\|\tau\|_1\le T_0/2}|D^k\Psi_{\mathbf k}(\tau)|<\infty$ for every $k\ge3$;
\item $|\Psi_{\mathbf k}(\tau)|\le b_0\|\tau\|_1$ for $\tau\in[0,\infty)^L$ with $\|\tau\|_1<T_0$;
\item $\frac32\vartheta_1\|\varpi_*\|_1\le T_0/2$.
\end{enumerate}
\end{proposition}
\begin{proof}
By Proposition~\ref{prop:lie} and the theorem of Sussmann and Jurdjevic \cite{sj72} (see \cite{kre74} for the version with bounded total time), the set $\mathcal Z$ of points reached from $0$ by concatenating integral curves of $X_0,\dots,X_d$ in positive times of total length less than $T_0$ has non-empty interior. It is the union, over the countably many words $\mathbf k$, of the images $\Psi_{\mathbf k}(\{\tau\in(0,\infty)^L:\|\tau\|_1<T_0\})$. If $D\Psi_{\mathbf k}$ had rank less than $n$ everywhere on these open sets, for every word, each image would have measure zero by Sard's theorem \cite{sard42}, and so would $\mathcal Z$. Hence there are a word $\mathbf k$ of some length $L\ge n$ and $\tau^1\in(0,\infty)^L$, $\|\tau^1\|_1<T_0$, with $\operatorname{rank}D\Psi_{\mathbf k}(\tau^1)=n$.
Flows of analytic fields are analytic in time and space, and for total time less than $T_0$ all intermediate states stay in $\overline B_{r_0/4}$; hence $\Psi_{\mathbf k}$ is analytic on the convex open set $\{\|\tau\|_1<T_0\}$, and (ii) follows by compactness of $\{\|\tau\|_1\le T_0/2\}$ and continuity of the derivatives, while (iii) holds because $|\dot z|\le b_0$.
Let $\mathfrak d(\tau):=\det\big(D\Psi_{\mathbf k}(\tau)D\Psi_{\mathbf k}(\tau)^\top\big)\ge0$, analytic on the same convex set, with $\mathfrak d(\tau^1)>0$. By the identity theorem $\mathfrak d$ does not vanish to infinite order at $0$; write its Taylor series at $0$ as $\mathfrak d=\sum_{j=p}^{\infty}\mathfrak d_j$, with $\mathfrak d_j$ homogeneous of degree $j$ and $\mathfrak d_p\not\equiv0$. A non-zero polynomial does not vanish identically on the open orthant, so there is $\varpi_*\in(0,\infty)^L$ with $\mathfrak d_p(\varpi_*)\ne0$. Since $\mathfrak d(\vartheta\varpi_*)=\vartheta^p\mathfrak d_p(\varpi_*)+O(\vartheta^{p+1})\ge0$ for small $\vartheta>0$, we have $\mathfrak d_p(\varpi_*)>0$, and $\mathfrak d(\vartheta\varpi_*)\ge\frac12\mathfrak d_p(\varpi_*)\vartheta^p$ for $\vartheta\le\vartheta_1$, where $\vartheta_1$ is also so small that (iv) holds.
If $s_1\ge\dots\ge s_n$ are the singular values of $D\Psi_{\mathbf k}(\vartheta\varpi_*)$, then $\mathfrak d=\prod_{i=1}^ns_i^2\le s_n^2C_D^{2(n-1)}$, because $s_i\le C_D$ by (ii), so $\smin\ge c_1\vartheta^{p/2}$ with $c_1:=(\frac12\mathfrak d_p(\varpi_*))^{1/2}C_D^{-(n-1)}$.
Finally, $p$ is even. By the Cauchy--Binet formula, $\mathfrak d=\sum_{I\subset\{1,\dots,L\},\,\#I=n}(m_I)^2$, where $m_I$ is the determinant of the $n\times n$ submatrix of $D\Psi_{\mathbf k}$ with columns in $I$; each $m_I$ is analytic. Let $\mu$ be the least order of vanishing at $0$ of a minor $m_I\not\equiv0$ (one exists since $\mathfrak d\not\equiv0$), and let $m_{I,\mu}$ be the homogeneous part of degree $\mu$ of $m_I$. The homogeneous part of degree $2\mu$ of $\mathfrak d$ is $\sum_{I:\,{\rm ord}_0m_I=\mu}(m_{I,\mu})^2$, a sum of squares of non-zero real polynomials and hence non-zero, and all parts of lower degree vanish. Therefore $p=2\mu$.
\end{proof}
\begin{remark}\label{rem:analytic}
Analyticity is used in Proposition~\ref{prop:lie} (Nagano's theorem), in the Taylor expansion of $\mathfrak d$ at a single point and, for the bounds on all derivatives in Proposition~\ref{prop:analytic}, through the holomorphic extension of the flows. The exponent $p$ is the order of vanishing at $0$ of the rank function $\mathfrak d$ of one word; no uniformity over families of words, and hence no o-minimal or quantitative Sard argument, is needed. The word and the ray are chosen once and for all; only the scale $\vartheta$ will depend on $T$. The case $p=0$, in which $D\Psi_{\mathbf k}$ has full rank at $\tau=0$, is included.
\end{remark}
\section{Iterated homing and the proof of Theorem~\ref{thmA}}\label{sec:homing}
\subsection{Two lemmas}
\begin{lemma}[Differentiability of a fixed flow]\label{lem:dif}
Let $w\in\Uc_\tau$, $\tau\le T_0$. Then $\Phi_w$ is of class $C^2$ on $\overline B_{r_0/2}$ and, for $z\in\overline B_{r_0/2}$,
\[
|D\Phi_w(z)-I|\le e^{L_1\tau}-1,\qquad |D^2\Phi_w(z)|\le L_2\tau\,e^{2L_1\tau}.
\]
\end{lemma}
\begin{proof}
Let $F^\sharp$ be the cut-off of $F$ for $\mathcal K=\overline B_{r_0}$ (Section~\ref{sec:regular}). Trajectories of $w$ from $\overline B_{r_0/2}$ stay in $\overline B_{3r_0/4}$, where $F^\sharp=F$, so $\Phi_w$ is the flow of $\dot z=F^\sharp(z,w(t))$, and Lemma~\ref{lem:carath} (with $\mathcal X=\R^n$, $\nu=w$) shows that $\Phi_w\in C^2$ and that its derivatives solve the variational equations. $Y=D\Phi$ solves $\dot Y=A(t)Y$, $Y(0)=I$, with $A=D_zF(z(t),w(t))$ and $|A|\le L_1$; Gronwall's lemma gives $|Y(t)|\le e^{L_1t}$ and $|Y(t)-I|\le\int_0^tL_1e^{L_1s}ds=e^{L_1t}-1$. $Z=D^2\Phi$ solves $\dot Z=AZ+D_z^2F[Y,Y]$, $Z(0)=0$, hence $|Z(\tau)|\le\int_0^\tau e^{L_1(\tau-s)}L_2e^{2L_1s}\,ds\le L_2\tau e^{2L_1\tau}$.
\end{proof}
The next lemma is the heart of the argument. It uses the reachable ball not to reach a point but to bring a point back to the origin, and it tolerates an error: what matters is that the error is a small multiple of the distance to be covered.
\begin{lemma}[Iterated homing]\label{lem:home}
Let $\tau>0$ and $M\in\N$ with $M\tau\le T_0$ and $2L_1\tau\le1$, and assume $B_r\subset\A_\tau$ with $r\le r_0/2$. If $|y|<r$, there are $\nu_1,\dots,\nu_M\in\Uc_\tau$ such that
\[
\big|E_{M\tau}(y;\nu_1*\dots*\nu_M)\big|\ \le\ (2L_1\tau)^M|y| .
\]
\end{lemma}
\begin{proof}
Put $z_0:=y$. Given $z_{j-1}$ with $|z_{j-1}|\le|y|<r$, choose $\nu_j\in\Uc_\tau$ with $E_\tau(\nu_j)=-z_{j-1}$, which is possible because $B_r\subset\A_\tau$, and let $z_j:=\Phi_{\nu_j}(z_{j-1})$. The trajectories of $\nu_j$ from $0$ and from $z_{j-1}$ stay in $\overline B_{3r_0/4}$, because $|z_{j-1}|\le r_0/2$ and $\tau\le T_0$. By Lemma~\ref{lem:incr} with $\Lambda=L_1$,
\[
|z_j|=|\Phi_{\nu_j}(z_{j-1})-z_{j-1}-E_\tau(\nu_j)|\le(e^{L_1\tau}-1)|z_{j-1}|\le2L_1\tau|z_{j-1}|\le|z_{j-1}|,
\]
where the first equality holds because $z_{j-1}+E_\tau(\nu_j)=0$. Induction on $j$ gives $|z_M|\le(2L_1\tau)^M|y|$.
\end{proof}
\subsection{Proof of Theorem~\ref{thmA}}
Fix the data of (S), the constants $(c,N,t_0)$ of (PB), and $(L,\mathbf k,\varpi_*,p,\vartheta_1,c_1,C_D,C_{D2})$ from Proposition~\ref{prop:rays}; (PB) implies STLC, so Proposition~\ref{prop:rays} applies. Put $\varpi_{\min}:=\min_{1\le l\le L}\varpi_{*,l}$ and
\begin{equation}\label{eq:consts}
q:=N\max\Big\{p,\frac p2+1\Big\},\qquad M:=\lfloor q\rfloor-N+1,\qquad K_2:=1+L_2C_D^2+2C_{D2}.
\end{equation}
Since $q\ge N$, $M\ge1$, and $M+N>q$. Constants $C_5,C_6,\dots$ below depend only on these data, and the choices are made in the order listed. Finitely many times we require $T\le T_*$, with $T_*\in(0,\min\{1,2Mt_0\}]$ small depending only on the data.
For $T\le T_*$ we fix the scales
\[
\tau_c:=\frac T{2M},\qquad \vartheta:=c_2T^N,\qquad \tau_*:=\vartheta\varpi_*,\qquad c_2:=\min\Big\{\vartheta_1,\ \frac{c}{2b_0\|\varpi_*\|_1(2M)^N},\ \frac1{6\|\varpi_*\|_1}\Big\}.
\]
Then $\vartheta\le\vartheta_1$, $\frac32\vartheta\|\varpi_*\|_1\le T^N/4\le T/4$, and, with $y_0:=\Psi_{\mathbf k}(\tau_*)$, Proposition~\ref{prop:rays}(iii) gives
\begin{equation}\label{eq:y0}
|y_0|\le b_0\|\varpi_*\|_1\,c_2T^N\le\tfrac12c\,\tau_c^N ,
\end{equation}
by the choice of $c_2$, since $\tau_c^N=T^N/(2M)^N$.
We now perform the homing. Since $\tau_c\le t_0$, (PB) gives $B_{c\tau_c^N}\subset\A_{\tau_c}$, and $|y_0|<c\tau_c^N$ by \eqref{eq:y0}. For $T$ small, $M\tau_c=T/2\le T_0$, $2L_1\tau_c\le1$ and $c\tau_c^N\le r_0/2$, so Lemma~\ref{lem:home} gives controls $\nu_1,\dots,\nu_M\in\Uc_{\tau_c}$ with
\begin{equation}\label{eq:resid}
|\Psi_{\rm tail}(y_0)|\le(2L_1\tau_c)^M|y_0|\le C_5T^{M+N},
\end{equation}
where $\Psi_{\rm tail}:=\Phi_{\nu_M}\circ\dots\circ\Phi_{\nu_1}$ and we used $2L_1\tau_c=L_1T/M$ and \eqref{eq:y0}. By Lemma~\ref{lem:dif}, $\Psi_{\rm tail}$ is $C^2$ on $\overline B_{r_0/4}$ (the intermediate states stay in $\overline B_{r_0/2}$ for $T$ small). Since $|\prod_{j=1}^MA_j-I|\le\prod_{j=1}^M(1+|A_j-I|)-1$ for matrices $A_j$ (expand the product telescopically), the chain rule and Lemma~\ref{lem:dif} give
\[
\sup_{\overline B_{r_0/4}}|D\Psi_{\rm tail}-I|\le e^{L_1M\tau_c}-1=e^{L_1T/2}-1\le\tfrac12
\]
for $T$ small. Writing $\Upsilon_{j-1}:=\Phi_{\nu_{j-1}}\circ\dots\circ\Phi_{\nu_1}$, with $\Upsilon_0:=\mathrm{id}$, the second derivative $D^2\Psi_{\rm tail}$ is the sum over $j=1,\dots,M$ of the terms
\[
D\Phi_{\nu_M}\cdots D\Phi_{\nu_{j+1}}\,D^2\Phi_{\nu_j}[D\Upsilon_{j-1}\cdot,D\Upsilon_{j-1}\cdot],
\]
and each of them is bounded by $e^{L_1(M-j)\tau_c}\,L_2\tau_ce^{2L_1\tau_c}\,e^{2L_1(j-1)\tau_c}\le L_2\tau_ce^{2L_1\tau_c}e^{2L_1M\tau_c}$, whence
\[
\sup_{\overline B_{r_0/4}}|D^2\Psi_{\rm tail}|\ \le\ M\,L_2\tau_ce^{2L_1\tau_c}e^{2L_1M\tau_c}\ =\ L_2\tfrac T2\,e^{2L_1\tau_c+L_1T}\ \le\ L_2
\]
for $T$ small.
Next we study the composed map. Let $d_0:=\frac12\vartheta\varpi_{\min}$ and $G:=\Psi_{\rm tail}\circ\Psi_{\mathbf k}$ on $\overline B(\tau_*,d_0)\subset\R^L$. Every $\tau$ in this ball has $\tau_l\in[\frac12\vartheta\varpi_{*,l},\frac32\vartheta\varpi_{*,l}]$, because $d_0\le\frac12\vartheta\varpi_{*,l}$ for every $l$; so $\tau\in(0,\infty)^L$ and $\|\tau\|_1\le\frac32\vartheta\|\varpi_*\|_1\le\min\{T_0/2,T/4\}$ by Proposition~\ref{prop:rays}(iv) and the choice of $c_2$; moreover $|\Psi_{\mathbf k}(\tau)|\le b_0\|\tau\|_1\le r_0/4$ for $T$ small. By the chain rule, $D^2G=D^2\Psi_{\rm tail}[D\Psi_{\mathbf k}\cdot,D\Psi_{\mathbf k}\cdot]+D\Psi_{\rm tail}D^2\Psi_{\mathbf k}$, the estimates above and Proposition~\ref{prop:rays}(ii),
\[
\sup_{\overline B(\tau_*,d_0)}|D^2G|\le L_2C_D^2+\tfrac32C_{D2}\le K_2 .
\]
The constant $K_2$ is positive also when $\Psi_{\mathbf k}$ and $\Psi_{\rm tail}$ are affine, as required in Lemma~\ref{lem:ift}(ii). Since $DG=D\Psi_{\rm tail}\,D\Psi_{\mathbf k}$ and $\smin(D\Psi_{\rm tail})\ge\frac12$ (because $|D\Psi_{\rm tail}-I|\le\frac12$),
\[
\smin(DG(\tau_*))\ \ge\ \smin(D\Psi_{\rm tail}(y_0))\,\smin(D\Psi_{\mathbf k}(\tau_*))\ \ge\ \tfrac12c_1\vartheta^{p/2}=:\kappa ;
\]
indeed, if $A$ is $n\times L$ with $AA^\top\ge s^2I$ and $\mathsf B$ is $n\times n$ invertible, then $(\mathsf BA)(\mathsf BA)^\top=\mathsf B(AA^\top)\mathsf B^\top\ge s^2\mathsf B\mathsf B^\top\ge s^2\smin(\mathsf B)^2I$.
Put $\rho_*:=\min\{\kappa^2/(2K_2),\kappa d_0\}$. Then
\[
\frac{\kappa^2}{2K_2}=\frac{c_1^2c_2^p}{8K_2}\,T^{Np},\qquad \kappa d_0=\frac{c_1\varpi_{\min}c_2^{p/2+1}}4\,T^{N(p/2+1)},
\]
and since both exponents are at most $q$ and $T\le1$, $\rho_*\ge C_6T^q$. By \eqref{eq:resid} and $M+N>q$,
\[
|G(\tau_*)|\le C_5T^{M+N}\le\tfrac18C_6T^q\le\tfrac18\rho_*\qquad(T\le T_*).
\]
Lemma~\ref{lem:ift}(ii), with $\beta^\circ=\tau_*$ and $\mathcal D=\overline B(\tau_*,d_0)$, yields $\chi\in C^2(\overline B_{\rho_*/8};\overline B(\tau_*,d_0))$ with $G\circ\chi=\mathrm{id}$, $\sup_{\overline B_{\rho_*/8}}|D\chi|\le2/\kappa$ and $\sup_{\overline B_{\rho_*/8}}|D^2\chi|\le8K_2/\kappa^3$.
Choose $a\in(0,1]$ small and put $\tau_T:=\chi$ on $\overline B_{aT^q}$; note $aT^q\le\frac1{16}C_6T^q\le\rho_*/16$ for $a\le C_6/16$, so that $\overline B_{aT^q}\subset B_{\rho_*/8}$. For $|y|\le aT^q$ the control $\Xi_T(y)$ of Theorem~\ref{thmA} lies in $\Uc_T$: its pieces have durations $T/2-\|\tau_T(y)\|_1\ge T/4$, then $\|\tau_T(y)\|_1$, then $M\tau_c=T/2$. The state stays at $0$ during the rest piece because $f_0(0)=0$ and the control is $0$, and it equals $\Psi_{\mathbf k}(\tau_T(y))$ after the word; hence
\[
E_T(\Xi_T(y))=\Psi_{\rm tail}\big(\Psi_{\mathbf k}(\tau_T(y))\big)=G(\chi(y))=y .
\]
Moreover $\sup_{\overline B_{aT^q}}|D\tau_T|\le2/\kappa=4c_1^{-1}c_2^{-p/2}T^{-Np/2}=:C_7T^{-Np/2}$ and $\sup_{\overline B_{aT^q}}|D^2\tau_T|\le8K_2/\kappa^3\le C_8T^{-3Np/2}$, both bounded as stated in Theorem~\ref{thmA} for $a\le\min\{C_7^{-1},C_8^{-1}\}$.
Finally, $\Xi_T$ is a regular family on $\overline B_{aT^q}$ in the sense of Definition~\ref{def:reg}, with $1+L+M$ pieces, each with a single fixed control and weight $\theta\equiv1$ (which is admissible since the fixed controls take values in $U$): the rest piece (control $0$, reference duration $T/2$, dilation $\lambda_0(y)=1-2\|\tau_T(y)\|_1/T\in[\frac12,1]$); $L$ constant arcs (control $v_{k_l}$ on $[0,T/2]$, dilation $\lambda_l(y)=2\tau_{T,l}(y)/T\in(0,\frac12)$); and $M$ tail pieces (control $\nu_j$, reference duration $\tau_c$, $\lambda\equiv1$). Then $\lambda_0\frac T2+\sum_{l=1}^L\lambda_l\frac T2+M\tau_c=T$, all dilations are $C^2$ (since $\tau_{T,l}>0$ and $\|\tau_T\|_1=\sum_{l=1}^L\tau_{T,l}$), and
\[
\mathfrak S(\Xi_T)\le2\sqrt L\,T^{-1}\max\Big\{1,\sup_{\overline B_{aT^q}}|D\tau_T|,\sup_{\overline B_{aT^q}}|D^2\tau_T|\Big\}\le C_9T^{-(1+3Np/2)}\le a^{-1}T^{-Q'}
\]
for $a$ small; here we used $|D\|\tau_T\|_1|\le\sqrt L|D\tau_T|$ and the same for second derivatives. Hence $\{\Xi_T\}_{T\in(0,T_*]}$ is a regular section of type $(q,Q')$ with $1+L+M$ pieces. The integers $L,M,p,N$ and the word do not depend on $T$. \hfill$\qed$
\begin{remark}[The order of the choices]\label{rem:circ}
The number $M$ of homing steps enters the constant $c_2$ through \eqref{eq:y0}, but not the exponent $N$; and $M$ is fixed through $q$, which depends only on $N$ and $p$. Then $\rho_*\ge C_6T^q$ while the residual is $O(T^{M+N})$ with $M+N>q$, so the inequality $|G(\tau_*)|\le\rho_*/8$ holds for small $T$ whatever the constants are.
\end{remark}
\begin{remark}[What is used from the polynomial ball]\label{rem:usePB}
(PB) is used at the single scale $\tau_c=T/(2M)$, to bring one vector $y_0$ back towards the origin. It is not used to produce regularity, which comes from accessibility. If (PB) is replaced by $B_{\rho(t)}\subset\A_t$ with $\rho$ super-polynomially small, the choice of $\vartheta$ forces $\vartheta\lesssim\rho(T/2M)$, so that $\kappa$ and $\rho_*$ become super-polynomially small, while for a fixed number $M$ of homing steps the gain $(2L_1\tau_c)^M$ is only polynomial; the inequality $|G(\tau_*)|\le\rho_*/8$ is then no longer guaranteed, and the size of the family is no longer polynomial in $T$. This is consistent with Theorem~\ref{thmB} and with Section~\ref{sec:counter}.
\end{remark}
\subsection{Analyticity of the switching times}\label{ss:analytic}
The switching times of Theorem~\ref{thmA} are real-analytic functions of the target, and all their derivatives are bounded by powers of $1/T$. We use the notation of the proof of Theorem~\ref{thmA}.
\begin{lemma}[Uniform analyticity of the flows]\label{lem:flowan}
Assume (S). There are $r_1\in(0,r_0/4]$, $T_1>0$ and constants $K^\flat_k$, $k\ge1$, such that for every $\tau\in(0,T_1]$ and every $\nu\in\Uc_\tau$ the flow $\Phi_\nu$ is real-analytic on $B_{r_1}$ and $\sup_{B_{r_1}}|D^k\Phi_\nu|\le K^\flat_k$ for all $k\ge1$.
\end{lemma}
\begin{proof}
The real-analytic fields $f_0,\dots,f_m$ extend holomorphically to a ball $B^{\mathbb C}_{4r_1}\subset\mathbb C^n$, and we may assume $|F(z,u)|\le b_1$ for $z\in B^{\mathbb C}_{4r_1}$ and $u\in U$, where $F(z,u)=f_0(z)+\sum_{i=1}^mu_if_i(z)$ and $u\in U$ is real. By Cauchy's estimate $|D_zF|\le b_1/r_1$ on $B^{\mathbb C}_{3r_1}$. Let $T_1:=r_1/b_1$, $\tau\le T_1$ and $\nu\in\Uc_\tau$. For $z_0\in B^{\mathbb C}_{2r_1}$ the Picard iterates of $\dot z=F(z,\nu(t))$, $z(0)=z_0$, are holomorphic in $z_0$ and stay in $B^{\mathbb C}_{3r_1}$ on $[0,\tau]$ (the right-hand side is bounded by $b_1$ and $b_1\tau\le r_1$); they converge uniformly, because $F$ is Lipschitz in $z$ on $B^{\mathbb C}_{3r_1}$ with a constant independent of $t$. Hence $\Phi_\nu$ is holomorphic on $B^{\mathbb C}_{2r_1}$ with values in $B^{\mathbb C}_{3r_1}$ and real on real arguments, and Cauchy's estimates on the polydiscs of radius $r_1/\sqrt n$ centred at the points of $B_{r_1}$ (which lie in $B^{\mathbb C}_{2r_1}$) bound $|D^k\Phi_\nu|$ on $B_{r_1}$ by a constant depending only on $k$, $n$ and $r_1$.
\end{proof}
\begin{proposition}[Analytic switching times]\label{prop:analytic}
In Theorem~\ref{thmA} the map $\tau_T$ is real-analytic on a neighbourhood of $\overline B_{aT^q}$, and for every integer $j\ge1$ there are $a_j\in(0,1]$ and $T_j\in(0,T_*]$ such that $\sup_{\overline B_{aT^q}}|D^j\tau_T|\le a_j^{-1}T^{-(2j-1)Np/2}$ for $T\in(0,T_j]$.
\end{proposition}
\begin{proof}
Let $T$ be small. Each flow $\Phi_{\nu_i}$ moves a state by at most $b_0\tau_c$, so for $T$ small Lemma~\ref{lem:flowan} applies to the $M$ factors of $\Psi_{\rm tail}$ on $B_{r_1/2}$, and the Fa\`a di Bruno formula (with $M$ fixed) gives $\sup_{B_{r_1/2}}|D^k\Psi_{\rm tail}|\le K^\sharp_k$ with $K^\sharp_k$ independent of $T$, for every $k\ge1$. By Proposition~\ref{prop:rays}(ii) the same holds for $\Psi_{\mathbf k}$ on $\{\|\tau\|_1\le T_0/2\}$, and $|\Psi_{\mathbf k}(\tau)|\le b_0\|\tau\|_1\le b_0T/4$ on $\overline B(\tau_*,d_0)$. Hence $G=\Psi_{\rm tail}\circ\Psi_{\mathbf k}$ is real-analytic near $\overline B(\tau_*,d_0)$ and $\sup_{\overline B(\tau_*,d_0)}|D^kG|\le K_k$ for every $k\ge1$, with $K_k$ independent of $T$.
Let $A:=DG(\tau_*)$, $A^+:=A^\top(AA^\top)^{-1}$ and $\Gamma(y):=G(\tau_*+A^+y)$ for $|y|\le\rho_*$, as in the proof of Lemma~\ref{lem:ift}(ii). Then $\Gamma$ is real-analytic, $\sup_{\overline B_{\rho_*}}|D\Gamma-I|\le\frac12$, $|A^+|\le1/\kappa$ with $\kappa=\frac12c_1c_2^{p/2}T^{Np/2}$, and $\sup_{\overline B_{\rho_*}}|D^k\Gamma|\le K_k\kappa^{-k}$ for $k\ge2$. Put $\bar\kappa:=\min\{\kappa,\frac12\}$, so that $\bar\kappa<1$ also when $p=0$, and the last bound holds with $\bar\kappa$ in place of $\kappa$. The map $\psi:\overline B_{\rho_*/8}\to\overline B_{\rho_*/2}$ of Lemma~\ref{lem:ift}(i) with $\Gamma\circ\psi=\mathrm{id}$ is real-analytic on $B_{\rho_*/8}$ by the analytic inverse function theorem, and $\tau_T=\tau_*+A^+\psi$. We claim that for every $j\ge1$ there is $M_j$, independent of $T$, with
\[
\sup_{B_{\rho_*/8}}|D^j\psi|\le M_j\,\bar\kappa^{-(2j-2)} .
\]
For $j=1$ this is $|D\psi|\le2$. Let $j\ge2$ and assume the claim for the orders $1,\dots,j-1$. Differentiating $\Gamma(\psi(y))=y$ exactly $j$ times by the Fa\`a di Bruno formula and isolating the term with $D^j\psi$ gives
\[
D^j\psi=-\,D\Gamma(\psi)^{-1}\sum_{k=2}^{j}\ \sum_{\{B_1,\dots,B_k\}}D^k\Gamma(\psi)\big[D^{\#B_1}\psi,\dots,D^{\#B_k}\psi\big],
\]
where the inner sum runs over the partitions of $\{1,\dots,j\}$ into $k$ non-empty blocks $B_1,\dots,B_k$. Since $|D\Gamma^{-1}|\le2$, the induction hypothesis and $\sup_{\overline B_{\rho_*}}|D^k\Gamma|\le K_k\bar\kappa^{-k}$ show that each term is bounded by a constant times
\[
\bar\kappa^{-k}\prod_{b=1}^{k}\bar\kappa^{-(2\#B_b-2)}=\bar\kappa^{-(2j-k)}\le\bar\kappa^{-(2j-2)},
\]
because $\sum_{b=1}^k\#B_b=j$, $k\ge2$ and $\bar\kappa<1$. This proves the claim. Finally $|D^j\tau_T|\le|A^+|\,|D^j\psi|\le M_j\bar\kappa^{-(2j-1)}$, and, since $T\le1$,
\[
\bar\kappa^{-(2j-1)}\le\max\big\{2^{2j-1},\big(\tfrac12c_1c_2^{p/2}\big)^{-(2j-1)}\big\}\,T^{-(2j-1)Np/2}.
\]
Since $\overline B_{aT^q}\subset B_{\rho_*/8}$, the claim follows with $a_j^{-1}:=\max\{1,M_j\max\{2^{2j-1},(\frac12c_1c_2^{p/2})^{-(2j-1)}\}\}$.
\end{proof}
\section{Consequences}\label{sec:cons}
\subsection{Proof of Theorems~\ref{thmB} and~\ref{thmC}}
\begin{proof}[Proof of Theorem~\ref{thmB}]
(i)$\Rightarrow$(ii) is Theorem~\ref{thmA}. (ii)$\Rightarrow$(iii): a regular family is $L^1$-continuous (Lemma~\ref{lem:regops}(i)). (iii)$\Rightarrow$(iv): an exact section on $\overline B_{r(T)}$ with $r(T)\ge cT^{N'}$ gives tame frames at scale $(T,r(T)/(2n),n)$ (Proposition~\ref{prop:sel2tame}). (iv)$\Rightarrow$(v) is Theorem~\ref{thm:average}. (v)$\Rightarrow$(vi): a spherical certificate is essential (Section~\ref{ss:essential}), and, with $\mathcal V=\Wc_T$ and $G=E_T$, Proposition~\ref{prop:ess}(i) shows that every $L^1$-continuous $E'$ with $\sup_{\Wc_T}|E'-E_T|\le\delta(T)/2$ has $0$ in its image; since $\delta(T)\ge cT^{Q+1}$, the stability statement of (vi) holds with $c/2$ and $Q+1$. Conversely, if the stability statement holds with constants $c,Q$, then Proposition~\ref{prop:ess}(ii) with $\delta=cT^Q/2$ shows that $E_T|_{Y_\delta}$ is essential, since otherwise there would be an $L^1$-continuous perturbation of sup-norm at most $cT^Q$ with $0$ outside its image; this is an essential certificate of order $Q-1$ (and the case $Q=0$ is covered by replacing $Q$ with $1$, since $T\le1$). (vi)$\Rightarrow$(i): Proposition~\ref{prop:ess}(i) with $G'=G=E_T$ and $\epsilon=0$ gives $B_{\delta(T)}\subset\A_T$ with $\delta(T)\ge cT^{Q+1}$.
\end{proof}
Two consequences deserve to be stated explicitly. First, the hierarchy exhibited by the fold and the Hopf map (Propositions~\ref{prop:fold} and~\ref{prop:hopf}) collapses for control systems at polynomial scales: a polynomial reachable ball is always stable, and a stable polynomial ball always carries a spherical certificate of finite order, possibly with a larger exponent. Second, the orders are explicit: a regular section of type $(Q,Q')$ gives tame frames of order $Q$ and a spherical certificate of order $Q-1$.
\begin{proof}[Proof of Theorem~\ref{thmC}]
For $\mathsf j=\mathsf j_0$, respectively $\mathsf j=\mathsf j_1$, the fields of $\Sigma'$ have the same Taylor polynomials at $0$ as those of the original system up to order $\mathsf j$, so $\tilde F-F=O(|z|^{\mathsf j+1})$, $D_u(\tilde F-F)=O(|z|^{\mathsf j+1})$ and $D_z(\tilde F-F)=O(|z|^{\mathsf j})$ near $0$. After enlarging the constants of (R) so that both systems satisfy it, and shrinking $r_0$ (which is harmless, since trajectories on $[0,T]$ stay in $\overline B_{b_0T}$), the hypotheses of Theorem~\ref{thm:persist} and of Lemma~\ref{lem:gron}(iii) hold in the following cases.
(i) The regular section of Theorem~\ref{thmA} is an exact $L^1$-continuous right inverse of $E_T$ on $\overline B_{aT^Q}$ (Lemma~\ref{lem:regops}(i)), that is, an exact ball certificate with $r(T)=aT^Q$. By Proposition~\ref{prop:ball2sph} the original system has a spherical degree certificate with profile $\delta(T)=\frac a2T^Q$. Since $\mathsf j_0+2=\lfloor Q\rfloor+1>Q$, we have $T^{\mathsf j_0+2}=o(T^Q)$, so $C''T^{\mathsf j_0+2}\le\delta(T)/2$ for small $T$, with $C''$ from Lemma~\ref{lem:gron}(iii). Theorem~\ref{thm:robust}(iii) gives $B_{\delta/2}=B_{(a/4)T^Q}$ at time $T$ and Proposition~\ref{prop:vertex} gives $B_{\delta/4}=B_{(a/8)T^Q}$ for the vertex family. The drift of $\Sigma'$ vanishes at $0$, because the Taylor polynomials of order $0$ agree, so Lemma~\ref{lem:pad} applies to $\Sigma'$.
(ii) Since $\mathsf j_1+2=\lfloor\max\{Q,Q'\}\rfloor+1>\max\{Q,Q'\}$, Theorem~\ref{thm:persist} applies with $\mathsf j=\mathsf j_1$ and gives (ii) with the pieces of the original section.
(iii) Let $c,N,t_0$ be the constants of (PB), and let $\Lambda$ be a common Lipschitz constant in $z$ of the fields of both systems on $\overline B_{r_0}$, uniform in $u\in U$. Since the Taylor polynomials of order $N-1$ agree, Lemma~\ref{lem:gron}(iii), with $\mathsf j=N-1$ and the systems \eqref{eq:aff} associated with \eqref{eq:sys} and $\Sigma'$, gives $C''>0$ with $|E'_s(w)-E_s(w)|\le C''s^{N+1}$ for $w\in\Uc_s$ and all small $s$. For a control $w$ on $[0,s]$ let $\Phi'_w$ be the flow of $\Sigma'$ from time $0$ to time $s$; for $s$ small it is defined and injective near $0$, its inverse is obtained by solving the equation of $\Sigma'$ backwards from time $s$, and both are Lipschitz with constant $e^{\Lambda s}\le2$ on the relevant balls. Let $T$ be small, put $s_j:=2^{-j-1}T$ for $j\ge0$, and let $|y|<cs_0^N$. Put $z_0:=y$. Given $z_j$ with $|z_j|<cs_j^N$, choose $w_j\in\Uc_{s_j}$ with $E_{s_j}(w_j)=z_j$, which is possible by (PB) and Lemma~\ref{lem:pad} because $s_j\le t_0$, and put $z_{j+1}:=(\Phi'_{w_j})^{-1}(z_j)$. Since $\Phi'_{w_j}(0)=E'_{s_j}(w_j)$,
\[
|z_{j+1}|\le2\,|z_j-E'_{s_j}(w_j)|=2\,|E_{s_j}(w_j)-E'_{s_j}(w_j)|\le2C''s_j^{N+1}<cs_{j+1}^N=c2^{-N}s_j^N
\]
as soon as $T<c\,2^{-N}/C''$. The construction therefore continues for every $j$, and $z_j\to0$. Let $w$ be the measurable control on $[0,T]$ equal to $w_j$, translated, on $[s_j,2s_j]$, for every $j\ge0$; these intervals cover $(0,T]$. Let $z'$ be the trajectory of $\Sigma'$ from $0$ with control $w$, and, for $j\ge0$, let $\zeta_j$ be the trajectory of $\Sigma'$ on $[s_j,T]$ with the same control and $\zeta_j(s_j)=z_{j+1}$. By construction $\zeta_j(2s_j)=\Phi'_{w_j}(z_{j+1})=z_j$, then $\zeta_j(2s_{j-1})=z_{j-1}$, and finally $\zeta_j(T)=z_0=y$. The flow of $\Sigma'$ from time $s_j$ to time $T$ with control $w$ is Lipschitz with constant $e^{\Lambda T}\le2$ near $0$, so
\[
|z'(T)-y|\le2\,|z'(s_j)-z_{j+1}|\le2\big(b_0s_j+|z_{j+1}|\big)\longrightarrow0\qquad(j\to\infty).
\]
Hence $z'(T)=y$, and every point of $B_{cs_0^N}=B_{c2^{-N}T^N}$ is reached by $\Sigma'$ at time $T$.
\end{proof}
\begin{remark}[Jet orders]\label{rem:jet}
For the section of Theorem~\ref{thmA}, $(Q,Q')=(q,1+\frac32Np)$, so the jet orders $\mathsf j_0=\lfloor q\rfloor-1$ and $\mathsf j_1=\lfloor\max\{q,1+\frac32Np\}\rfloor-1$ of Theorem~\ref{thmC}(i),(ii) are in general larger than the exponent $N$ of (PB); for $p\ge2$ one has $\mathsf j_0\ge2N-1$ and $\mathsf j_1\ge3N$. Theorem~\ref{thmC}(iii) preserves the ball at the exponent $N$ with the jet order $N-1$, but the controls it produces are countable concatenations which need not depend continuously on the target, so neither a certificate nor a section, nor the transfer to vertex families, follows from it. The orders in (i) and (ii) play different roles: the ball, STLC and the certificate only need $\mathsf j_0+2>Q$, whereas the regular section needs $\mathsf j_1+2>\max\{Q,Q'\}$ in order to control the first two derivatives of the end-point map.
\end{remark}
\subsection{Bounded regular complexity}
\begin{corollary}\label{cor:c}
Assume (S) and (PB), and let $v_1,\dots,v_d$ be as in Section~\ref{sec:acc}. There are $L\in\N$ and $a,q,T_*>0$ such that for every $T\in(0,T_*]$ there is a control $\nu^T\in\Uc_{T/2}$ with the following property: every point of $\overline B_{aT^q}$ is the end-point at time $T$ of a control
\[
0_{T/2-s}*\big(\text{at most $L$ constant arcs with values in }\{0,v_1,\dots,v_d\}\big)*\nu^T,\qquad s\le T/4,
\]
whose switching times are $C^2$ functions of the end-point with polynomially bounded first and second derivatives.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{thmA} with $\nu^T:=\nu_1*\dots*\nu_M$.
\end{proof}
The tail $\nu^T$ cannot in general be replaced by a control with a bounded number of switchings, even in the presence of a polynomial ball, as the following theorem shows.
\begin{theorem}[Question (c) in dimension three]\label{ex:indep}
Consider on $\R^3$
\begin{equation}\label{eq:three}
\dot x=u,\qquad\dot y=v,\qquad\dot z=(x-y^2)^2-y^5,\qquad|u|,|v|\le1 .
\end{equation}
\begin{enumerate}[(i)]
\item For $0<t\le1$ there is an exact $L^1$-continuous selection of controls on $\overline B_{at^6}$, with $a=1/(384\cdot4^6)$; in particular $B_{at^6}\subset\A_t$, and Theorem~\ref{thmA} and Corollary~\ref{cor:c} apply.
\item For every $M\in\N$, every piecewise constant control with at most $M$ pieces and duration $t<1/(180M^4)$ ends with $z\ge0$. Hence the points $(0,0,-r)$, $r>0$, are not reached at any time $T<1/(180M^4)$ with at most $M$ constant pieces.
\item The vertex family $\{g_{\mathbf s}\}$, $\mathbf s\in\{\pm1\}^2$, four polynomial fields on $\R^3$, is STLC and its attainable sets contain $B_{at^6/2}$ for small $t$, but for no $N_3$ is $0\in\inter\A_t(N_3)$ for all $t>0$.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) Let $t\le1$ and $\ell:=t/4$. For $\upsilon\in[0,1]$ let $\mathsf L_+(\upsilon)$ have $v=0$, $u=\upsilon$ on $[0,\ell/2]$ and $u=-\upsilon$ on $[\ell/2,\ell]$. Then $(x,y)$ returns to $0$ at time $\ell$, and since $y\equiv0$ and $x(s)=\upsilon s$ on $[0,\ell/2]$, $\Delta z=\int_0^\ell x(s)^2\,ds=2\upsilon^2\int_0^{\ell/2}s^2\,ds=\upsilon^2\ell^3/12$. For $\ell'\in[0,\ell]$ let $\mathsf L_-(\ell')$ have $v=1$ on $[0,\ell'/2]$, $v=-1$ on $[\ell'/2,\ell']$, $u=2y\dot y=2yv$ (so that $x=y^2$ and $|u|\le2|y|\le\ell'\le1$), and $u=v=0$ on $[\ell',\ell]$. Then $(x,y)$ returns to $0$, and $\Delta z=-\int_0^{\ell'}y(s)^5\,ds=-2\int_0^{\ell'/2}s^5\,ds=-\ell'^6/192$. Both families are $L^1$-continuous in their parameters. Since $z$ does not enter the equations and the loops return $(x,y)$ to $0$, the displacements of concatenated loops add. With $d:=\ell^6/192\le\ell^3/12$, the controls $\mathsf L(\varsigma):=\mathsf L_+\big((12\varsigma_+/\ell^3)^{1/2}\big)*\mathsf L_-\big((192\varsigma_-)^{1/6}\big)\in\Uc_{t/2}$, $\varsigma\in[-d,d]$, are loops with $\Delta z=\varsigma$, where $\varsigma_\pm=\max\{\pm\varsigma,0\}$; the parameters lie in the admissible ranges because $12\varsigma_+/\ell^3\le1$ and $192\varsigma_-\le\ell^6$.
For $w=(x_1,y_1)$ let $\mathsf S(w)$ be the constant control $(2x_1/t,2y_1/t)$ on $[0,t/2]$; it is admissible when $|x_1|,|y_1|\le t/2$, it steers $(x,y)$ from $0$ to $w$ and changes $z$ by $\mathsf Z(w)$. Along it $|x-y^2|\le|x_1|+y_1^2\le|w|+|w|^2$ and $|y|\le|w|$, so for $|w|\le1$ we get $|\mathsf Z(w)|\le\frac t2\big((|w|+|w|^2)^2+|w|^5\big)\le\frac t2\cdot5|w|^2\le3t|w|^2$. Let $r:=d/2=at^6$. For $|(x_1,y_1,z_1)|\le r$ the control $\mathsf L(z_1-\mathsf Z(w))*\mathsf S(w)$ is admissible, because $2r/t\le1$ and $|z_1-\mathsf Z(w)|\le r+3tr^2\le2r=d$, and it ends at $(x_1,y_1,z_1)$, with $w=(x_1,y_1)$. It depends continuously on $(x_1,y_1,z_1)$ in $L^1$.
(ii) On a piece $I_j$, $j=1,\dots,M$, of length $h_j$ the functions $x,y$ are affine; let $\varkappa_j$ be the slope of $y$. On $I_j$ the function $x-y^2$ differs from $-\varkappa_j^2(s-s_j)^2$ by an affine function, where $s_j$ is the left end point of $I_j$. The $L^2(0,1)$-distance of $r\mapsto r^2$ from the affine functions is $1/\sqrt{180}$, because $r^2-r+\frac16$ is orthogonal to $1$ and $r$ and has squared norm $\int_0^1(r^2-r+\frac16)^2dr=\frac1{180}$. By the change of variables $s=s_j+h_jr$, the $L^2(I_j)$-distance of $(s-s_j)^2$ from the affine functions is $h_j^{5/2}/\sqrt{180}$, and therefore $\int_{s_j}^{s_j+h_j}(x-y^2)^2\,ds\ge\varkappa_j^4h_j^5/180$. With $\Delta y_j=\varkappa_jh_j$ and $|\Delta y_j|\le h_j$ (because $|v|\le1$),
\[
\int_0^t(x-y^2)^2\,ds\ge\frac1{180}\sum_{j=1}^Mh_j|\Delta y_j|^4\ge\frac1{180}\sum_{j=1}^M|\Delta y_j|^5\ge\frac{\bar y^5}{180M^4},
\]
where $\bar y:=\max_{[0,t]}|y|\le\sum_{j=1}^M|\Delta y_j|$ and the last inequality is H\"older's inequality (power mean) for the $M$ numbers $|\Delta y_j|$; and $\int_0^ty^5\,ds\le t\bar y^5$. So $z(t)\ge\bar y^5(\frac1{180M^4}-t)\ge0$.
(iii) By (i) and Proposition~\ref{prop:ball2sph} the system has, for every $r'<at^6$, a spherical certificate with profile $r'$; Proposition~\ref{prop:vertex}, with $r'=\frac56at^6$, shows that for every small $t$ the vertex family reaches $B_{5at^6/8}\supset B_{at^6/2}$ at time $t$, hence is STLC: for every small $t$ the ball $B_{5aT^6/8}$ is reached at every small time $T<t$, so it lies in the set reached in time less than $t$, and this set increases with $t$. Vertex controls are piecewise constant, so by (ii) $0\notin\inter\A_t(N_3)$ for $t<1/(180(N_3+1)^4)$.
\end{proof}
\subsection{Polynomially many vertex arcs, and the sharp orders for the example}
The chattering of Section~\ref{sec:cert} turns a spherical certificate into vertex controls, and the polynomial regime makes the number of arcs polynomial.
\begin{corollary}[Polynomial switching complexity]\label{cor:poly}
Assume (S) and (PB) with $U=[-1,1]^m$, and let $q$ and $a$ be as in Theorem~\ref{thmA}. There are $T_*>0$ and $C_*\ge1$ such that for every $T\in(0,T_*]$ every point of $B_{(3a/8)T^q}$ is reached at time $T$ by a piecewise constant control with values in $\{\pm1\}^m$ and at most $C_*(1+T^{2-q})$ constant arcs.
\end{corollary}
\begin{proof}
By Theorem~\ref{thmA} and Lemma~\ref{lem:regops}(i), the section $\Xi_T$ is an exact $L^1$-continuous right inverse of $E_T$ on $\overline B_{aT^q}$, that is, an exact ball certificate with $r(T)=aT^q$. By Proposition~\ref{prop:ball2sph} there is a spherical degree certificate with profile $\delta(T)=\frac a2T^q$. Proposition~\ref{prop:vertex} gives the ball $B_{3\delta(T)/4}=B_{(3a/8)T^q}$, reached at time $T$ with at most $(m+1)\mathsf n_T$ vertex arcs, where $\mathsf n_T\le1+4C_{\rm ch}T^2/\delta(T)=1+8C_{\rm ch}a^{-1}T^{2-q}$. Take $C_*:=(m+1)(1+8C_{\rm ch}a^{-1})$.
\end{proof}
For cube-valued controls this answers positively, inside the polynomial regime, the question whether the minimal number of switchings needed to cover a neighbourhood at time $T$ is polynomial in $1/T$. It does not give the sharp exponent: for the system \eqref{eq:three}, the certificate of Theorem~\ref{ex:indep}(i) and Proposition~\ref{prop:vertex} give $O(t^{-4})$ vertex arcs, whereas the true order is $t^{-3/2}$. Outside the polynomial regime the number of vertex arcs can grow exponentially (Theorem~\ref{thm:vertexexp}).
\begin{theorem}[Sharp numbers of pieces for the system \eqref{eq:three}]\label{thm:counts}
For $V=[-1,1]^2$ or $V=\{\pm1\}^2$ and $t\in(0,1]$ let $\mathsf N_V(t)$ be the least integer $\mathsf N$ such that, for some $\varrho>0$, every point of $B_\varrho$ is reached by \eqref{eq:three} at time $t$ by a piecewise constant control with values in $V$ and at most $\mathsf N$ constant pieces. Then, for $0<t\le\frac14$,
\[
(180t)^{-1/4}\le\mathsf N_{[-1,1]^2}(t)\le8t^{-1/4},\qquad \frac{t^{-3/2}}{\sqrt8}<\mathsf N_{\{\pm1\}^2}(t)\le4\cdot10^8\,t^{-3/2}.
\]
In particular $\mathsf N_{[-1,1]^2}(t)=\Theta(t^{-1/4})$ and $\mathsf N_{\{\pm1\}^2}(t)=\Theta(t^{-3/2})$. The lower bounds hold for every target of the form $(0,0,-s)$, $s>0$.
\end{theorem}
\begin{proof}
The lower bound for $V=[-1,1]^2$ follows from Theorem~\ref{ex:indep}(ii): a point $(0,0,-s)$ with $s>0$ reached at time $t$ by a control with $\mathsf N$ pieces forces $t\ge1/(180\mathsf N^4)$.
For the lower bound for $V=\{\pm1\}^2$, let a control with values in $\{\pm1\}^2$ and $\mathsf N$ pieces be given on $[0,t]$, and put $e:=x-y^2$. On a piece $[s_0,s_1]$ of length $h$ we have $\dot e=u-2yv$ with $u,v\in\{\pm1\}$ and $|y|\le t\le\frac14$, so $\dot e$ has the sign of $u$ and $|\dot e|\ge\frac12$; hence $|e(s)-e(r)|\ge\frac12|s-r|$ for $s,r\in[s_0,s_1]$. With $\bar e:=h^{-1}\int_{s_0}^{s_1}e\,ds$,
\begin{align*}
\int_{s_0}^{s_1}e^2\,ds&\ge\int_{s_0}^{s_1}(e-\bar e)^2\,ds=\frac1{2h}\int_{s_0}^{s_1}\!\!\int_{s_0}^{s_1}\big(e(s)-e(r)\big)^2\,ds\,dr\\
&\ge\frac1{8h}\int_{s_0}^{s_1}\!\!\int_{s_0}^{s_1}(s-r)^2\,ds\,dr=\frac{h^3}{48}.
\end{align*}
Summing over the pieces, of lengths $h_1,\dots,h_{\mathsf N}$ with $\sum_{j=1}^{\mathsf N}h_j=t$, and using $\sum_{j=1}^{\mathsf N}h_j^3\ge\mathsf N(t/\mathsf N)^3$ (power mean), we get $\int_0^te^2\,ds\ge t^3/(48\mathsf N^2)$. Since $|y(s)|\le s$, $\int_0^ty^5\,ds\le t^6/6$, and therefore $z(t)=\int_0^te^2\,ds-\int_0^ty^5\,ds\ge t^3/(48\mathsf N^2)-t^6/6$, which is non-negative as soon as $\mathsf N\le t^{-3/2}/\sqrt8$.
For the upper bound for $V=[-1,1]^2$, let $\ell:=t/4$, $k:=\lceil(4/(5\ell))^{1/4}\rceil$ and $\mathsf h:=\ell/(2k)$. Let $\mathsf T$ be the control on $[0,\ell]$ with $v=1$ on $[0,\ell/2]$, $v=-1$ on $[\ell/2,\ell]$ and, on the $j$-th interval $[(j-1)\mathsf h,j\mathsf h]$, $j=1,\dots,2k$, $u=(y_j^2-y_{j-1}^2)/\mathsf h$ with $y_j:=y(j\mathsf h)$; thus $x$ is the piecewise affine interpolant of $y^2$ at the nodes $j\mathsf h$. Since $\ell/2=k\mathsf h$ is a node, $y$ has slope $\pm1$ on every interval, $\mathsf T$ has $2k$ pieces, $|u|=y_j+y_{j-1}\le\ell\le1$ on each of them, and $(x,y)$ returns to $0$ at time $\ell$. On each interval $y^2$ has second derivative $2$, so $|x-y^2|=s'(\mathsf h-s')$ at the local time $s'\in[0,\mathsf h]$, and
\[
\int_0^\ell(x-y^2)^2\,ds=2k\int_0^{\mathsf h}\big(s'(\mathsf h-s')\big)^2\,ds'=\frac{\ell\mathsf h^4}{30}\le\frac{\ell^6}{384},\qquad\int_0^\ell y^5\,ds=\frac{\ell^6}{192},
\]
where the inequality follows from the choice of $k$. So $\mathsf T$ changes $z$ by $-d_-$ with $\ell^6/384\le d_-\le\ell^6/192$. With $\mathsf L_+$, $\mathsf S$ and $\mathsf Z$ as in the proof of Theorem~\ref{ex:indep}(i), put $\varrho:=d_-/4$ and, for $|(x_1,y_1,z_1)|\le\varrho$, $w:=(x_1,y_1)$ and $\varsigma:=z_1-\mathsf Z(w)$, so that $|\varsigma|\le\varrho+3t\varrho^2\le2\varrho=d_-/2$. The control
\[
\mathsf L_+\Big(\big(12(d_-+\varsigma)/\ell^3\big)^{1/2}\Big)*\mathsf T*\mathsf S(w)
\]
is admissible, because $12\cdot\frac32d_-/\ell^3\le\frac3{32}\ell^3<1$ and $|w|\le\varrho\le t/2$; its first two pieces change $z$ by $d_-+\varsigma$, $\mathsf T$ by $-d_-$ and $\mathsf S(w)$ by $\mathsf Z(w)$, so it reaches $(x_1,y_1,z_1)$ at time $\ell+\ell+t/2=t$. It has at most $2+2k+1$ pieces, and $2k+3\le2(16/(5t))^{1/4}+5\le8t^{-1/4}$ for $t\le1$. Since $\varrho\ge\ell^6/1536>0$, this proves $\mathsf N_{[-1,1]^2}(t)\le8t^{-1/4}$.
For the upper bound for $V=\{\pm1\}^2$, let $r:=at^6$ with $a=1/(384\cdot4^6)$, and let $\sigma$ be the exact $L^1$-continuous selection on $\overline B_r$ of Theorem~\ref{ex:indep}(i). Fix $\zeta\in\overline B_r$ and let $(x,y,z)$ be the trajectory of $\sigma(\zeta)$ and $e:=x-y^2$. For a mesh with $\mathsf n$ cells and $\mathsf h=t/\mathsf n$, let $(x_c,y_c,z_c)$ be the trajectory of $\mathcal C_{\mathsf h}(\sigma(\zeta))$ (Section~\ref{sec:cert}, with $m=2$) and $e_c:=x_c-y_c^2$. By construction $(x_c,y_c)=(x,y)$ at the nodes $l\mathsf h$, in particular at time $t$; both trajectories are $1$-Lipschitz in each coordinate, so $|x_c-x|\le2\mathsf h$ and $|y_c-y|\le2\mathsf h$ on $[0,t]$, and $|y|,|y_c|\le t$. Along the control $\sigma(\zeta)$ of the proof of Theorem~\ref{ex:indep}(i) we have $|e|\le t^{5/2}/200$: on the arc $\mathsf L_+(\upsilon)$, $y=0$ and $0\le x\le\upsilon\ell/2$ with $\upsilon\le(12d/\ell^3)^{1/2}=\ell^{3/2}/4$, where $d=\ell^6/192$, so $|e|\le\ell^{5/2}/8=t^{5/2}/256$; on $\mathsf L_-$ we have $e=0$; on $\mathsf S(w)$ we have $|e|\le|x_1|+y_1^2\le2r$. Consequently $|e_c-e|\le|x_c-x|+|y_c-y|\,|y_c+y|\le6\mathsf h$ and $|e_c^2-e^2|\le|e_c-e|\,(2|e|+|e_c-e|)\le6\mathsf h\,(t^{5/2}/100+6\mathsf h)$, while $|y_c^5-y^5|\le5t^4|y_c-y|\le10t^4\mathsf h$. Since $z_c(t)-z(t)=\int_0^t(e_c^2-e^2)\,ds-\int_0^t(y_c^5-y^5)\,ds$,
\[
|z_c(t)-z(t)|\le\tfrac1{10}t^{7/2}\mathsf h+36\,t\,\mathsf h^2+10\,t^5\mathsf h .
\]
Let $\varepsilon_0:=10^{-8}$ and $\mathsf n:=\lceil\varepsilon_0^{-1}t^{-3/2}\rceil$, so that $\mathsf h\le\varepsilon_0t^{5/2}$. The right-hand side is then at most $\varepsilon_0t^6\big(\frac1{10}+36\varepsilon_0+10t^{3/2}\big)\le11\varepsilon_0t^6<\frac12at^6=\frac r2$. Hence the map $E':=E_t\circ\mathcal C_{\mathsf h}$, which is $L^1$-continuous by Lemmas~\ref{lem:chat} and~\ref{lem:gron}(ii), satisfies $|E'(\sigma(\zeta))-\zeta|\le r/2$ for $\zeta\in\overline B_r$. By Proposition~\ref{prop:ball2sph} (exact case), $\sigma_t(\xi):=\sigma(\frac34r\xi)$ is a spherical degree certificate with profile $\frac34r$. Theorem~\ref{thm:robust}(ii), with $\epsilon\le r/2<\frac34r$, gives $B_{r/4}\subset E'(\Wc_t)$. The controls $\mathcal C_{\mathsf h}(w)$ take values in $\{\pm1\}^2$ and have at most $3\mathsf n$ pieces, since in every cell each of the two coordinates switches at most once. As $3\mathsf n\le3\varepsilon_0^{-1}t^{-3/2}+3\le4\cdot10^8\,t^{-3/2}$, we get $\mathsf N_{\{\pm1\}^2}(t)\le4\cdot10^8\,t^{-3/2}$.
\end{proof}
\subsection{Further remarks}
\begin{remark}[Switching counts]\label{rem:counts}
Theorem~\ref{thm:counts} determines the order of the minimal number of constant pieces for the system \eqref{eq:three}: $t^{-1/4}$ for arbitrary values and $t^{-3/2}$ for vertex values. For other systems sharp orders are known: \cite{lu3s} gives $T^{-2}$ for a pair of affine fields in dimension three (and $T^{-1/2}$ if each piece may use any constant convex combination of the two fields), and \cite{lu4s} gives $T^{-3}$ and $T^{-4}$ for a scalar-input system on $\R^4$ (arbitrary values in the control interval, respectively its two endpoints). In all these examples the growth is polynomial in $1/T$, as it must be for cube-valued controls inside the polynomial regime (Corollary~\ref{cor:poly}); outside it, Theorem~\ref{thm:vertexexp} shows exponential growth for $\Sigma$.
\end{remark}
\begin{remark}[Quantitative normal self-reachability]\label{rem:nsr}
At $y=0$, Theorem~\ref{thmA} exhibits $0$ as the end-point of the finite-dimensional family $\tau\mapsto0_{T/2-\|\tau\|_1}*\mathsf w_{\mathbf k}(\tau)*\nu_1*\dots*\nu_M$ at a parameter $\tau_T(0)\in\overline B(\tau_*,d_0/2)$, where $\tau_*=\vartheta\varpi_*$ and $d_0=\frac12\vartheta\varpi_{\min}\asymp T^N$ in the notation of Section~\ref{sec:homing} (so $\tau_T(0)$ lies in the open orthant at distance $\gtrsim T^N$ from its boundary), at which the differential with respect to $\tau$ of the composed end-point map $G$ is onto with smallest singular value $\gtrsim T^{Np/2}$, and $D^2G$ is bounded. This is a quantitative form of Sussmann's normal self-reachability \cite{sus76,gra92}, in which only the tail is an arbitrary fixed control.
\end{remark}
\begin{remark}[Non-affine analytic dynamics]\label{rem:nonaffine}
Affinity in $u$ is used in Proposition~\ref{prop:lie}, to write $F(z,u)$ as a combination of finitely many fields, and in Lemma~\ref{lem:flowan}. For $\dot z=F(z,u)$ with $F$ satisfying (R), $F(\cdot,u)$ real-analytic for each $u$, and $U$ compact convex with $0\in U$, the proof of Theorem~\ref{thmA} works without the last statement on higher derivatives: Nagano's theorem applies to the Lie algebra generated by $\{F(\cdot,u):u\in U\}$, whose orbit through $0$ contains all trajectories by the same Gronwall argument (in adapted coordinates the $z''$-component of $F(z',z'',u)$ vanishes at $z''=0$ for every $u$, hence is bounded by $L_1|z''|$ uniformly in $u\in U$); so (PB) forces this Lie algebra to have rank $n$ at $0$, finitely many fields $F(\cdot,u_j)$ already have rank $n$, and Proposition~\ref{prop:rays} and Section~\ref{sec:homing} apply to the family $X_j:=F(\cdot,u_j)$, which gives a regular section with the $C^2$ bounds of Theorem~\ref{thmA}. The bounds on all derivatives of Proposition~\ref{prop:analytic} use the uniform holomorphic extension of Lemma~\ref{lem:flowan}; they hold if the maps $F(\cdot,u)$, $u\in U$, extend holomorphically to a fixed complex neighbourhood of $0$ with bounds uniform in $u$.
\end{remark}
\begin{remark}[Exponents]
The exponents of Theorem~\ref{thmA} involve $N$ and the accessibility exponent $p$ and are far from optimal: for homogeneous systems the radius exponent of the ball is the top weight. We make no claim on sharp exponents of sections.
\end{remark}
\section{The critical quartic functional}\label{sec:quartic}
In this section and the next we study the mechanism by which STLC escapes the polynomial regime. Everything rests on one quartic functional with a critical constant. Throughout this section $T>0$ and $f\in C^2([0,T])$ has Lipschitz second derivative (so $f'''\in L^\infty(0,T)$ exists a.e.), with the closed-loop conditions
\begin{equation}\label{eq:loop}
f(0)=f'(0)=f''(0)=f(T)=f'(T)=f''(T)=0 .
\end{equation}
Put
\[
\mathsf q:=ff''+\tfrac13f'^2,\qquad \mathcal Q(f):=\int_0^Tf'(s)^4\,ds,\qquad \mathcal E(f):=\int_0^T\mathsf q(s)^2\,ds .
\]
We use the following standard facts on absolutely continuous functions: integration by parts for products of absolutely continuous functions; if $\mathcal G:\R\to\R$ is Lipschitz and piecewise $C^1$ with finitely many corners and $f\in C^1$, then $\mathcal G\circ f$ is Lipschitz and $(\mathcal G\circ f)'=\mathcal G'(f)f'$ a.e., with any value assigned to $\mathcal G'$ at the corners; and $f'=0$ a.e.\ on every level set $\{f=a\}$. In particular integrals of the form $\int_{\{f=a\}}f'^4\varphi\,ds$ vanish.
\begin{lemma}[Critical identity]\label{lem:crit}
$\int_0^Tff''f'^2\,ds=-\frac13\mathcal Q(f)$; hence $\int_0^T(ff'')^2\,ds=\mathcal E(f)+\frac19\mathcal Q(f)$.
\end{lemma}
\begin{proof}
$f''f'^2=\frac13(f'^3)'$, and integration by parts gives $\int_0^Tf(f'^3)'\,ds=-\int_0^Tf'^4\,ds$ because $f=0$ at both ends. Expanding $\mathsf q^2=(ff'')^2+\frac23ff''f'^2+\frac19f'^4$ and integrating gives $\mathcal E=\int_0^T(ff'')^2\,ds-\frac29\mathcal Q+\frac19\mathcal Q$, which is the second identity.
\end{proof}
\begin{lemma}[Rigidity]\label{lem:rigid}
If $\mathcal E(f)=0$ then $f\equiv0$.
\end{lemma}
\begin{proof}
$\mathsf q$ is continuous, so $\mathsf q\equiv0$. Let $I=(\alpha,\beta)$ be a component of the open set $\{f\ne0\}$, say $f>0$ on $I$ (the case $f<0$ is symmetric); then $f(\alpha)=f(\beta)=0$. On $I$, $\mathsf w:=f^{4/3}$ is $C^2$ with $\mathsf w''=\frac43f^{-2/3}\mathsf q=0$, so $\mathsf w$ is affine, positive on $I$ and tends to $0$ at both ends, which is impossible. Hence $\{f\ne0\}=\emptyset$.
\end{proof}
The function $s\mapsto s^{3/4}$ solves $\mathsf q=0$ but cannot satisfy \eqref{eq:loop}; it is the singular profile towards which almost-extremal functions are attracted. The right way to approach it is to modulate its amplitude slowly on a logarithmic scale.
\begin{lemma}[Modulated profiles]\label{lem:modprof}
Let $A(r):=(r(1-r))^3$ for $r\in[0,1]$ and $A(r):=0$ otherwise, and put
\begin{gather*}
\alpha_0:=\int_0^1(AA')^2\,dr,\qquad \alpha_1:=\int_0^1\Big(AA''+\frac13A'^2\Big)^2dr,\\ \beta_0:=\frac{81}{256}\int_0^1A^4\,dr,\quad \beta_1:=\frac{27}8\int_0^1A^2A'^2\,dr,\quad \beta_2:=\int_0^1A'^4\,dr .
\end{gather*}
For $R\ge1$ define $f_R(0):=0$ and
\[
f_R(s):=s^{3/4}A\Big(\frac{\log(1/s)}R\Big)\qquad(0<s\le1).
\]
Then $f_R\in C^2([0,1])$ has Lipschitz second derivative, vanishes outside $(e^{-R},1)$, satisfies \eqref{eq:loop} on $[0,1]$, and
\[
\mathcal E(f_R)=\frac{\alpha_0}R+\frac{\alpha_1}{R^3},\qquad \mathcal Q(f_R)=\beta_0R+\frac{\beta_1}R+\frac{\beta_2}{R^3},\qquad\|f_R'''\|_{L^\infty(0,1)}\le7\,e^{9R/4}.
\]
The constants are rational numbers, obtained by integrating polynomials:
\[
\alpha_0=\tfrac{3}{29745716},\quad\alpha_1=\tfrac{3}{461890},\quad\beta_0=\tfrac{81}{17306598400},\quad\beta_1=\tfrac{81}{237965728},\quad\beta_2=\tfrac{9}{3233230}.
\]
In particular $\mathcal E(f_R)\ge\alpha_0/R$, $\mathcal Q(f_R)\ge\beta_0R$, and $\mathcal E(f_R)/\mathcal Q(f_R)\le39/R^2$ for $R\ge9$.
\end{lemma}
\begin{proof}
Let $a\in C^2(\R)$ with $a'''\in L^\infty(\R)$, and $f(s)=s^{3/4}a(x)$ with $x=\log(1/s)$, so that $\frac d{ds}=-\frac1s\frac d{dx}$. Differentiating three times, with $a$ and its derivatives evaluated at $x$,
\begin{gather*}
f'=s^{-1/4}\big(\tfrac34a-a'\big),\qquad f''=s^{-5/4}\big(a''-\tfrac12a'-\tfrac3{16}a\big),\\
f'''=s^{-9/4}\big(\tfrac{15}{64}a+\tfrac{13}{16}a'-\tfrac34a''-a'''\big),\qquad \mathsf q=s^{-1/2}\big(aa''-aa'+\tfrac13a'^2\big).
\end{gather*}
(For instance, $ff''=s^{-1/2}(aa''-\frac12aa'-\frac3{16}a^2)$ and $\frac13f'^2=s^{-1/2}(\frac3{16}a^2-\frac12aa'+\frac13a'^2)$, whose sum is the last expression.) For $a\equiv1$ this gives $\mathsf q=0$. Since $ds/s=-dx$, for $a$ supported in $[0,R]$
\[
\mathcal E(f)=\int_0^R\big(aa''-aa'+\tfrac13a'^2\big)^2dx,\qquad \mathcal Q(f)=\int_0^R\big(\tfrac34a-a'\big)^4dx .
\]
The function $A$ vanishes with its first two derivatives at $r=0,1$, so $A\in C^2(\R)$ and $A'''$ is bounded. Take $a(x)=A(x/R)$: $a$ vanishes outside $[0,R]$, so $f_R$ vanishes outside $(e^{-R},1)$; on $(0,1]$ it is $C^2$ with $f_R'''$ bounded, and since $a,a',a''$ vanish at $x=0$ and $x=R$, $f_R\in C^2([0,1])$ with Lipschitz $f_R''$ and \eqref{eq:loop} holds. With $a'=A'/R$, $a''=A''/R^2$, $a'''=A'''/R^3$ and $x=Rr$,
\[
\mathcal E(f_R)=\frac1R\int_0^1\Big(AA'-\frac{AA''+\frac13A'^2}R\Big)^2dr,\qquad \mathcal Q(f_R)=R\int_0^1\Big(\tfrac34A-\frac{A'}R\Big)^4dr .
\]
The function $A$ is symmetric with respect to $r=\frac12$ and $A'$ is antisymmetric; hence $AA'(AA''+\frac13A'^2)$, $A^3A'$ and $AA'^3$ are antisymmetric and integrate to zero over $[0,1]$. Expanding the square and the fourth power, and discarding these terms, gives the stated expansions, and the values of $\alpha_0,\dots,\beta_2$ follow by integrating polynomials in $r$.
On the support of $f_R$, $s\ge e^{-R}$, so $s^{-9/4}\le e^{9R/4}$. The sup-norms on $[0,1]$ are $\|A\|_\infty=\frac1{64}$, $\|A'\|_\infty=\frac{3\sqrt5}{125}$, $\|A''\|_\infty=\frac38$ and $\|A'''\|_\infty=6$ (elementary one-variable calculus: $A'=3u^2(1-2r)$ with $u=r(1-r)$, $A''=6r-36r^2+60r^3-30r^4$, $A'''=6-72r+180r^2-120r^3$), and for $R\ge1$ the derivatives of $a$ are bounded by those of $A$, so
\[
\|f_R'''\|_{L^\infty(0,1)}\le e^{9R/4}\Big(\tfrac{15}{64}\cdot\tfrac1{64}+\tfrac{13}{16}\cdot\tfrac{3\sqrt5}{125}+\tfrac34\cdot\tfrac38+6\Big)\le7e^{9R/4}.
\]
Finally $\alpha_0/\beta_0=\frac{6400}{297}$ and $\alpha_1/\alpha_0=\frac{322}5$, so for $R\ge9$
\[
\frac{\mathcal E(f_R)}{\mathcal Q(f_R)}\le\frac{\alpha_0/R+\alpha_1/R^3}{\beta_0R}=\frac{\alpha_0}{\beta_0}\Big(1+\frac{322}{5R^2}\Big)\frac1{R^2}\le\frac{6400}{297}\Big(1+\frac{322}{405}\Big)\frac1{R^2}<\frac{39}{R^2}. \qedhere
\]
\end{proof}
\begin{remark}\label{rem:modprof}
For a slowly varying amplitude, $\mathcal E$ only sees the logarithmic derivative, $\mathcal E\approx R^{-1}\int_0^1(AA')^2\,dr$, while $\mathcal Q\approx R\cdot\frac{81}{256}\int_0^1A^4\,dr$. Profiles with constant amplitude on a logarithmic interval, joined to $0$ by fixed caps, pay a fixed cost at the caps and give only $\mathcal E/\mathcal Q\asymp1/R$; modulating the amplitude spreads the transition over the whole logarithmic range and gains a further factor $1/R$. Note also that $\alpha_1=\mathcal E(A)$ and $\beta_2=\mathcal Q(A)$, where $A$ is regarded as a function on $[0,1]$ satisfying \eqref{eq:loop}, and that $\alpha_1=\frac73\beta_2$.
\end{remark}
\begin{corollary}[The optimal constant is $\frac19$, not attained]\label{cor:optimal}
For every $f$ as above, $\int_0^T(ff'')^2\,ds\ge\frac19\int_0^Tf'^4\,ds$, with equality only for $f\equiv0$. For every $c>\frac19$ there is $f$ satisfying \eqref{eq:loop} with $\int_0^T(ff'')^2\,ds<c\int_0^Tf'^4\,ds$.
\end{corollary}
\begin{proof}
The inequality and the equality case follow from Lemmas~\ref{lem:crit} and~\ref{lem:rigid}. For the optimality, note that the two integrals scale in the same way under $f\mapsto\lambda f(\cdot/T)$, so we may take $T=1$. By Lemmas~\ref{lem:crit} and~\ref{lem:modprof}, $\int_0^1(f_Rf_R'')^2\,ds-c\int_0^1f_R'^4\,ds=\mathcal E(f_R)-(c-\frac19)\mathcal Q(f_R)<0$ as soon as $R\ge9$ and $39/R^2<c-\frac19$.
\end{proof}
The inequality has no reverse: for every $c$ there is $f$ satisfying \eqref{eq:loop} with $\int_0^T(ff'')^2\,ds>c\int_0^Tf'^4\,ds$ (Lemma~\ref{lem:posloop} below). The rigidity has a quantitative form: the defect $\mathcal E$ controls $\mathcal Q$ up to a logarithm of the scale. The following lemma is due to Jin \cite{jin1}; we give a complete proof.
\begin{lemma}[Logarithmic interpolation, \cite{jin1}]\label{lem:log}
Assume in addition $\|f'''\|_{L^\infty(0,T)}\le1$. Then $\mathcal Q(f)\le T^9/16$, and if $\mathcal Q(f)>0$,
\[
\mathcal E(f)\ \ge\ \frac{\mathcal Q(f)}{36\,\Omega^2},\qquad\Omega:=\log\!\big(T^9/(4\mathcal Q(f))\big)\ \ge\log4 .
\]
\end{lemma}
\begin{proof}
Write $\mathcal Q=\mathcal Q(f)$ and $\mathcal E=\mathcal E(f)$. From \eqref{eq:loop} at $s=0$ and $\|f'''\|_{L^\infty(0,T)}\le1$ we get $|f''(s)|\le s\le T$, $|f'(s)|\le s^2/2\le T^2/2=:S_1$ and $|f(s)|\le s^3/6\le T^3/6=:S_0$. Hence $\mathcal Q\le TS_1^4=T^9/16$. Assume $\mathcal Q>0$ and set $\epsilon:=\mathcal Q/(6T^2S_1^2)=2\mathcal Q/(3T^6)\in(0,T^3/24]$, so that $0<\epsilon<S_0$ and $S_0/\epsilon=T^9/(4\mathcal Q)\ge4$.
Small values of $f$ carry at most half of $\mathcal Q$. Indeed, let $\clip_\epsilon(z)=\max(-\epsilon,\min(z,\epsilon))$. Then $(\clip_\epsilon(f))'=f'\mathbf 1_{\{|f|<\epsilon\}}$ a.e., and $\clip_\epsilon(f)=0$ at both ends, so, integrating by parts,
\begin{multline*}
\mathcal Q_{\rm lo}:=\int_{\{s\in[0,T]:|f(s)|<\epsilon\}}f'^4\,ds=\int_0^T(\clip_\epsilon(f))'f'^3\,ds=-3\int_0^T\clip_\epsilon(f)f'^2f''\,ds\\
\le3\epsilon\,T\cdot S_1^2\cdot T=\tfrac{\mathcal Q}2 .
\end{multline*}
Since the level sets $\{|f|=\epsilon\}$ do not contribute, $\mathcal Q_{\rm hi}:=\int_{\{|f|>\epsilon\}}f'^4\,ds=\mathcal Q-\mathcal Q_{\rm lo}\ge\mathcal Q/2$.
We now use a logarithmic multiplier. Let $\mathcal L(z)=\log(S_0/\epsilon)$ for $|z|\le\epsilon$, $\mathcal L(z)=\log(S_0/|z|)$ for $\epsilon<|z|<S_0$, and $\mathcal L(z)=0$ for $|z|\ge S_0$. It is Lipschitz, $0\le\mathcal L(f)\le\Omega=\log(S_0/\epsilon)$, and $z\mathcal L'(z)=-1$ on $\epsilon<|z|<S_0$, $\mathcal L'=0$ elsewhere off the corners. Since $\mathsf qf'^2=\frac13f(f'^3)'+\frac13f'^4$ and $f\mathcal L(f)$ is Lipschitz and vanishes at both ends,
\begin{multline*}
\int_0^T\mathsf qf'^2\mathcal L(f)\,ds=-\tfrac13\int_0^T\big(f\mathcal L(f)\big)'f'^3\,ds+\tfrac13\int_0^Tf'^4\mathcal L(f)\,ds\\
=-\tfrac13\int_0^Tf\mathcal L'(f)f'^4\,ds=\tfrac13\int_{\{s\in[0,T]:\epsilon<|f(s)|<S_0\}}f'^4\,ds=\tfrac13\mathcal Q_{\rm hi},
\end{multline*}
using $(f\mathcal L(f))'=\mathcal L(f)f'+f\mathcal L'(f)f'$ a.e., $|f|\le S_0$, and the fact that level sets do not contribute. By the Cauchy--Schwarz inequality and $\mathcal L(f)\le\Omega$,
\[
\tfrac{\mathcal Q}2\le\mathcal Q_{\rm hi}=3\int_0^T\mathsf qf'^2\mathcal L(f)\,ds\le3\sqrt{\mathcal E}\Big(\int_0^Tf'^4\mathcal L(f)^2\,ds\Big)^{1/2}\le3\sqrt{\mathcal E}\,\Omega\sqrt{\mathcal Q} .
\]
Dividing by $\sqrt{\mathcal Q}$ gives $\sqrt{\mathcal Q}\le6\Omega\sqrt{\mathcal E}$, i.e.\ $\mathcal E\ge\mathcal Q/(36\Omega^2)$.
\end{proof}
\begin{theorem}[The logarithmic inequality is sharp]\label{thm:sharplog}
The power $2$ of the logarithm in Lemma~\ref{lem:log} cannot be lowered. More precisely, for $R\ge9$ let $\tilde f_R:=f_R/\mathsf m_R$ with $\mathsf m_R:=\|f_R'''\|_{L^\infty(0,1)}$, on $[0,T]=[0,1]$, and $\Omega_R:=\log\big(1/(4\mathcal Q(\tilde f_R))\big)$. Then $\|\tilde f_R'''\|_{L^\infty(0,1)}=1$, $\Omega_R\ge R/38$, so that $\mathcal Q(\tilde f_R)\to0$ as $R\to\infty$, and
\[
\frac{\mathcal Q(\tilde f_R)}{36\,\Omega_R^2}\ \le\ \mathcal E(\tilde f_R)\ \le\ \frac{5616\,\mathcal Q(\tilde f_R)}{\Omega_R^2}.
\]
Consequently, if $\mathsf e_*$ is the infimum of the $\mathsf e>0$ for which $\mathcal E(f)\ge c_{\mathsf e}\mathcal Q(f)\log^{-\mathsf e}(T^9/(4\mathcal Q(f)))$ holds for some $c_{\mathsf e}>0$ and all $f$ as in Lemma~\ref{lem:log}, then $\mathsf e_*=2$, and the infimum is attained.
\end{theorem}
\begin{proof}
The ratio $\mathcal E/\mathcal Q$ is invariant under $f\mapsto f/\mathsf m_R$, because both are homogeneous of degree four, so $\mathcal E(\tilde f_R)/\mathcal Q(\tilde f_R)\le39/R^2$ by Lemma~\ref{lem:modprof}. By the same lemma, $\mathsf m_R\le7e^{9R/4}$ and $\mathcal Q(f_R)\ge\beta_0R\ge\beta_0$, hence, since $\mathcal Q(\tilde f_R)=\mathcal Q(f_R)/\mathsf m_R^4$,
\[
\Omega_R=\log\frac{\mathsf m_R^4}{4\mathcal Q(f_R)}\le9R+\log\frac{7^4}{4\beta_0}\le9R+26\le12R\qquad(R\ge9),
\]
since $\frac{7^4}{4\beta_0}=\frac{2401\cdot17306598400}{324}<1.3\cdot10^{11}<e^{26}$. Thus $\mathcal E/\mathcal Q\le39\cdot144/\Omega_R^2=5616/\Omega_R^2$. The lower bound is Lemma~\ref{lem:log} with $T=1$. Combining the two bounds, $1/(36\Omega_R^2)\le39/R^2$, i.e.\ $\Omega_R\ge R/\sqrt{1404}\ge R/38$. For $\mathsf e<2$, the inequality $\mathcal E\ge c_{\mathsf e}\mathcal Q\Omega^{-\mathsf e}$ applied to $\tilde f_R$ would give $c_{\mathsf e}\Omega_R^{2-\mathsf e}\le5616$ for all $R$, which is false since $\Omega_R\to\infty$; and $\mathsf e=2$ is admissible by Lemma~\ref{lem:log}.
\end{proof}
The consequence for Jin's example is perhaps unexpected: the upper bound on its reachable radius given by Lemma~\ref{lem:log} is already of the correct order, and it is the lower bound which can be improved, to $e^{-C/t}$ (Theorem~\ref{thm:STLC}).
\begin{lemma}[Profiles with large defect]\label{lem:posloop}
Let $B\in C^\infty(\R)$ satisfy $0\le B\le1$, $B=0$ outside $[\frac16,\frac56]$ and $B=1$ on $[\frac13,\frac23]$, and for $h\in(0,\frac13]$ put $f^h(s):=B(s)+hA\big((s-\frac13)/h\big)$, with $A$ as in Lemma~\ref{lem:modprof}. Then $f^h$ satisfies \eqref{eq:loop} on $[0,1]$, has Lipschitz second derivative, and
\[
\int_0^1(f^hf^{h\prime\prime})^2\,ds\ge\frac1h\int_0^1A''(r)^2\,dr,\qquad\mathcal Q(f^h)=\mathcal Q(B)+h\beta_2 .
\]
In particular, for every $c\in\R$ there is $h\in(0,\frac13]$ with $\int_0^1(f^hf^{h\prime\prime})^2\,ds>c\,\mathcal Q(f^h)$.
\end{lemma}
\begin{proof}
The second summand of $f^h$ is supported in $J:=[\frac13,\frac13+h]\subset[\frac13,\frac23]$, where $B=1$; it is $C^2$ with Lipschitz second derivative, like $A$, so $f^h$ satisfies \eqref{eq:loop} and has Lipschitz second derivative. On $J$, with $r=(s-\frac13)/h$, $f^h=1+hA(r)\ge1$, $f^{h\prime}=A'(r)$ and $f^{h\prime\prime}=A''(r)/h$; hence $\int_J(f^hf^{h\prime\prime})^2\,ds\ge h^{-2}\int_JA''(r)^2\,ds=h^{-1}\int_0^1A''^2\,dr$, and $\int_Jf^{h\prime4}\,ds=h\beta_2$. Off $J$, $f^h=B$, and $B'=0$ on $J$. This gives the two formulas, and the last statement follows since $\int_0^1A''^2\,dr>0$.
\end{proof}
\section{Jin's system and the threshold family}\label{sec:counter}
\subsection{Loops and the fourth coordinate}
For $\Sigma$ in \eqref{eq:Sigma}, the coordinates $x_1,x_2,x_3,x_5$ are obtained by successive integration, and then $x_4$ by integrating a bounded polynomial expression; so every admissible control has a unique global trajectory, and $x_4$ does not enter any equation. Write $f:=x_3$ and $g:=x_5$; then $f'=x_2$, $f''=x_1$, $f'''=u$ a.e., $g'=v$, and along trajectories from $0$
\begin{equation}\label{eq:bounds}
|x_1(s)|\le s,\quad|x_2(s)|\le s^2/2,\quad|x_3(s)|\le s^3/6,\quad|x_5(s)|\le s .
\end{equation}
A trajectory on $[0,T]$ is a loop if it ends with $x_1=x_2=x_3=x_5=0$; then $f$ satisfies \eqref{eq:loop}, $|g|\le T/2$ on $[0,T]$ because $g(0)=g(T)=0$ and $|g'|\le1$, and, by Lemma~\ref{lem:crit}, the change of $x_4$ is
\begin{equation}\label{eq:dx4}
\Delta x_4=\mathcal E(f)-\int_0^Tg(s)^2f'(s)^4\,ds .
\end{equation}
For $\Sigma_k$ the same holds with $\int_0^Tg(s)^{2k}\,ds$ added.
\begin{lemma}[Scaled profile loops]\label{lem:scaled}
Let $f\in C^2([0,1])$ have Lipschitz $f''$, satisfy \eqref{eq:loop} on $[0,1]$, and $\mathsf m_f:=\|f'''\|_{L^\infty(0,1)}>0$. Let $\ell>0$ and $0\le\upsilon\le\ell^3/\mathsf m_f$, and apply $u(s)=\upsilon\ell^{-3}f'''(s/\ell)$ on $[0,\ell]$, starting from a point with $x_1=x_2=x_3=0$, while $x_5\equiv\eta$ is held constant ($v=0$). Then $|u|\le1$, $(x_1,x_2,x_3)(s)=(\upsilon\ell^{-2}f'',\upsilon\ell^{-1}f',\upsilon f)(s/\ell)$, the triple returns to $0$, and
\[
\Delta x_4=\upsilon^4\ell^{-3}\big(\mathcal E(f)-\eta^2\mathcal Q(f)\big).
\]
\end{lemma}
\begin{proof}
The formula for the triple follows by direct differentiation: if $x_3(s)=\upsilon f(s/\ell)$ then $x_2=\dot x_3=\upsilon\ell^{-1}f'(s/\ell)$, $x_1=\upsilon\ell^{-2}f''(s/\ell)$ and $\dot x_1=\upsilon\ell^{-3}f'''(s/\ell)=u$; the initial values and the conditions \eqref{eq:loop} give the starting and final values. Then, with $r=s/\ell$,
\[
\int_0^\ell\Big[x_1^2x_3^2-\big(\tfrac19+\eta^2\big)x_2^4\Big]ds=\upsilon^4\ell^{-3}\int_0^1\Big[(ff'')^2-\big(\tfrac19+\eta^2\big)f'^4\Big]dr,
\]
and Lemma~\ref{lem:crit} turns the right-hand side into $\upsilon^4\ell^{-3}(\mathcal E(f)+\frac19\mathcal Q(f)-\frac19\mathcal Q(f)-\eta^2\mathcal Q(f))$.
\end{proof}
\begin{lemma}[Steering the linear part]\label{lem:steer}
There is a constant $C_*\ge1$ such that for every $\ell\in(0,1]$ and $z=(z_1,z_2,z_3,z_5)\in\R^4$ there are controls $u_z,v_z$ on $[0,\ell]$, linear in $z$, steering $(x_1,x_2,x_3,x_5)$ from $0$ to $z$, with $\|u_z\|_{L^\infty(0,\ell)}\le C_*\ell^{-3}|z|$, $\|v_z\|_{L^\infty(0,\ell)}=|z_5|/\ell$, and with $x_4$-displacement $\mathcal H_\ell(z)$, a polynomial function of $z$, with $|\mathcal H_\ell(z)|\le C_*\ell^{-3}|z|^4$ for $|z|\le1$.
\end{lemma}
\begin{proof}
Let $\tilde p_i(r)=(1-r)^i/i!$ for $i=0,1,2$, and $\tilde G_{ij}=\int_0^1\tilde p_i\tilde p_j\,dr$, a positive definite Gram matrix. For $\tilde z\in\R^3$ the control $\tilde u:=\sum_{i=0}^2(\tilde G^{-1}\tilde z)_i\tilde p_i$ on $[0,1]$ steers the triple integrator from $0$ to $\tilde z$, because the end-point of the triple integrator is $(\int_0^1\tilde u\,\tilde p_0,\int_0^1\tilde u\,\tilde p_1,\int_0^1\tilde u\,\tilde p_2)$; and $\|\tilde u\|_\infty\le C|\tilde z|$, $\tilde u$ linear in $\tilde z$. Put $\tilde z:=(\ell^2z_1,\ell z_2,z_3)$, $u_z(s):=\ell^{-3}\tilde u(s/\ell)$ and $v_z:=z_5/\ell$. The scaling $s=\ell r$ gives $(x_1,x_2,x_3)(s)=(\ell^{-2}\tilde x_1,\ell^{-1}\tilde x_2,\tilde x_3)(s/\ell)$, where $\tilde x$ is the trajectory of $\tilde u$, so $(x_1,x_2,x_3)(\ell)=z$ and $\|u_z\|_\infty\le C\ell^{-3}|\tilde z|\le C\ell^{-3}|z|$. Moreover $|\tilde x_i|\le C|\tilde z|\le C|z|$ on $[0,1]$, whence $|x_1|\le C\ell^{-2}|z|$, $|x_2|\le C\ell^{-1}|z|$, $|x_3|\le C|z|$, and $|x_5|\le|z_5|\le1$. Therefore $|\mathcal H_\ell(z)|=\big|\int_0^\ell[x_1^2x_3^2-(\frac19+x_5^2)x_2^4]\,ds\big|\le\ell\,C\ell^{-4}|z|^4$ for $|z|\le1$.
\end{proof}
\subsection{STLC with a regular exact selection, and the sharp logarithmic order of the radius}
\begin{theorem}[STLC of $\Sigma$, after \cite{jin1}]\label{thm:STLC}
For $t\in(0,1]$ put $\ell=t/4$, $\eta=t/16$, $R:=151/t$, let $f_R$ be the profile of Lemma~\ref{lem:modprof}, $\mathsf m_R:=\|f_R'''\|_{L^\infty(0,1)}$, and
\[
d(t):=\min\big\{\ell^9\mathcal E(f_R)\mathsf m_R^{-4},\ \ell^3\big\}.
\]
There are $r(t)\ge c_*d(t)$, with $c_*>0$ absolute, and a regular family $y\mapsto(u_y,v_y)$ in the sense of Definition~\ref{def:reg}, with six pieces and finite size, on $\overline B_{r(t)}\subset\R^5$, with values in admissible controls on $[0,t]$ (so that the map is $L^1$-continuous by Lemma~\ref{lem:regops}(i)), such that the trajectory of $\Sigma$ ends exactly at $y$ at time $t$. Moreover
\[
d(t)\ \ge\ \frac{\alpha_0}{151\cdot4^9\cdot7^4}\,t^{10}e^{-1359/t}.
\]
In particular $\Sigma$ is STLC, with an exact ball certificate of profile $r(t)\ge c_1t^{10}e^{-1359/t}$.
\end{theorem}
\begin{proof}
Since $R\ge151\ge9$, Lemma~\ref{lem:modprof} gives $\mathcal E(f_R)/\mathcal Q(f_R)\le39/R^2=39t^2/151^2<t^2/512=\eta^2/2$, because $39\cdot512<151^2$; hence $\eta^2\mathcal Q(f_R)-\mathcal E(f_R)\ge\mathcal E(f_R)>0$. Also $\mathcal E(f_R)\ge\alpha_0/R=\alpha_0t/151$ and $\mathsf m_R\le7e^{9R/4}$, so $\ell^9\mathcal E(f_R)\mathsf m_R^{-4}\ge4^{-9}t^9\cdot\frac{\alpha_0t}{151}\cdot7^{-4}e^{-9R}$, with $9R=1359/t$; and $\ell^3=t^3/64$ is larger than this bound, because the bound is at most $4^{-9}t^{10}\alpha_0/151<t^3/64$. This proves the lower bound for $d(t)$, and $d\le\ell^3\le1$.
Let $\upsilon_{\max}=\ell^3/\mathsf m_R$. For $\varsigma\in[-\frac d2,\frac d2]$ put $w_\pm(\varsigma):=\frac12(d\pm\varsigma)\in[\frac d4,\frac{3d}4]$, so that $w_+-w_-=\varsigma$, and
\[
\upsilon_+(\varsigma)=\Big(\frac{\ell^3w_+(\varsigma)}{\mathcal E(f_R)}\Big)^{1/4},\qquad\upsilon_-(\varsigma)=\Big(\frac{\ell^3w_-(\varsigma)}{\eta^2\mathcal Q(f_R)-\mathcal E(f_R)}\Big)^{1/4},
\]
both real-analytic on $[-\frac d2,\frac d2]$, since the quantities under the fourth root are bounded below by positive numbers, with $\upsilon_\pm\le\upsilon_{\max}$ because $w_\pm\le d\le\upsilon_{\max}^4\ell^{-3}\mathcal E(f_R)\le\upsilon_{\max}^4\ell^{-3}(\eta^2\mathcal Q(f_R)-\mathcal E(f_R))$. Consider the following concatenation, starting at $0$: (P0) $u=v=0$ during $t/8$; (P1) the profile loop of Lemma~\ref{lem:scaled} with $f=f_R$, $\upsilon=\upsilon_+(\varsigma)$, $x_5\equiv0$, during $\ell$; (P2) $u=0$, $v=1$ during $\eta$; (P3) the profile loop with $\upsilon=\upsilon_-(\varsigma)$, $x_5\equiv\eta$, during $\ell$; (P4) $u=0$, $v=-1$ during $\eta$. During (P0), (P2) and (P4) the triple $(x_1,x_2,x_3)$ vanishes, so $x_4$ does not change. By Lemma~\ref{lem:scaled}, (P1) adds $\upsilon_+^4\ell^{-3}\mathcal E(f_R)=w_+(\varsigma)$ and (P3) adds $\upsilon_-^4\ell^{-3}(\mathcal E(f_R)-\eta^2\mathcal Q(f_R))=-w_-(\varsigma)$. So after time $t/8+2\ell+2\eta=\frac34t$ the state is $\varsigma e_4$.
Append (P5): the controls $u_z,v_z$ of Lemma~\ref{lem:steer} during $\ell=t/4$. The total time is $t$. Since $x_4$ does not enter the equations, the end-point is $(z_1,z_2,z_3,\varsigma+\mathcal H_\ell(z),z_5)$. For $y\in\R^5$ put $z(y)=(y_1,y_2,y_3,y_5)$ and $\varsigma(y)=y_4-\mathcal H_\ell(z(y))$. Let $r:=c_*d$ with $c_*:=\min\{\frac14,(4C_*)^{-1/4}\}/C_*$. For $|y|\le r$: $\|u_z\|_{L^\infty(0,\ell)}\le C_*\ell^{-3}r\le c_*C_*\le1$ (using $d\le\ell^3$) and $\|v_z\|_{L^\infty(0,\ell)}\le r/\ell\le c_*\ell^2\le1$, so (P5) is admissible; $|\mathcal H_\ell(z)|\le C_*\ell^{-3}r^4=C_*c_*^4\,d\,(d/\ell)^3\le d/4$, since $d\le\ell^3\le1$ and $C_*c_*^4\le\frac14$; and $|y_4|\le r\le d/4$. Hence $|\varsigma(y)|\le d/2$, and the end-point is exactly $y$.
The family is regular in the sense of Definition~\ref{def:reg}, with the six pieces (P0)--(P5), reference durations $t/8,\ell,\eta,\ell,\eta,\ell$ and dilations $\lambda_i\equiv1$ (their sum is $t$). Here $V=\sqrt2$, as required by $U=[-1,1]^2$. (P0), (P2) and (P4) are fixed controls with weight $1$. (P1) and (P3) run the fixed control $\big(\mathsf m_R^{-1}f_R^{(3)}(\cdot/\ell),0\big)$, of sup-norm $1$, with the weights $\upsilon_\pm(\varsigma(y))\,\mathsf m_R\ell^{-3}\in[0,1]$. (P5) is the linear combination of the four fixed controls $\big(\tilde p_i(\cdot/\ell),0\big)$, $i=0,1,2$, and $(0,1)$, with the weights $\ell^{-3}(\tilde G^{-1}\tilde z)_i$, $i=0,1,2$, and $z_5/\ell$ (notation of the proof of Lemma~\ref{lem:steer}), which are linear in $y$. Since $\varsigma(y)=y_4-\mathcal H_\ell(z(y))$ is a polynomial with values in $[-\frac d2,\frac d2]$ on $\overline B_r$, all weights are real-analytic on $\overline B_r$, and the combinations have values in $U=[-1,1]^2$ by the bounds above. Hence the family is regular, of finite size, and $L^1$-continuous by Lemma~\ref{lem:regops}(i).
\end{proof}
\begin{remark}
Arranging both signed loops in one fixed concatenation is what gives the continuous selection, which is needed for the transfer to vertex families (Proposition~\ref{prop:vertex}). The negative loops exist only because $x_5$ is first moved away from $0$, to the height $\eta=t/16$ at which the coefficient $\frac19+\eta^2$ exceeds the critical value by $\eta^2$; with the modulated profiles of Lemma~\ref{lem:modprof} this costs a factor $e^{-9R}=e^{-O(1/t)}$. Writing the displacement as the difference $w_+-w_-$ of two strictly positive quantities, instead of using its two parts $\varsigma_\pm=\max\{\pm\varsigma,0\}$ separately, makes the amplitudes analytic in the target; the amplitudes $(\varsigma_\pm)^{1/4}$ are only continuous, since $\varsigma\mapsto(\varsigma_\pm)^{1/4}$ is not $C^2$ at $0$.
\end{remark}
\subsection{No polynomial ball}
\begin{theorem}[Upper bound, after \cite{jin1}]\label{thm:upper}
If $-re_4$, $r>0$, is reached by $\Sigma$ in time $T\le t$, then $r<\frac1{16}t^{11}e^{-1/(3t)}$. Hence, for every $C>0$ and $N$, $B_{Ct^N}\not\subset\A_t$ for small $t$.
\end{theorem}
\begin{proof}
The trajectory is a loop of duration $T$, $|f'''|=|u|\le1$, and $|g|\le T/2$ on $[0,T]$. By \eqref{eq:dx4}, $-r=\Delta x_4\ge\mathcal E(f)-\frac{T^2}4\mathcal Q(f)$, so $\mathcal E(f)<\frac{T^2}4\mathcal Q(f)$ and in particular $\mathcal Q(f)>0$. Lemma~\ref{lem:log} gives $1/(36\Omega^2)<T^2/4$ with $\Omega=\log(T^9/(4\mathcal Q(f)))$, i.e.\ $\Omega>1/(3T)$, i.e.\ $\mathcal Q(f)<\frac14T^9e^{-1/(3T)}$; and $r\le\frac{T^2}4\mathcal Q(f)<\frac1{16}T^{11}e^{-1/(3T)}$. The bound is increasing in $T$, hence at most its value at $t$. If $B_{Ct^N}\subset\A_t$, then $-re_4$ would be reached for $r<Ct^N$, which for small $t$ contradicts $r<\frac1{16}t^{11}e^{-1/(3t)}$.
\end{proof}
\subsection{High-order perturbations}
\begin{theorem}[Failure of finite-jet determination, \cite{jin2}]\label{thm:perturb}
Let $k\ge1$ and $\bar t_k:=\min\{1,(2(2k+1)(2k)!\,6^{2k})^{-1/10}\}$. For $\Sigma_k$, every loop of duration $T\le\bar t_k$ has $\Delta x_4\ge0$. Hence no point $-re_4$, $r>0$, is reached in time at most $\bar t_k$, and $\Sigma_k$ is not STLC. The fields of $\Sigma_k$ and $\Sigma$ have the same Taylor polynomials of order $2k-1$ at $0$.
\end{theorem}
\begin{proof}
Let $a=\max_{[0,T]}|g|\le T$ and $\mathcal P_k=\int_0^Tg(s)^{2k}\,ds$. Then $\Delta x_4=\mathcal E(f)-\int_0^Tg^2f'^4\,ds+\mathcal P_k\ge\mathcal E(f)-a^2\mathcal Q(f)+\mathcal P_k$. If $a=0$, or $\mathcal Q(f)=0$, or $\mathcal E(f)\ge a^2\mathcal Q(f)$, then $\Delta x_4\ge0$. Otherwise Lemma~\ref{lem:log} gives $1/(36\Omega^2)\le\mathcal E/\mathcal Q<a^2$, hence $\Omega>1/(6a)$ and $\mathcal Q(f)<\frac14T^9e^{-1/(6a)}$. Let $|g(s_*)|=a$; as $g$ is $1$-Lipschitz with $g(0)=0$, $s_*\ge a$ and $|g(s)|\ge a-(s_*-s)$ on $[s_*-a,s_*]$, so $\mathcal P_k\ge\int_0^au^{2k}du=a^{2k+1}/(2k+1)$. Using $e^{-1/(6a)}\le(2k)!(6a)^{2k}$ (the exponential series) and $a\le T$,
\[
\Delta x_4>\frac{a^{2k+1}}{2k+1}-\frac{T^9a^2}4(2k)!\,6^{2k}a^{2k}\ \ge\ a^{2k+1}\Big(\frac1{2k+1}-\frac{(2k)!\,6^{2k}T^{10}}4\Big)>0\quad(T\le\bar t_k).
\]
The only change is the monomial $x_5^{2k}$ in the drift, all of whose derivatives of order at most $2k-1$ vanish at $0$.
\end{proof}
\subsection{Agrachev's questions}
\begin{corollary}\label{cor:agrachev}
Let $\{g_{\mathbf s}\}$ and $\{g^{(k)}_{\mathbf s}\}$, $\mathbf s\in\{\pm1\}^2$, be the vertex families of $\Sigma$ and $\Sigma_k$ (four polynomial fields on $\R^5$ each), with attainable sets in time less than $t$ as in \cite{agr}. Then:
\begin{enumerate}[(a)]
\item $\{g_{\mathbf s}\}$ is STLC, and for every $N$ the family $\{g^{(k)}_{\mathbf s}\}$ with $2k-1\ge N$ has the same Taylor polynomials of order $N$ and is not STLC;
\item $\A_t$ of $\{g_{\mathbf s}\}$ contains no ball of radius $Ct^N$ for small $t$, but contains $B_{c_1t^{10}e^{-1359/t}/2}$ for every small $t$;
\item for no $N_3$ is $0\in\inter\A_t(N_3)$ for all $t>0$.
\end{enumerate}
The same holds in every dimension $n\ge5$.
\end{corollary}
\begin{proof}
(a) Theorem~\ref{thm:STLC} gives an exact ball certificate, hence by Proposition~\ref{prop:ball2sph} spherical certificates with profile $r'$ for every $r'<r(T)$, and Proposition~\ref{prop:vertex} gives STLC of the vertex family. Piecewise constant vertex controls are admissible for $\Sigma_k$, so Theorem~\ref{thm:perturb} excludes $-re_4$ from the attainable sets of $\{g_{\mathbf s}^{(k)}\}$ in time at most $\bar t_k$. (b) The upper bound is Theorem~\ref{thm:upper}. For the lower bound let $\varrho(T):=c_1T^{10}e^{-1359/T}$, a continuous increasing function; Proposition~\ref{prop:vertex} with $r'=\frac56\varrho(T)$ shows that at each small time $T$ the vertex family reaches $B_{5\varrho(T)/8}$, and $\frac58\varrho(T)>\frac12\varrho(t)$ for $T<t$ close to $t$. (c) Otherwise Proposition~\ref{prop:bdd} would give a polynomial ball, contradicting (b); a quantitative form is Theorem~\ref{thm:vertexexp}. For $n>5$ add coordinates $w_1,\dots,w_{n-5}$ with $\dot w_j=u'_j$, $|u'_j|\le1$. The first five equations do not involve $w$, so the projection onto the coordinates of $\Sigma$ maps the reachable set of the extended system onto that of $\Sigma$ (and likewise for $\Sigma_k$ and for the vertex families): a ball in $\R^n$ contained in the reachable set would project onto a ball contained in the reachable set of $\Sigma$, which gives the upper bound of (b) and the obstruction of (a), and (c) follows from (b) as before. For the lower bound, during the interval (P0) of the construction of Theorem~\ref{thm:STLC} (of length $t/8$) steer $w$ to its target $w^\circ$ with the constant controls $u'=8w^\circ/t$, admissible since $|w^\circ|\le r(t)\le\ell^3\le t/8$ (we may take $r(t)=c_*d(t)\le\ell^3$), and set $u'=0$ afterwards; the first five coordinates are not affected, and the selection remains $L^1$-continuous and exact on the ball of radius $r(t)$ of $\R^n$.
\end{proof}
\begin{theorem}[Exponentially many vertex arcs]\label{thm:vertexexp}
If $-re_4$, $r>0$, is reached by $\Sigma$ at time $T\le1$ by a piecewise constant control with values in $\{\pm1\}^2$ and $\mathsf N$ constant pieces, then
\[
\mathsf N>\Big(\frac4{720^2}\Big)^{1/8}e^{1/(24T)} .
\]
Consequently, if $\mathsf N_{\rm v}(t)$ is the least integer $\mathsf N$ such that, for some $\varrho>0$, every point of $B_\varrho$ is reached by $\Sigma$ at time $t$ by a piecewise constant control with values in $\{\pm1\}^2$ and at most $\mathsf N$ constant pieces, then for small $t$
\[
\frac1{24t}-2\ \le\ \log\mathsf N_{\rm v}(t)\ \le\ \frac{1359}t+8\log\frac1t+C ,
\]
and the points $-re_4$ do not lie in $\A_t(N_3)$ for the vertex family of $\Sigma$ when $N_3+1\le(4/720^2)^{1/8}e^{1/(24t)}$.
\end{theorem}
\begin{proof}
Let $h_1,\dots,h_{\mathsf N}$ be the lengths of the pieces, so that $\sum_{j=1}^{\mathsf N}h_j=T$. The trajectory is a loop, so $|g|\le T/2$, and \eqref{eq:dx4} gives $-r=\Delta x_4\ge\mathcal E(f)-\frac{T^2}4\mathcal Q(f)$. As in the proof of Theorem~\ref{thm:upper}, $\mathcal Q(f)>0$ and Lemma~\ref{lem:log} gives $\mathcal Q(f)<\frac14T^9e^{-1/(3T)}$. On a piece $I_j$, $u$ is constant and equal to $\pm1$, so $f'=x_2$ is a polynomial of degree two in $s$ with leading coefficient $\pm\frac12$. As in the proof of Theorem~\ref{ex:indep}(ii), the $L^2(I_j)$-distance of a monic quadratic polynomial from the affine functions is $h_j^{5/2}/\sqrt{180}$, so $\int_{I_j}f'^2\,ds\ge h_j^5/720$, and by the Cauchy--Schwarz inequality $\int_{I_j}f'^4\,ds\ge h_j^{-1}\big(\int_{I_j}f'^2\,ds\big)^2\ge h_j^9/720^2$. Summing and using $\sum_{j=1}^{\mathsf N}h_j^9\ge\mathsf N(T/\mathsf N)^9$ (power mean),
\[
\frac{T^9}{720^2\,\mathsf N^8}\le\mathcal Q(f)<\frac{T^9}4e^{-1/(3T)},
\]
which is the first claim. If $\mathsf N_{\rm v}(t)=\mathsf N$, the points $-re_4$ with small $r>0$ are reached at time $t$ with at most $\mathsf N$ pieces, so $\log\mathsf N_{\rm v}(t)>\frac1{24t}+\frac18\log\frac4{720^2}\ge\frac1{24t}-2$. For the upper bound, Theorem~\ref{thm:STLC} and Proposition~\ref{prop:ball2sph} give a spherical certificate with profile $\frac56r(t)\ge\frac56c_1t^{10}e^{-1359/t}$, and Proposition~\ref{prop:vertex} gives, for small $t$, a ball reached at time $t$ with at most $3\mathsf n_t$ vertex pieces, where $\mathsf n_t\le1+\frac{24}5C_{\rm ch}t^2/r(t)\le1+Ct^{-8}e^{1359/t}$. The statement on $\A_t(N_3)$ follows from the first claim, since points of $\A_t(N_3)$ are reached at times $T<t$ with at most $N_3+1$ pieces.
\end{proof}
\subsection{The threshold family}
\begin{theorem}[Critical threshold, one control]\label{thm:thresh}
For $c\in\R$ let $\Sigma^{(c)}$ be the system on $\R^4$ given by $\dot x_1=u$, $\dot x_2=x_1$, $\dot x_3=x_2$, $\dot x_4=x_1^2x_3^2-cx_2^4$, $|u|\le1$, and put $\gamma:=c-\frac19$.
\begin{enumerate}[(i)]
\item If $c\le\frac19$, every loop has $\Delta x_4\ge0$, and $\Sigma^{(c)}$ is not STLC.
\item If $c>\frac19$, $\Sigma^{(c)}$ has an exact ball certificate with profile $r(t)\ge\kappa_1(c)\,t^9$ for $t\le1$, with $\kappa_1(c)>0$; if $\frac19<c\le1$ one can take $\kappa_1(c)=\kappa_0e^{-91/\sqrt\gamma}$ with $\kappa_0>0$ absolute. Hence $\Sigma^{(c)}$ is STLC, satisfies (PB), and Theorems~\ref{thmA}--\ref{thmC} apply to it.
\item If $c>\frac19$ and $-re_4$, $r>0$, is reached in time at most $t\le1$, then $r<\frac\gamma4e^{-1/(6\sqrt\gamma)}t^9$. In particular no ball $B_{Ct^{N'}}$ with $N'<9$ is contained in $\A_t$ for all small $t$, so the exponent $9$ in (ii) is optimal.
\end{enumerate}
Consequently the supremum $\kappa(c)$ of the $\kappa$ with $B_{\kappa t^9}\subset\A_t$ for $0<t\le1$ satisfies $\kappa_0e^{-91/\sqrt\gamma}\le\kappa(c)\le\frac\gamma4e^{-1/(6\sqrt\gamma)}$ for $\frac19<c\le1$; in particular $\log(1/\kappa(c))\asymp(c-\frac19)^{-1/2}$ for $\frac19<c\le1$.
\end{theorem}
\begin{proof}
For a loop, $\Delta x_4=\int_0^T[x_1^2x_3^2-cx_2^4]\,ds=\mathcal E(f)-\gamma\mathcal Q(f)$ by Lemma~\ref{lem:crit}, where $f=x_3$; this gives (i) for $\gamma\le0$, since reaching $-re_4$ requires a loop.
(ii) Let $\ell=t/4$. The profile loops of Lemma~\ref{lem:scaled}, with $\frac19+\eta^2$ replaced by $c$ (and the same computation), have displacements $\upsilon^4\ell^{-3}(\mathcal E(f)-\gamma\mathcal Q(f))$, $0\le\upsilon\le\ell^3/\mathsf m_f$. For positive displacements we use a profile $f_+$ with $\mathcal E(f_+)-\gamma\mathcal Q(f_+)>0$. If $\gamma\le\frac89$ we take $f_+=A$: it satisfies \eqref{eq:loop}, $\|A'''\|_{L^\infty(0,1)}=6$, and by Remark~\ref{rem:modprof} $\mathcal E(A)=\alpha_1=\frac73\beta_2=\frac73\mathcal Q(A)$, so $\mathcal E(A)-\gamma\mathcal Q(A)\ge\frac{13}9\mathcal Q(A)>0$. If $\gamma>\frac89$ we take $f_+=f^h$ of Lemma~\ref{lem:posloop} with $h=h(c)$ such that $\int_0^1(f^hf^{h\prime\prime})^2\,ds>c\,\mathcal Q(f^h)$, that is $\mathcal E(f^h)-\gamma\mathcal Q(f^h)>0$ by Lemma~\ref{lem:crit}. The positive displacements fill $[0,d_+]$ with $d_+:=\ell^9(\mathcal E(f_+)-\gamma\mathcal Q(f_+))/\mathsf m_{f_+}^4$; for $\gamma\le\frac89$, $d_+\ge c_+\ell^9$ with $c_+:=\frac{13}9\mathcal Q(A)6^{-4}$. For negative displacements let $R:=\max\{9,10/\sqrt\gamma\}$. By Lemma~\ref{lem:modprof}, $\mathcal E(f_R)/\mathcal Q(f_R)\le39/R^2\le39\gamma/100\le\gamma/2$, so $\gamma\mathcal Q(f_R)-\mathcal E(f_R)\ge\mathcal E(f_R)$, and the profile loops with $f_R$ have displacements $-\upsilon^4\ell^{-3}(\gamma\mathcal Q(f_R)-\mathcal E(f_R))$, $0\le\upsilon\le\ell^3/\mathsf m_R$, which fill $[-d_-,0]$ with $d_-:=\ell^9(\gamma\mathcal Q(f_R)-\mathcal E(f_R))\mathsf m_R^{-4}>0$. For $\gamma\le\frac89$ we have $R=10/\sqrt\gamma$ and
\[
d_-\ge\ell^9\frac{\alpha_0\sqrt\gamma}{10\cdot7^4}e^{-90/\sqrt\gamma}\ge\ell^9\frac{\alpha_0}{10\cdot7^4}e^{-91/\sqrt\gamma},
\]
using $\mathcal E(f_R)\ge\alpha_0/R=\alpha_0\sqrt\gamma/10$, $\mathsf m_R\le7e^{9R/4}$ (so $\mathsf m_R^4\le7^4e^{90/\sqrt\gamma}$) and $\sqrt\gamma\,e^{1/\sqrt\gamma}\ge1$. We now proceed as in the proof of Theorem~\ref{thm:STLC}, without $x_5$ and without (P2), (P4), with $d:=\min\{d_+,d_-,\ell^3\}$: (P0) is the zero control during $t/4$, (P1) uses $f_+$ and (P3) uses $f_R$, each during $\ell$, with amplitudes $\upsilon_+(\varsigma)=(\ell^3\varsigma_+/(\mathcal E(f_+)-\gamma\mathcal Q(f_+)))^{1/4}$ and $\upsilon_-(\varsigma)=(\ell^3\varsigma_-/(\gamma\mathcal Q(f_R)-\mathcal E(f_R)))^{1/4}$, and (P5) is the steering of Lemma~\ref{lem:steer} for $z=(y_1,y_2,y_3)$ during $\ell$. The total time is $t/4+3\ell=t$. The selection is continuous and exact on $B_{c_*d}$ by the argument of Theorem~\ref{thm:STLC}. Since $d_\pm$ are positive multiples of $\ell^9$ depending only on $c$, and $\ell^3\ge\ell^9$, we get $c_*d\ge\kappa_1(c)t^9$; for $\gamma\le\frac89$, $c_*d\ge\kappa_0e^{-91/\sqrt\gamma}t^9$ with $\kappa_0:=c_*4^{-9}\min\{c_+,\alpha_0/(10\cdot7^4),1\}$, because $e^{-91/\sqrt\gamma}\le1$.
(iii) The trajectory reaching $-re_4$ at time $T\le t$ is a loop, and $f=x_3$ satisfies \eqref{eq:loop} on $[0,T]$ with $\|f'''\|_{L^\infty(0,T)}\le1$. As $\Delta x_4=\mathcal E(f)-\gamma\mathcal Q(f)=-r<0$, we have $\mathcal Q(f)>0$ and $\mathcal E(f)<\gamma\mathcal Q(f)$. Lemma~\ref{lem:log} gives $1/(36\Omega^2)<\gamma$ with $\Omega=\log(T^9/(4\mathcal Q(f)))$, i.e.\ $\mathcal Q(f)<\frac14T^9e^{-1/(6\sqrt\gamma)}$, and $r\le\gamma\mathcal Q(f)<\frac\gamma4t^9e^{-1/(6\sqrt\gamma)}$. If $B_{Ct^{N'}}\subset\A_t$ with $N'<9$, then points $-re_4$ with $r$ close to $Ct^{N'}$ would be reached, which contradicts this bound for small $t$.
The bounds on $\kappa(c)$ follow from (ii) and (iii): if $B_{\kappa t^9}\subset\A_t$ then every $r<\kappa t^9$ is reached, so $\kappa\le\frac\gamma4e^{-1/(6\sqrt\gamma)}$ by (iii). Taking logarithms, and using $\log(4/\gamma)>0$ (because $\gamma\le\frac89$) and $\gamma^{-1/2}\ge1$, we obtain for every $\gamma\in(0,\frac89]$
\[
\frac1{6\sqrt\gamma}\le\log\frac1{\kappa(c)}\le\frac{91}{\sqrt\gamma}+\log\frac1{\kappa_0}\le\frac{C}{\sqrt\gamma},\qquad C:=91+\max\{\log(1/\kappa_0),0\}.\qedhere
\]
\end{proof}
For $c>\frac19$ the system $\Sigma^{(c)}$ is homogeneous for the weights $(1,2,3,9)$ of $(x_1,x_2,x_3,x_4)$, which explains the exponent $9$. The family thus crosses the boundary of the polynomial regime at $c=\frac19$ in a controlled way: for each $c>\frac19$ it is in the regime with the optimal exponent $9$, and for $c\in(\frac19,1]$ the constant of its ball degenerates like $\exp(-\Theta((c-\frac19)^{-1/2}))$.
\begin{remark}[Reading $\Sigma$ through $\Sigma^{(c)}$]\label{rem:reading}
During a loop of $\Sigma$ of duration $T$ the effective coefficient is $\frac19+x_5^2\le\frac19+T^2/4$, that is, the excess over the critical value is $\gamma=x_5^2\le T^2/4$. Inserting $\gamma\approx t^2$ into $\log(1/\kappa(c))\asymp\gamma^{-1/2}$ gives $\log(1/\rho(t))\asymp1/t$, which is Theorem~\ref{thmD}(ii) at the heuristic level. The actual proofs are as follows: the proofs of Theorems~\ref{thm:STLC} and~\ref{thm:upper} are those of Theorem~\ref{thm:thresh}(ii) and (iii) with $\gamma=\eta^2$, respectively $\gamma=\max_{[0,T]}x_5^2\le t^2/4$. The finite jet of $\Sigma$ does not see that the effective coefficient tends to the critical value; $\Sigma_k$ adds a positive cost to every excursion of $x_5$ which wins against the gain $e^{-\Theta(1/\eta)}$.
\end{remark}
\begin{proof}[Proof of Theorem~\ref{thmD}]
Part (i) is Corollary~\ref{cor:optimal} together with Lemma~\ref{lem:log} and Theorem~\ref{thm:sharplog}; part (ii) is Theorems~\ref{thm:STLC} and~\ref{thm:upper}; part (iii) is Theorem~\ref{thm:thresh}; part (iv) is Theorem~\ref{thm:vertexexp}.
\end{proof}
\section{Open questions}\label{sec:open}
With the dimensional picture now essentially settled for cube-valued controls, up to the confirmation of \cite{lu3,lu4,lu4s}, we list the questions which, in our view, organise the subject, with a brief indication of why they matter.
\begin{enumerate}
\item The converse of finite determinacy. Theorem~\ref{thmC} shows that the polynomial regime is finitely determined, and the examples of \cite{jin2,lu4,lu4s} show that systems outside it may fail to be. Does every analytic STLC control-affine system without a polynomial reachable ball fail finite-jet stability? A positive answer would make (PB) a characterisation of finite determinacy, and not only of a robust finite-order structure.
\item General control sets in dimension three. The theorem of \cite{lu3} is stated for $U=[-1,1]^m$, whereas Theorems~\ref{thmA}--\ref{thmC} hold for every compact convex $U\ni0$. Does every analytic STLC control-affine system on $\R^3$ with a compact convex control set satisfy (PB)? Since shrinking or reshaping $U$ need not preserve STLC when a drift is present, this is not a formal consequence of the cube case, and the answer decides whether Corollary~\ref{cor:dim3} holds in the natural generality of the positive theory.
\item The role of the geometry of the control set. In Jin's and Lu's examples the critical competition is produced by the drift and by the vertices of a cube. A curved boundary of $U$ realises quadratic expressions in the control up to errors of higher order, and may therefore enter the critical mechanism differently. Which features of $U$, beyond dimension, can move a system into or out of the polynomial regime?
\item Possible rates outside the regime. Jin's example has $\log(1/\rho(t))\asymp t^{-1}$, and Lu's four-dimensional example has $\log(1/\rho(T))\sim\frac{1120}9T^{-2}$. Which functions can occur as $\log(1/\rho(t))$ for analytic STLC systems in a given dimension, and are they always of the form $t^{-k}$ up to constants? A description of these rates would extend the classification by dimension to a classification by size. Even for $\Sigma$ the constant is not known: Theorem~\ref{thmD}(ii) only gives $\frac13\le\liminf_{t\to0}t\log(1/\rho(t))\le\limsup_{t\to0}t\log(1/\rho(t))\le1359$.
\item Classification of critical mechanisms. Section~\ref{sec:counter} traces Jin's example to a non-attained optimal constant and a singular extremal $s^{3/4}$ of marginal integrability. Is every failure of (PB) for analytic systems caused by a critical interpolation inequality of this kind? An affirmative answer would give a variational description of the boundary of the regime, and would explain the leading constants in the exponent.
\item Sharp exponents for sections. Theorem~\ref{thmC}(iii) shows that (PB) with exponent $N$ persists under perturbations preserving the jet of order $N-1$, but the controls it produces need not depend continuously on the target. Does (PB) with exponent $N$ give a regular section, or at least a degree certificate, of radius exponent $N$? Robustness, the transfer to vertex families and the persistence of the section would then hold at the natural controllability scale.
\item Anisotropic sections. For homogeneous or nilpotent approximations reachable sets are boxes rather than balls. Can regular sections be built on weighted boxes $\{|y_i|\le cT^{w_i}\}$ adapted to the weights of the system? This would turn ball--box estimates into statements about regular parametrisations, and requires circumventing the Euclidean nature of Lemma~\ref{lem:avg} (Remark~\ref{rem:average}).
\item Dependence on the time. By Proposition~\ref{prop:analytic} the switching times are real-analytic in the target at every fixed $T$, with polynomial bounds on all derivatives, but the tail $\nu_1*\dots*\nu_M$ is chosen separately for each $T$. Can the section be chosen depending regularly on $T$ as well, with polynomial bounds on the derivatives in $T$? This would be the natural input for questions on the minimum-time function.
\item Effective tails and switching complexity.\label{q:poly} Theorem~\ref{thmA} gives the tail $\nu_1*\dots*\nu_M$ only by existence, and Corollary~\ref{cor:poly} shows that for cube-valued controls a polynomial number of arcs suffices to cover a ball of polynomial radius. Can the tail be constructed effectively, with explicit control of the number of arcs? Outside the polynomial regime the number of vertex arcs can be exponential: for $\Sigma$, $\log\mathsf N_{\rm v}(t)\asymp1/t$ (Theorem~\ref{thm:vertexexp}). Is the least number of constant pieces with arbitrary values in $[-1,1]^2$ needed by $\Sigma$ also exponential in $1/t$, and is $\log\mathsf N_{\rm v}(t)$ always comparable with $\log(1/\rho(t))$ for analytic STLC systems with cube-valued controls?
\item Trajectories other than equilibria. Theorems~\ref{thmA}--\ref{thmC} concern a rest point. Is there a version along a reference trajectory, with (PB) replaced by a polynomial reachable ball around the end-point of that trajectory? This is the setting relevant for singular and abnormal extremals in optimal control, where one would like regular competitors with quantitative control.
\item Beyond the polynomial regime. For $\Sigma$, the selection of Theorem~\ref{thm:STLC} has exponentially small radius but is a regular family with six pieces and of finite size. Do all STLC analytic systems admit exact continuous selections of bounded regular complexity, on balls of some radius $\rho(t)>0$? This would separate the structural content of Theorem~\ref{thmA} from the quantitative hypothesis (PB).
\end{enumerate}
\section*{Use of AI}
The paper originates from the author's own ideas. While preparing the text, the author discovered the works of Jin and Lu, and AI (Claude Opus 5.5) was used to compare their results with those of the present paper and to fit them into this exposition. AI was also used in the redaction of the paper to improve its organisation and grammatical exposition. The author has checked and reviewed all the material in the paper and takes full responsibility for its correctness.

\bibliographystyle{abbrv}
\bibliography{references}
\end{document}